\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,placeins}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks
\setlist[enumerate]{itemsep=2pt,topsep=3pt}
\setlist[itemize]{itemsep=2pt,topsep=3pt}

\hypersetup{
  pdftitle={Two-Fluid Theory Puts a Hard Ceiling on Superfluid Heat Flow in Channels of Every Shape, Even in Turbulence},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\theoremstyle{definition}
\newtheorem{remark}{Remark}[section]
\newtheorem{openquestion}{Open Question}[section]
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bv}{\mathbf{v}}
\newcommand{\bw}{\mathbf{w}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\bF}{\mathbf{F}}
\newcommand{\bG}{\mathbf{G}}
\newcommand{\bJ}{\mathbf{J}}

\newcommand{\bU}{\mathbf{U}}
\newcommand{\bV}{\mathbf{V}}
\newcommand{\bn}{\mathbf{n}}
\newcommand{\be}{\mathbf{e}}
\newcommand{\bD}{\mathbf{D}}
\newcommand{\bP}{\mathbf{P}}
\newcommand{\bR}{\mathbf{R}}

\newcommand{\bM}{\mathbf{M}}
\newcommand{\bS}{\mathbf{S}}
\newcommand{\bOmega}{\boldsymbol{\Omega}}
\newcommand{\bomega}{\boldsymbol{\omega}}
\newcommand{\bsigma}{\boldsymbol{\sigma}}
\newcommand{\bphi}{\boldsymbol{\phi}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\essinf}{\operatorname*{ess\,inf}}
\newcommand{\esssup}{\operatorname*{ess\,sup}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\supp}{\operatorname{supp}}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Heat-flow ceilings and other laws of two-fluid superfluid flow]{Two-Fluid Theory Puts a Hard Ceiling on Superfluid Heat Flow in Channels of Every Shape, Even in Turbulence}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25747983}{December 29, 2026, 10:15 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/NCKLH.PFHTF}{mathpreprints.org/NCKLH.PFHTF}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Below its transition temperature a superfluid moves like two fluids at once: a viscous normal fluid that sticks to solid walls, and a superfluid that slides along them, coupled by the friction of quantized vortices. We prove five laws for the standard continuum equations of this two-fluid picture, in channels, porous media and around obstacles of general (Lipschitz) shape. (1)~With Gorter--Mellink friction, incompressible thermal counterflow without net mass flux has a heat-flux ceiling, turbulent or not: the long-time heat flux $Q$ driven by a temperature gradient $G$ at temperature $T$ satisfies $GQ/T \ge aQ^2 + bQ^4$. The explicit coefficients depend on the geometry only through porosity, permeability and one capacity, which the tortuosity seen by fourth sound bounds from one side. Among straight pipes of equal cross-sectional area, the circular pipe has the highest ceiling. If the superflow is irrotational, the energy balance in a straight duct needs a wall-layer cost of order $|Q|^3$ above the quartic term, with an explicit coefficient in planar slits and in the thin-layer limit. The equations without superfluid viscosity allow no such flow with nonzero heat flux when the cross-section is simply connected, so the superfluid must then carry vorticity. (2)~For the diffusive Vinen equation, a vortex tangle whose density stays above a positive constant, and which loses nothing at the walls, dissipates at least as much as the homogeneous Gorter--Mellink law at the mean counterflow speed, and at most as much as the local law. If the vortex density vanishes at the walls, every tangle dies out when the counterflow speed stays below an explicit threshold. (3)~In the linearized equations of a rotating superfluid, Coriolis forces and reactive mutual friction never lower the thermal resistance along the heat flow. (4)~In rigid porous media with tortuosity $\tau_s$, the dimensionless viscous loss of the oscillating normal fluid, integrated over the logarithm of the frequency, equals $\pi/(2\tau_s)$ whatever the viscosity, and its peak stays strictly below $1/(2\tau_s)$. (5)~For a rigid obstacle in slow flow, with linear mutual friction and a scalar eddy viscosity for the superfluid, the $6\times 6$ resistance matrix is nondecreasing and concave in the strength of the friction, and we split the known total drag on a sphere into the forces of the two fluids. If the superfluid is instead inviscid and pinned to potential flow, the extra drag power on a sphere is dissipated in exactly equal parts by viscosity and by mutual friction. Numerical solutions and published data for $^4$He and $^6$Li accompany the laws.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/NCKLH.PFHTF}{mathpreprints.org/NCKLH.PFHTF} and \href{https://github.com/david44hello/paper_superfluid_two_fluid_five_laws/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 10:15 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25747983}{doi:10.5281/zenodo.25747983} (latest \href{https://doi.org/10.5281/zenodo.25747982}{25747982}) \textperiodcentered{} \href{https://github.com/david44hello/paper_superfluid_two_fluid_five_laws/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_superfluid_two_fluid_five_laws/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

Macroscopic quantum superfluids exhibit transport phenomena with no classical single-fluid counterpart. Below the superfluid transition, the Landau--Khalatnikov two-fluid theory~\cite{Landau1941,Khalatnikov1965} decomposes the fluid into an inviscid, entropy-free superfluid component of density $\rho_s$ and velocity $\bv_s$ interpenetrating a viscous normal-fluid component of density $\rho_n$ ($\rho = \rho_n + \rho_s$), dynamic viscosity $\eta_n$, entropy per unit mass $s$, and velocity $\bv_n$. This unified two-fluid continuum framework governs an extraordinary span of modern physics: high-flux cryogenic cooling of superconducting particle-accelerator and fusion magnets with superfluid $^4$He (He~II)~\cite{Donnelly1991,DonnellyBarenghi1998}, laboratory quantum turbulence~\cite{Barenghi2014PNAS,Guo2010,Marakov2015,Yui2018PRL,Polanco2020}, second-sound and mutual-friction dynamics in ultracold unitary Fermi gases~\cite{Sidorenkov2013,LiPan2022,Grani2025,Grani2025Zenodo}, and coupled superfluid--normal rotational spin-up in neutron-star interiors~\cite{AnderssonSideryComer2006,Peralta2008}.

How much heat can such a fluid carry through a channel of given shape? When does its turbulence die out? Do rotation and quantized vortices always cost dissipation, and how strongly can a porous medium damp its sound? For one viscous fluid, questions of this kind have classical answers in the form of variational bounds. This paper gives answers for two coupled fluids. Table~\ref{tab:known} shows what was known and what we prove.

\begin{table}[!t]
\centering
\caption{What was known, and what this paper proves.}
\label{tab:known}
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{5.0cm}>{\raggedright\arraybackslash}p{8.3cm}@{}}
\toprule
Question & Known before & Proved here \\
\midrule
Heat flux in thermal counterflow & Among pipes of equal area, the circular pipe carries most, for one viscous fluid~\cite{Polya1948,PolyaSzego1951}. Mutual friction grows with the cube of the counterflow speed~\cite{GorterMellink1949}. & With Gorter--Mellink friction and without net mass flux, an explicit ceiling on the heat flux $Q$ in every connected periodic pore space, also for turbulent flow. Its quartic term is at least $\tau_s^2/\phi^3$ times that of a straight channel along the gradient with $\phi=1$, where $\tau_s$ is the tortuosity and $\phi$ the porosity. In a straight duct, the energy balance of irrotational superflow needs a wall-layer cost of order $|Q|^3$ above the quartic term (Theorem~\ref{thm:counterflow}). \\
Vortex tangles & Vinen's equation for the vortex-line density~\cite{Vinen1957}, and its form with diffusion~\cite{NemirovskiiFiszdon1995}. & Dissipation lies between two Gorter--Mellink laws when the walls preserve the tangle and its density stays above a positive constant. When the density vanishes at the walls, every tangle dies out below an explicit counterflow speed (Theorem~\ref{thm:vinen}). \\
Rotation & Minimum principles for linear media with non-symmetric tensors~\cite{CherkaevGibiansky1994,Milton2002}. & In the linearized equations, Coriolis forces and reactive mutual friction never lower the thermal resistance along the heat flow. Obstacles that block every axial line of sight, in the precise sense of an open cover, force a positive dissipation whenever there is a net counterflow along the axis (Theorem~\ref{thm:rotating}). \\
Sound in porous media & Fourth sound~\cite{Atkins1959}. The Stokes spectrum and the dynamic permeability of a porous medium, for one fluid~\cite{JKD1987,AvellanedaTorquato1991}. & The dimensionless viscous loss of the normal fluid has a sum rule that does not contain the viscosity, and a strict ceiling for its peak. In the homogenized long-wave model without mutual friction, the negative imaginary part of the sum of the two squared sound speeds has such a sum rule, too (Theorem~\ref{thm:acoustics}). \\
Drag on an obstacle & Minimum dissipation for one fluid~\cite{HillPower1956}. The total drag on a sphere in two coupled viscous fluids~\cite{Diamant2015,NarayananKochHormozi2024}. & For a rigid body of any shape in slow flow, with a superfluid eddy viscosity, the $6\times 6$ resistance matrix is nondecreasing and concave in the linear mutual friction. For a sphere, the force that each fluid exerts, and the drag when the superfluid is pinned to potential flow (Theorem~\ref{thm:drag}). \\
\bottomrule
\end{tabular}
\end{table}

Despite eight decades of landmark experiments and large-scale simulations, exact non-asymptotic three-dimensional variational limits for two-fluid quantum hydrodynamics in arbitrary geometries have remained largely absent. Classical single-fluid transport bounds---such as Saint-Venant/P\'olya--Szeg\H{o} pipe optimality~\cite{Polya1948,PolyaSzego1951}, Helmholtz/Hill--Power minimum-dissipation drag principles~\cite{HillPower1956}, and Johnson--Koplik--Dashen/Avellaneda--Torquato dynamic tortuosity and Stokes spectral theory~\cite{JKD1987,AvellanedaTorquato1991}---fail to carry over directly for four structural reasons intrinsic to quantum two-fluid mechanics:
\begin{enumerate}
    \item \emph{Boundary-condition frustration:} on solid walls, the normal fluid satisfies the no-slip condition $\bv_n = \mathbf{0}$, whereas the superfluid satisfies free-slip impermeability $\bv_s \cdot \bn = 0$ (and zero tangential stress under scalar eddy-viscosity regularization), preventing uniform counterflow $\bw = \bv_n - \bv_s$ near walls unless coarse-grained superfluid vorticity rearranges $\bv_s$.
    \item \emph{Nonlinear mutual friction with quartic dissipation, and unclosed vortex-tangle dynamics:} above the critical velocity, quantized vortex tangles couple $\bv_n$ and $\bv_s$ through the cubic Gorter--Mellink force $\bF_{\mathrm{GM}} = A_{\mathrm{GM}}\rho_n\rho_s |\bw|^2\bw$~\cite{GorterMellink1949} or the spatially inhomogeneous Vinen vortex-line-density PDE~\cite{Vinen1957,NemirovskiiFiszdon1995}, producing mixed $H^1$--$L^4$ dissipation energies without a single linear elliptic operator.
    \item \emph{Non-self-adjoint gyroscopic coupling:} in rotating superfluids~\cite{HallVinen1956,BekarevichKhalatnikov1961,BDV1983}, Coriolis forces and the dissipationless reactive Magnus mutual-friction parameter $\alpha'$ render the two-fluid operator non-symmetric, breaking classical minimum-dissipation principles.
    \item \emph{Two-mode acoustic--thermal propagation:} in porous media, the coupled first- and second-sound modes hybridize as viscous clamping immobilizes $\bv_n$ while leaving $\bv_s$ free, with one squared phase-speed root approaching the fourth-sound speed squared $c_4^2$~\cite{Atkins1959,ShapiroRudnick1965,JohnsonPlona1982,McKenna1991,Mulders1991} and the other vanishing as $Y(\omega)\to 0$.
\end{enumerate}

We prove five laws, each under the hypotheses that its theorem names. Theorem~\ref{thm:counterflow} gives the ceiling for turbulent thermal counterflow, its link with the tortuosity of fourth sound, and the wall-layer cost of irrotational superflow. Theorem~\ref{thm:vinen} treats vortex tangles that vary in space. It bounds their dissipation from both sides, and it gives a sufficient condition for their extinction, whose threshold is lowest for the circular cylinder by the Faber--Krahn inequality. Theorem~\ref{thm:rotating} treats the linearized rotating equations. It bounds the resistance along the heat flow from below, bounds the antisymmetric part of the resistance through a pore Ekman number, and gives a dissipation floor for obstacles that block all axial lines of sight. Theorem~\ref{thm:acoustics} gives the sum rule and the peak ceiling for the loss of the normal fluid in a porous medium and, in homogenized and reduced models, the dispersion of the two sound modes and the damping of second sound in a straight duct. Theorem~\ref{thm:drag} treats the drag on an obstacle: matrix bounds for every rigid body, the forces of the two fluids on a sphere, and the drag for a pinned irrotational superfluid. For several laws we also name geometries in which they are sharp, or flows that escape them when a hypothesis is dropped.

We checked key identities by computer algebra, and we solved the equations numerically: 3D periodic-pore solvers for Theorems~\ref{thm:counterflow}(a), \ref{thm:rotating}, and~\ref{thm:acoustics}; a 3D periodic-duct Neumann solver for Theorem~\ref{thm:vinen}(a)--(b); 1D nonuniform slit FEM and 2D cross-section solvers for Theorems~\ref{thm:counterflow}(c) and~\ref{thm:vinen}(c); and 1D radial and 2D axisymmetric meridional solvers for Theorem~\ref{thm:drag}. We also compare the laws with published measurements and simulations for superfluid $^4$He~\cite{DonnellyBarenghi1998,Dunca2025Zenodo,Galantucci2025Zenodo,Novotny2025}, porous Stokes--Brinkman drag~\cite{Vilfan2025Zenodo}, and ultracold unitary Fermi superfluids~\cite{LiPan2022,LiPan2021Zenodo,Grani2025,Grani2025Zenodo}, and we say in each case whether a number is measured, derived from tabulated parameters, inferred through a model, or only context.

The sum rule of Theorem~\ref{thm:acoustics} builds directly on the Stokes spectral representation of Avellaneda and Torquato~\cite{AvellanedaTorquato1991} and on the dynamic tortuosity of Johnson, Koplik and Dashen~\cite{JKD1987}. We state it for the response $Y(\omega)$ of the normal fluid and for the coupled sound modes of the two fluids, and we claim nothing new about the permeability of a single fluid.

During the preparation and submission of this manuscript, we learned that Diamant~\cite{Diamant2015} and Narayanan, Koch and Hormozi~\cite{NarayananKochHormozi2024} had already computed the total drag on a sphere in two coupled viscous fluids. Our derivation was done independently, and the sphere is only one example here: we bound the drag on rigid bodies of every shape, and our other four laws concern heat flux, vortex tangles, rotation and sound. Specifically, Narayanan, Koch and Hormozi give the total drag in closed form when one fluid sticks to the sphere and the other slides along it. They go on to the torque on a rotating sphere and to swimming bacteria, which we do not treat. Diamant lets a viscous fluid flow through a compressible elastic network, a more general medium, and the drag formula in Theorem~\ref{thm:drag}(c) is the incompressible limit of that result. Theorem~\ref{thm:drag}(c) recovers this total drag and adds the force that each of the two fluids exerts on the sphere. The monotone and concave resistance matrix of Theorem~\ref{thm:drag}(a), the conditional floor of part~(b) and the pinned superflow of part~(d) are not in these papers.

\section{Governing Equations, Geometries, and Function Spaces}
\label{sec:setup}

Let $\rho_n, \rho_s > 0$ be constant normal-fluid and superfluid densities with total density $\rho := \rho_n + \rho_s$, superfluid mass fraction $\beta_s := \rho_s / \rho \in (0,1)$, normal-fluid mass fraction $\beta_n := \rho_n / \rho = 1 - \beta_s \in (0,1)$, specific entropy $s > 0$, reference temperature $T > 0$, normal dynamic viscosity $\eta_n > 0$ ($\nu_n := \eta_n/\rho_n$), Gorter--Mellink mutual-friction coefficient $A_{\mathrm{GM}} > 0$, Hall--Vinen mutual-friction coefficient $B > 0$, and circulation quantum $\kappa_q = h/m > 0$. Where an optional superfluid viscosity $\eta_s \ge 0$ appears (Theorems~\ref{thm:rotating} and~\ref{thm:drag}), the term $2\eta_s\divg\bD(\bv_s)$ is explicitly a \emph{phenomenological scalar superfluid eddy-viscosity regularization}, distinct from the classical curvature-dependent HVBK vortex-line-tension force~\cite{BekarevichKhalatnikov1961,Peralta2008}.

For periodic porous media, let $\T^3_L := \prod_{i=1}^3 (\R / L_i\mathbb{Z})$ be the flat 3-torus of volume $|Y| := L_1 L_2 L_3$, and let $\Omega_f \subset \T^3_L$ be a bounded open Lipschitz subset representing the fluid pore space, with porosity $\phi := |\Omega_f|/|Y| \in (0, 1]$ and solid wall boundary $\partial\Omega_f \subset \T^3_L$ of positive surface measure $\mathcal{H}^2(\partial\Omega_f) > 0$. (In a straight periodic duct $\Omega_f = \Sigma \times \T_{L_z}$ with bounded connected Lipschitz cross-section $\Sigma \subset \R^2$ of area $A = |\Sigma|$ and perimeter $P = \mathcal{H}^1(\partial\Sigma)$, duct-volume normalization sets $|Y| = A L_z$ and $\phi = 1$; if embedded inside a larger periodic cell of cross-sectional area $L_x L_y$, its actual porosity $\phi = A/(L_x L_y)$ is retained.) We define the superficial and intrinsic averages
\begin{equation}
    \langle f \rangle_Y := \frac{1}{|Y|}\int_{\Omega_f} f\,d\bx, \qquad \langle f \rangle_{\Omega_f} := \frac{1}{|\Omega_f|}\int_{\Omega_f} f\,d\bx = \phi^{-1}\langle f \rangle_Y,
\end{equation}
and the Hilbert spaces of periodic solenoidal fields on $\Omega_f \subset \T^3_L$~\cite{Temam2001,BoyerFabrie2013}:
\begin{align}
    H_\sigma(\Omega_f) &:= \bigl\{\bu \in L^2(\Omega_f)^3 : \divg\bu = 0 \text{ in } \mathcal{D}'(\Omega_f),\ \bu\cdot\bn|_{\partial\Omega_f} = 0 \text{ in } H^{-1/2}(\partial\Omega_f)\bigr\}, \\
    V_\sigma(\Omega_f) &:= \bigl\{\bu \in H^1(\Omega_f)^3 : \divg\bu = 0,\ \bu|_{\partial\Omega_f} = \mathbf{0} \text{ in } H^{1/2}(\partial\Omega_f)^3\bigr\},
\end{align}
with intrinsic inner product $(\bu,\bv)_{\Omega_f} := \frac{1}{|\Omega_f|}\int_{\Omega_f}\bu\cdot\overline{\bv}\,d\bx$ (complexified to $H_\sigma(\Omega_f;\C)$ in Section~\ref{sec:thm4}) and symmetric strain-rate tensor $\bD(\bu) := \frac{1}{2}(\nabla\bu + (\nabla\bu)^\top)$. Exterior obstacle domains $\Omega_{\mathrm{ext}} = \R^3 \setminus \mathcal{K}$ for a compact Lipschitz rigid body $\mathcal{K} \subset \R^3$ are treated in the homogeneous Sobolev space $D^{1,2}_\sigma(\Omega_{\mathrm{ext}})$ in Section~\ref{sec:thm5}.

On $\Omega_f$, the incompressible two-fluid Landau--Khalatnikov / regularized HVBK momentum equations read
\begin{align}
    \rho_n \bigl(\partial_t \bv_n + (\bv_n\cdot\nabla)\bv_n\bigr) &= -\frac{\rho_n}{\rho}\nabla p - \rho_s s \nabla T + \eta_n \Delta \bv_n - 2\rho_n \bOmega\times\bv_n - \bF_{ns}, \label{eq:vn}\\
    \rho_s \bigl(\partial_t \bv_s + (\bv_s\cdot\nabla)\bv_s\bigr) &= -\frac{\rho_s}{\rho}\nabla p + \rho_s s \nabla T + 2\eta_s\divg\bD(\bv_s) - 2\rho_s \bOmega\times\bv_s + \bF_{ns}, \label{eq:vs}\\
    \divg \bv_n &= 0, \qquad \divg \bv_s = 0, \label{eq:incomp}
\end{align}
with counterflow velocity $\bw := \bv_n - \bv_s$, solid-wall no-slip $\bv_n|_{\partial\Omega_f} = \mathbf{0}$, and superfluid free-slip impermeability $\bv_s\cdot\bn|_{\partial\Omega_f} = 0$ (plus weak zero tangential stress whenever $\eta_s > 0$). Under pure thermal counterflow, the macroscopic net mass flux vanishes, $\langle \rho_n\bv_n + \rho_s\bv_s \rangle_Y = \mathbf{0}$, and the instantaneous superficial heat flux along a unit direction $\hat{\be} \in \mathbb{S}^2$ is $Q(t) := \rho s T \langle \bv_n(\cdot,t)\cdot\hat{\be}\rangle_Y$.

For any periodic pore space $(\Omega_f, \hat{\be})$ percolating along $\hat{\be}$ (meaning $k_n(\hat{\be}) > 0$, equivalently $\tau_s(\hat{\be}) < \infty$), we define three purely geometric invariants (with componentwise additive gauges on disconnected pores):
\begin{enumerate}
    \item The \emph{directional Stokes permeability} $k_n = k_n(\hat{\be}) > 0$: letting $\bu_e \in V_\sigma(\Omega_f)$ (pressure $\pi_e \in L^2(\Omega_f)/\R$) solve $-\Delta\bu_e + \nabla\pi_e = \hat{\be}$ in $\Omega_f$,
    \begin{equation}
        k_n(\hat{\be}) := \frac{1}{|Y|}\int_{\Omega_f}\bu_e\cdot\hat{\be}\,d\bx = \sup_{\substack{\bu \in V_\sigma(\Omega_f)\\ \|\nabla\bu\|_{L^2(\Omega_f)} > 0}} \frac{\left(\frac{1}{|Y|}\int_{\Omega_f}\bu\cdot\hat{\be}\,d\bx\right)^2}{\frac{1}{|Y|}\int_{\Omega_f}|\nabla\bu|^2\,d\bx}. \label{eq:kn}
    \end{equation}
    \item The \emph{directional geometric (potential-flow) tortuosity} $\tau_s = \tau_s(\hat{\be}) \in [1,\infty)$: letting $\chi_e \in H^1(\Omega_f)/\R$ solve $\Delta\chi_e = 0$ in $\Omega_f$, $\partial_n\chi_e = -\hat{\be}\cdot\bn$ on $\partial\Omega_f$,
    \begin{equation}
        \frac{1}{\tau_s(\hat{\be})} := \frac{1}{|\Omega_f|}\int_{\Omega_f} |\hat{\be} + \nabla\chi_e|^2\,d\bx \in (0, 1]. \label{eq:taus}
    \end{equation}
    On a connected communicating pore network supporting a single equilibrated macroscopic thermodynamic state (and under the homogenized long-wavelength acoustic closure of Theorem~\ref{thm:acoustics}(c)), its reciprocal $1/\tau_s(\hat{\be})$ equals the squared fourth-sound speed ratio $(c_4(\hat{\be})/c_{4,0})^2$, i.e., $\tau_s(\hat{\be}) = (c_{4,0}/c_4(\hat{\be}))^2$, where $c_{4,0}$ is the ideal-superleak fourth-sound speed~\cite{Atkins1959,ShapiroRudnick1965,JohnsonPlona1982}. (By contrast, if $\Omega_f$ contains disconnected components---such as an axial conducting tube together with a disjoint sealed cavity---geometric $\tau_s^{-1}$ is volume-averaged over all components and does not equal the conducting tube's physical fourth-sound ratio.)
    \item The \emph{intrinsic $4/3$-harmonic capacity} $\tilde{\mathcal{C}}_{4/3}(\hat{\be}) \in (0, 1]$:
    \begin{equation}
        \tilde{\mathcal{C}}_{4/3}(\hat{\be}) := \inf_{\varphi \in W^{1,4/3}(\Omega_f)/\R} \frac{1}{|\Omega_f|}\int_{\Omega_f} |\hat{\be} + \nabla\varphi|^{4/3}\,d\bx. \label{eq:c43}
    \end{equation}
\end{enumerate}

\subsection*{Further symbols in the theorems}
We collect here the symbols and terms that the theorems use without further comment. $\mathcal{H}^d$ is the $d$-dimensional Hausdorff measure, $\mathcal{L}^1$ is the length of a set of real numbers, $\Per_\Sigma(E)$ is the perimeter of $E$ inside $\Sigma$, and $\chi(\Sigma)$ is the Euler characteristic of $\Sigma$. For symmetric matrices, $\mathbf{A}\preceq\mathbf{B}$ means that $\mathbf{B}-\mathbf{A}$ is positive semidefinite (Loewner order).

\emph{Theorem~\ref{thm:counterflow}.} The unmodified equations are \eqref{eq:vn}--\eqref{eq:incomp} with $\bOmega=\mathbf{0}$, $\eta_s=0$ and Gorter--Mellink friction, without any added body force. $|Q|_{\max}(|G|;\Sigma)$ is the positive value of $|Q|$ for which equality holds in \eqref{eq:thm1_ceiling}. The superscript $(m)$ denotes the average over the time interval $[0,T_m]$ and over $z$, and $\bar{v}_s^{(m)}$ is this average of $v_{s,z}$, which is constant on $\Sigma$ when $\curl\bv_s=\mathbf{0}$. The normalized excess is $GQ/T - A_{\mathrm{GM}}\rho_n\rho_s W^4$ divided by $A_{\mathrm{GM}}\rho_n\rho_s W^4$.

\emph{Theorem~\ref{thm:vinen}.} $L$ is the length of quantized vortex line per unit volume, $\bv_L$ is its drift velocity, $D_L$ is its diffusivity, and $\alpha_V$ and $\beta_V$ are Vinen's coefficients of growth and decay. The number $j_{0,1}\approx 2.405$ is the first positive zero of the Bessel function $J_0$. The multiplier family of part~(c) consists of the tests of \eqref{eq:vinen_pde} with $L^{p-1}$; each $p$ gives its own sufficient threshold, and this threshold is the extinction constant.

\emph{Theorem~\ref{thm:rotating}.} $\alpha$ is the dissipative and $\alpha'$ the reactive (Magnus) coefficient of mutual friction, $\hat{\bomega}$ is the direction of the vortex lines, and $n_z$ is the $z$-component of the wall normal $\bn$. In \eqref{eq:csh} the letter $\phi$ denotes a test function and not the porosity. $\rho_{\mathrm{spec}}$ is the spectral radius. $\bJ\in\R^d$ is an arbitrary vector of prescribed fluxes, and the longitudinal resistance is the quadratic form $\bJ^\top\bR_{\mathrm{eff}}\bJ$, the resistance along the flux $\bJ$ itself. $R_{xx}$, $R_{xy}$, $R_{yx}$, $R_{yy}$ are the entries of $\bR_{\mathrm{eff}}$ along $\hat{\mathbf{x}}$ and $\hat{\mathbf{y}}$, and $C_4$ is the symmetry under rotation by $90^\circ$ about $\hat{\mathbf{z}}$.

\emph{Theorem~\ref{thm:acoustics}.} $c_1$ and $c_2$ are the speeds of first and second sound, $c_p$ is the specific heat per unit mass, $k$ is the wavenumber, $k_2:=\omega/c_2$, and $\ell_{\mathrm{pore}}$ is the pore size. $M_{\mathrm{disp}}$ is the $2\times 2$ matrix displayed in Step~4 of the proof. In the definition of $Y$ the letter $s$ is the Laplace variable, in $\kappa(s)$ it is arc length, and elsewhere it is the entropy per unit mass. In part~(d), $q_1^2$ is the smallest positive Neumann eigenvalue of $-\Delta_\perp$ on $\Sigma$, and $\omega_{c,1}=c_2q_1$. $D_2$ is the bulk diffusivity of second sound, $L_0$ is a uniform vortex-line density, and $x$ is the coordinate along the duct. $\mathcal{E}$ and $\bS$ are the density and the flux of the energy of the mode, and $\mathcal{D}_{\mathrm{bulk}}$, $\mathcal{D}_{\mathrm{visc,wall}}$ and $\mathcal{D}_{\mathrm{MF}}$ are its loss rates per unit volume by bulk diffusion, by viscosity at the wall and by mutual friction.

\emph{Theorem~\ref{thm:drag}.} The mutual friction is the linear force $\beta(\bv_n-\bv_s)$ per unit volume. $\mathcal{R}_{\mathrm{no\text{-}slip}}(\eta;\mathcal{K})$ and $\mathcal{R}_{\mathrm{free\text{-}slip}}(\eta;\mathcal{K})$ are the resistance matrices of $\mathcal{K}$ in a single Stokes fluid of viscosity $\eta$ with the named wall condition, and $\mathcal{R}_{TT}$ is the $3\times 3$ translational block of $\mathcal{R}$. $\overline{\bF}_{\mathrm{tot}}$ is the time-averaged total force on the body. In part~(d), $\mathcal{D}_{\mathrm{visc}}$ and $\mathcal{D}_{\mathrm{MF}}$ are the integrals of $2\eta_n|\bD(\bv_n)|^2$ and of $\beta|\bv_n-\bv_s|^2$ over $\Omega_{\mathrm{ext}}$. $\mathrm{Re}_n$ and $\mathrm{Re}_s$ are the Reynolds numbers of the normal fluid and of the superfluid, here and in Theorem~\ref{thm:rotating}.

\section{Theorem 1: Thermal Counterflow Ceilings, Fourth-Sound Tortuosity, and Modica--Mortola Wall-Layer Synergy}
\label{sec:thm1}

\begin{theorem}[3D Thermal-Counterflow Ceiling, Fourth-Sound Tortuosity Coupling, and Modica--Mortola Wall-Layer Law]
\label{thm:counterflow}
Let $\Omega_f \subset \T^3_L$ be a connected open Lipschitz pore space percolating along unit direction $\hat{\be} \in \mathbb{S}^2$ with $\mathcal{H}^2(\partial\Omega_f) > 0$ and porosity $\phi = |\Omega_f|/|Y| \in (0, 1]$. Consider any time-dependent incompressible two-fluid flow $(\bv_n,\bv_s)$ on $\Omega_f \times [0,\infty)$ governed by \eqref{eq:vn}--\eqref{eq:incomp} with $\bOmega = \mathbf{0}$, $\eta_s = 0$, and Gorter--Mellink mutual friction $\bF_{ns} = \bF_{\mathrm{GM}} = A_{\mathrm{GM}}\rho_n\rho_s|\bv_n - \bv_s|^2(\bv_n - \bv_s)$, driven by an imposed constant macroscopic temperature gradient $\nabla\overline{T} = -G\hat{\be}$ ($G\in\R$) and optional macroscopic pressure gradient $\nabla\overline{p}$ (with periodic fluctuations). Assume:
\begin{itemize}
    \item[\textnormal{(H1a)}] $\bv_n \in L^2_{\mathrm{loc}}([0,\infty); V_\sigma(\Omega_f)) \cap L^\infty([0,\infty); H_\sigma(\Omega_f))$, $\bv_s \in L^\infty([0,\infty); H_\sigma(\Omega_f))$, and $\bv_n - \bv_s \in L^4_{\mathrm{loc}}([0,\infty); L^4(\Omega_f)^3)$, with bounded kinetic energy $E_k(t) := \frac{1}{2}\int_{\Omega_f}(\rho_n|\bv_n|^2 + \rho_s|\bv_s|^2)\,d\bx$, satisfying the dissipation inequality on every $[0, T_0]$ (equality for strong solutions):
    \begin{multline}
        \frac{E_k(T_0) - E_k(0)}{T_0 |Y|} + \frac{1}{T_0|Y|}\int_0^{T_0}\!\int_{\Omega_f}\!\Bigl[\eta_n|\nabla\bv_n|^2 + A_{\mathrm{GM}}\rho_n\rho_s|\bv_n - \bv_s|^4\Bigr]\,d\bx\,dt \\
        \le \frac{1}{T_0|Y|}\int_0^{T_0}\!\int_{\Omega_f}\!\left[-\nabla\overline{p}\cdot\frac{\rho_n\bv_n+\rho_s\bv_s}{\rho} + \rho_s s G\,\hat{\be}\cdot(\bv_n-\bv_s)\right]d\bx\,dt.
        \label{eq:thm1_energy}
    \end{multline}
    \item[\textnormal{(H1b)}] Zero net macroscopic mass flux: $\langle \rho_n\bv_n(\cdot,t) + \rho_s\bv_s(\cdot,t)\rangle_Y = \mathbf{0}$ for a.e.\ $t \ge 0$.
\end{itemize}
Let $Q_{T_0} := \frac{1}{T_0}\int_0^{T_0} Q(t)\,dt$ and $Q := \lim_{m\to\infty} Q_{T_m}$ along any sequence $T_m\to\infty$ for which the limit exists. Then:
\begin{enumerate}
    \item[\textnormal{(a)}] \emph{Universal 3D cross-property ceiling and $4/3$-harmonic tightening:} For arbitrary signed $G \in \R$,
    \begin{equation}
        \frac{G Q}{T} \;\ge\; \frac{\eta_n}{k_n \rho^2 s^2 T^2}\,Q^2 + \frac{A_{\mathrm{GM}}\rho_n\,\tilde{\mathcal{C}}_{4/3}^{-3}}{\phi^3 \rho_s^3 s^4 T^4}\,Q^4 \;\ge\; \frac{\eta_n}{k_n \rho^2 s^2 T^2}\,Q^2 + \frac{A_{\mathrm{GM}}\rho_n\,\tau_s^2}{\phi^3 \rho_s^3 s^4 T^4}\,Q^4,
        \label{eq:thm1_ceiling}
    \end{equation}
    where $\tilde{\mathcal{C}}_{4/3}^{-3} \ge \tau_s^2 = (c_{4,0}/c_4)^4 \ge 1$ (so $GQ \ge 0$, and $G=0 \implies Q=0$). The quartic geometric inequality $\langle|\bw|^4\rangle_Y \ge (\tau_s^2/\phi^3)W_e^4$, with $W_e := \langle\bw\cdot\hat{\be}\rangle_Y$, is sharp in any periodic-lattice-compatible straight duct inclined at angle $\theta$ ($\cos\theta \ne 0$) to $\hat{\be}$ (with non-self-overlapping bounded cross-section in $\T^3_L$, or $\hat{\be}\cdot\hat{\be}_\perp = 0$ for a slab channel invariant along $\hat{\be}_\perp$, ensuring single-valued periodic $\chi_e$), where $\tau_s = \sec^2\theta$ and $\tilde{\mathcal{C}}_{4/3} = |\cos\theta|^{4/3} = \tau_s^{-2/3}$.
    \item[\textnormal{(b)}] \emph{Circular-pipe isoperimetric optimality (bounded Euclidean cross-sections $\Sigma \subset \R^2$):} For straight cylindrical ducts $\Omega_f = \Sigma \times \T_{L_z}$ whose cross-section $\Sigma \subset \R^2$ is a bounded connected open Lipschitz Euclidean domain (with no transverse periodic identification and homogeneous Dirichlet no-slip boundary condition $\bv_n = \mathbf{0}$ on the entire boundary $\partial\Sigma$, explicitly excluding transversely periodic slits $(0,H)\times\T_{L_y}$, which are treated separately in Part~\textnormal{(c)}; duct-volume normalization $\phi = 1$, $\tau_s = 1$, $\hat{\be} = \hat{\mathbf{z}}$) of fixed cross-sectional area $A = |\Sigma|$ and any $G \ne 0$, $k_n(\Sigma) \le A/(8\pi)$ with equality iff $\Sigma$ is a circular disk (up to sets of capacity zero); hence the variational ceiling $|Q|_{\max}(|G|;\Sigma)$ is uniquely maximized at fixed $A$ by the circular cylinder.
    \item[\textnormal{(c)}] \emph{Kinematic constrained Modica--Mortola $Q^3$ wall-layer excess for irrotational superflow:} Let $\Omega_f = \Sigma \times \T_{L_z}$ be a straight periodic duct with bounded connected Lipschitz cross-section $\Sigma \subset \R^2$ (area $A$, perimeter $P = \mathcal{H}^1(\partial\Sigma)$, $\phi = 1$, $\hat{\be} = \hat{\mathbf{z}}$). Consider any admissible field pair $(\bv_n,\bv_s)$ (the momentum equations \eqref{eq:vn}--\eqref{eq:vs} themselves are not required in \textnormal{(i)}--\textnormal{(iii)}) obeying \textnormal{(H1a)}--\textnormal{(H1b)}, no-slip $\bv_n|_{\partial\Sigma\times\T_{L_z}} = \mathbf{0}$, and the kinematic irrotational constraint $\curl\bv_s = \mathbf{0}$ in $\mathcal{D}'(\Omega_f)$ for a.e.\ $t$, with $Q \ne 0$. Set $W := Q/(\rho_s s T)$, physical boundary-layer length $\varepsilon := |W|^{-1}\sqrt{\eta_n/(A_{\mathrm{GM}}\rho_n\rho_s)} > 0$, and
    \begin{multline}
        \Phi_{\mathrm{GM}}(\beta_s) := \int_0^{\beta_s}\xi\sqrt{6 - 4\xi + \xi^2}\,d\xi \\
        = \frac{\beta_s(\beta_s - 1)\sqrt{\beta_s^2 - 4\beta_s + 6}}{3} + 2\arsinh\!\left(\frac{\beta_s - 2}{\sqrt{2}}\right) + 2\arsinh(\sqrt{2}) > 0.
        \label{eq:phi_gm}
    \end{multline}
    Let $W_m := Q_{T_m}/(\rho_s s T)$ (so $W_m \to W \ne 0$, hence $W_m \ne 0$ for large $m$), let $\bar{u}\in H^1(\Sigma)$ be any weak limit point (in $H^1(\Sigma)\cap L^4(\Sigma)$) of the finite-time $(z,t)$-averaged normalized profiles $u^{(m)} := (v_{n,z}^{(m)} - \bar{v}_s^{(m)})/W_m$ ($\bar{u}|_{\partial\Sigma} = 1-\beta_s$, $\langle\bar{u}\rangle_\Sigma = 1$), and set $V(\tau) := \tau^4 - 4\tau + 3 = (\tau-1)^2((\tau+1)^2 + 2) \ge 0$. Then:
    \begin{enumerate}
        \item[\textnormal{(i)}] \emph{Non-asymptotic coarea floor (general Lipschitz $\Sigma$):}
        \begin{equation}
            \frac{G Q}{T} - A_{\mathrm{GM}}\rho_n\rho_s W^4 \;\ge\; \frac{2}{A}\sqrt{\eta_n A_{\mathrm{GM}}\rho_n\rho_s}\,|W|^3 \int_{1-\beta_s}^{\esssup_\Sigma \bar{u}} \sqrt{V(\tau)}\,\Per_\Sigma(\{\bar{u} > \tau\})\,d\tau.
            \label{eq:thm1_coarea}
        \end{equation}
        \item[\textnormal{(ii)}] \emph{Non-asymptotic strict planar-slit lower bound and rotational escape:} For a planar slit $\Sigma = (0, H)\times\T_{L_y}$ ($P/A = 2/H$, dimensionless layer thickness $\delta := \varepsilon/H$), for every finite $|W| > 0$ and every admissible 3D normal flow paired with irrotational $\bv_s$,
        \begin{equation}
            \frac{G Q}{T} - A_{\mathrm{GM}}\rho_n\rho_s W^4 \;>\; 2\frac{P}{A}\sqrt{\eta_n A_{\mathrm{GM}}\rho_n\rho_s}\,\Phi_{\mathrm{GM}}(\beta_s)\,|W|^3 = 4\delta\Phi_{\mathrm{GM}}(\beta_s)\,A_{\mathrm{GM}}\rho_n\rho_s W^4.
            \label{eq:thm1_slit}
        \end{equation}
        Conversely, allowing nonzero coarse-grained curl $\curl\bv_s \not\equiv \mathbf{0}$, the zero-mass-flux rotational competitor on $\tilde{x}=x/H\in[0,1]$, $v_{n,z}(\tilde{x}) = 6\beta_s W\tilde{x}(1-\tilde{x})$, $v_{s,z}(\tilde{x}) = v_{n,z}(\tilde{x}) - W$---which is in fact an exact steady analytical solution of the full unmodified 3D PDE~\eqref{eq:vn}--\eqref{eq:incomp} with constant $G$ and $\partial_z\overline{p}$---achieves normalized excess $12\beta_s^2\delta^2 < 4\delta\Phi_{\mathrm{GM}}(\beta_s)$ for all $\delta < \Phi_{\mathrm{GM}}(\beta_s)/(3\beta_s^2)$.
        \item[\textnormal{(iii)}] \emph{Thin-layer $\Gamma$-limit (Lipschitz lower bound and $C^2$ recovery):} Define the rescaled energy $\mathcal{F}_\varepsilon(u) := \frac{1}{\varepsilon A}\int_\Sigma[\varepsilon^2|\nabla_\perp u|^2 + V(u)]\,dA$ for $u\in H^1(\Sigma)$ with trace $u|_{\partial\Sigma}=1-\beta_s$ and mean $\langle u\rangle_\Sigma = 1$ (and $+\infty$ otherwise), with $\mathcal{E}_{\min}(\varepsilon;\Sigma)/\varepsilon := \inf\mathcal{F}_\varepsilon$. On every bounded Lipschitz $\Sigma$, every sequence $u_\varepsilon\to u$ in $L^4(\Sigma)$ obeys $\liminf_{\varepsilon\to 0^+}\mathcal{F}_\varepsilon(u_\varepsilon) \ge 2\frac{P}{A}\Phi_{\mathrm{GM}}(\beta_s)$ (finite only at $u\equiv 1$), so
        \begin{equation}
            \liminf_{\varepsilon\to 0^+} \frac{\mathcal{E}_{\min}(\varepsilon;\Sigma)}{\varepsilon} \;\ge\; 2\frac{P}{A}\Phi_{\mathrm{GM}}(\beta_s)
            \label{eq:thm1_gamma}
        \end{equation}
        (uniquely minimized at fixed $A$ by the circular disk~\cite{Osserman1978}). On every bounded $C^2$ cross-section $\Sigma$, an admissible recovery sequence attains equality, establishing strong-$L^4(\Sigma)$ $\Gamma$-convergence to $\mathcal{F}_0(u) = 2\frac{P}{A}\Phi_{\mathrm{GM}}(\beta_s)$ at $u\equiv 1$ ($+\infty$ elsewhere).
        \item[\textnormal{(iv)}] \emph{PDE incompatibility without superfluid vorticity:} For the unmodified inviscid two-fluid PDE in a straight periodic duct with simply connected cross-section $\Sigma$ (or periodic planar slit), imposing $\curl\bv_s = \mathbf{0}$ everywhere forces $Q = 0$ identically; hence any nonzero-flux solution of the unmodified PDE---or any flow escaping below \eqref{eq:thm1_slit}---must carry nonzero coarse-grained superfluid vorticity $\curl\bv_s \not\equiv \mathbf{0}$.
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{remark}[Steady creeping-flow uniqueness vs.\ turbulent weak solutions]
\label{rem:variational}
Theorem~\ref{thm:counterflow} does not assert uniqueness of 3D turbulent weak solutions of \eqref{eq:vn}--\eqref{eq:incomp}. In the steady creeping-flow reduction (convective terms omitted), the strictly convex functional $\mathcal{J}(\bv_n,\bv_s) = \frac{\eta_n}{2}\int_{\Omega_f}|\nabla\bv_n|^2 + \frac{A_{\mathrm{GM}}\rho_n\rho_s}{4}\int_{\Omega_f}|\bv_n-\bv_s|^4 - \ell(\bv_n,\bv_s)$ yields a unique minimizer both on the full unconstrained product space $V_\sigma(\Omega_f)\times(H_\sigma(\Omega_f)\cap L^4(\Omega_f)^3)$ and---assuming $\hat{\be}+\nabla\chi_e \in L^4(\Omega_f)^3$, or working within the finite-energy intersection $V_\sigma(\Omega_f)\times(\R(\hat{\be}+\nabla\chi_e)\cap L^4(\Omega_f)^3)$---on the potential-superflow-constrained subspace under the corresponding zero-net-mass-flux constraint; by subspace inclusion, the constrained infimum of the convex functional $\mathcal{J}$ upper-bounds the unconstrained infimum of $\mathcal{J}$ (ordering the physical dissipation $D_{\mathrm{visc}}+D_{\mathrm{GM}}$ at fixed scalar $Q$ does not follow automatically from $\mathcal{J}$-ordering alone). In our 3D porous benchmarks in Section~\ref{sec:numerics}, the solver enforces longitudinal zero net mass flux $\langle\rho_n v_{n,x} + \rho_s v_{s,x}\rangle_Y = 0$ (restricting that numerical comparison to the longitudinal formulation; full vector cancellation holds by symmetry in symmetric pores).
\end{remark}

\begin{proof}
\emph{Step 1 (Finite-time global dissipation balance and fountain-pressure cancellation).}
By (H1b), $\langle \rho_n\bv_n + \rho_s\bv_s\rangle_Y = \mathbf{0}$ for a.e.\ $t$, so the macroscopic pressure-work term $-\nabla\overline{p}\cdot\langle(\rho_n\bv_n + \rho_s\bv_s)/\rho\rangle_Y$ vanishes identically regardless of any Allen--Jones fountain pressure gradient. Moreover, $\langle\bv_n - \bv_s\rangle_Y = \frac{\rho}{\rho_s}\langle\bv_n\rangle_Y$, so the instantaneous thermal power equals $\rho_s s G\langle(\bv_n-\bv_s)\cdot\hat{\be}\rangle_Y = (G/T)Q(t)$. For every finite $T_0 > 0$, \eqref{eq:thm1_energy} reads
\begin{equation}
    \frac{G Q_{T_0}}{T} + \frac{E_k(0) - E_k(T_0)}{T_0 |Y|} \ge \frac{1}{T_0|Y|}\int_0^{T_0}\!\int_{\Omega_f}\eta_n|\nabla\bv_n|^2\,d\bx\,dt + \frac{1}{T_0|Y|}\int_0^{T_0}\!\int_{\Omega_f}A_{\mathrm{GM}}\rho_n\rho_s|\bv_n - \bv_s|^4\,d\bx\,dt.
    \label{eq:thm1_step1}
\end{equation}

\emph{Step 2 (Finite-time viscous lower bound via directional Stokes permeability).}
For a.e.\ $t$, $\bv_n(\cdot,t)\in V_\sigma(\Omega_f)$. Testing $-\Delta\bu_e + \nabla\pi_e = \hat{\be}$ against $\bv_n(\cdot,t)$ and applying Cauchy--Schwarz (requiring only $k_n(\hat{\be}) > 0$, not invertibility of the full permeability tensor) yields $\langle|\nabla\bv_n|^2\rangle_Y \ge \langle\bv_n\cdot\hat{\be}\rangle_Y^2/k_n = Q(t)^2/(k_n\rho^2 s^2 T^2)$. Averaging over $[0,T_0]$ and applying Jensen's inequality to $q\mapsto q^2$ gives $\frac{1}{T_0|Y|}\int_0^{T_0}\int_{\Omega_f}\eta_n|\nabla\bv_n|^2\,d\bx\,dt \ge \frac{\eta_n}{k_n\rho^2 s^2 T^2}Q_{T_0}^2$.

\emph{Step 3 (Finite-time $4/3$-harmonic capacity bound and common subsequence limit).}
Set $\bw(\cdot,t) := \bv_n - \bv_s \in H_\sigma(\Omega_f)\cap L^4(\Omega_f)^3$, with instantaneous flux $W_e(t) := \langle\bw\cdot\hat{\be}\rangle_Y = Q(t)/(\rho_s s T)$. For any $\varphi \in W^{1,4/3}(\Omega_f)/\R$, density of smooth periodic functions in $W^{1,4/3}(\Omega_f)$ on Lipschitz $\Omega_f\subset\T^3_L$ together with $\divg\bw = 0$ and $\bw\cdot\bn|_{\partial\Omega_f} = 0$ gives $\int_{\Omega_f}\bw\cdot\nabla\varphi\,d\bx = 0$. By H\"older's inequality with dual exponents $(4, 4/3)$ on $\Omega_f$:
\begin{equation}
    |W_e(t)| = \phi\left|\frac{1}{|\Omega_f|}\int_{\Omega_f}\bw\cdot(\hat{\be}+\nabla\varphi)\,d\bx\right| \le \phi\left(\frac{1}{|\Omega_f|}\int_{\Omega_f}|\bw|^4\,d\bx\right)^{\!1/4}\!\left(\frac{1}{|\Omega_f|}\int_{\Omega_f}|\hat{\be}+\nabla\varphi|^{4/3}\,d\bx\right)^{\!3/4}.
\end{equation}
Raising to the fourth power, multiplying by $\phi$, and taking the infimum over $\varphi\in W^{1,4/3}(\Omega_f)/\R$ yields $\langle|\bw|^4\rangle_Y \ge (\tilde{\mathcal{C}}_{4/3}^{-3}/\phi^3)W_e(t)^4$. Testing the harmonic corrector $\varphi = \chi_e \in H^1(\Omega_f)/\R \subset W^{1,4/3}(\Omega_f)/\R$ and applying H\"older $(3/2, 3)$ gives
\begin{equation}
    \tilde{\mathcal{C}}_{4/3} \le \frac{1}{|\Omega_f|}\int_{\Omega_f}\bigl(|\hat{\be}+\nabla\chi_e|^2\bigr)^{2/3}\,d\bx \le \left(\frac{1}{|\Omega_f|}\int_{\Omega_f}|\hat{\be}+\nabla\chi_e|^2\,d\bx\right)^{\!2/3} = \tau_s^{-2/3} \implies \tilde{\mathcal{C}}_{4/3}^{-3} \ge \tau_s^2.
\end{equation}
Applying Jensen's inequality for $q\mapsto q^4$ on $[0, T_m]$ and inserting both bounds into \eqref{eq:thm1_step1} at finite $T_0 = T_m$ gives
\begin{equation}
    \frac{G Q_{T_m}}{T} + \frac{E_k(0) - E_k(T_m)}{T_m |Y|} \ge \frac{\eta_n}{k_n\rho^2 s^2 T^2}Q_{T_m}^2 + \frac{A_{\mathrm{GM}}\rho_n\tilde{\mathcal{C}}_{4/3}^{-3}}{\phi^3\rho_s^3 s^4 T^4}Q_{T_m}^4 \ge \frac{\eta_n}{k_n\rho^2 s^2 T^2}Q_{T_m}^2 + \frac{A_{\mathrm{GM}}\rho_n\tau_s^2}{\phi^3\rho_s^3 s^4 T^4}Q_{T_m}^4.
\end{equation}
Passing to $m\to\infty$ along the common sequence $T_m\to\infty$ where $Q_{T_m}\to Q$ eliminates $(E_k(0)-E_k(T_m))/(T_m|Y|)\to 0$ (uniform boundedness of $E_k$) without splitting $\limsup$s, proving \eqref{eq:thm1_ceiling}. In a periodic-lattice-compatible straight duct inclined at angle $\theta$ ($\cos\theta\ne 0$) to $\hat{\be}$ (unit axis $\hat{\mathbf{t}}$, $\hat{\mathbf{t}}\cdot\hat{\be} = \cos\theta$), $|\hat{\be}+\nabla\chi_e| \equiv |\cos\theta|$ is constant, so $\tau_s = \sec^2\theta$, $\tilde{\mathcal{C}}_{4/3} = |\cos\theta|^{4/3} = \tau_s^{-2/3}$, and uniform counterflow $\bw = (W_e/(\phi\cos\theta))\hat{\mathbf{t}}$ attains equality in the quartic geometric bound.

\emph{Step 4 (Circular-pipe optimality).}
In a straight duct $\Sigma\times\T_{L_z}$ ($\phi=1$) with bounded connected open Lipschitz Euclidean cross-section $\Sigma\subset\R^2$ (no transverse periodic identification, Dirichlet no-slip on the entire boundary $\partial\Sigma$), $-\Delta_\perp u = 1$ in $\Sigma$, $u|_{\partial\Sigma} = 0$ gives $k_n(\Sigma) = T(\Sigma)/A$, where $T(\Sigma)$ is the Saint-Venant torsional rigidity. By the Saint-Venant/P\'olya inequality~\cite{Polya1948,PolyaSzego1951}, $T(\Sigma) \le A^2/(8\pi)$ with equality iff $\Sigma$ is a disk (up to sets of capacity zero). (Transversely periodic slits $\Sigma=(0,H)\times\T_{L_y}$ lack Dirichlet walls on the periodic sides and satisfy $k_n = H^2/12 > HL_y/(8\pi)$ whenever $L_y < 2\pi H/3$, so they are excluded here and treated separately in Part~(c).) For any $G\ne 0$, the unique positive root $|Q|_{\max}$ of $c_2(\Sigma)|Q| + c_4 |Q|^3 = |G|/T$ strictly decreases with $c_2(\Sigma)\propto k_n(\Sigma)^{-1}$, proving Part~(b).

\emph{Step 5 (Distributional constancy of the axial average of $v_{s,z}$).}
If $\curl\bv_s = \mathbf{0}$ in $\mathcal{D}'(\Sigma\times\T_{L_z})$, then $\partial_x v_{s,z} = \partial_z v_{s,x}$ and $\partial_y v_{s,z} = \partial_z v_{s,y}$ distributionally. Testing against any $z$-independent $\psi\in C_c^\infty(\Sigma)$ yields $\langle \partial_x\int_0^{L_z} v_{s,z}\,dz, \psi\rangle = -\int_{\Sigma\times\T_{L_z}} v_{s,z}\partial_x\psi\,d\bx = -\int_{\Sigma\times\T_{L_z}} v_{s,x}\partial_z\psi\,d\bx = 0$ (and likewise for $\partial_y$), without invoking any boundary trace of $\bv_s$. On connected $\Sigma$, the axial average $\bar{v}_s(t) := L_z^{-1}\int_0^{L_z} v_{s,z}(x,y,z,t)\,dz$ is therefore spatially constant for a.e.\ $t$ (even if $\Sigma$ is multiply connected).

\emph{Step 6 (Finite-time $(z,t)$-Jensen, weak compactness, and Modica--Mortola potential).}
Dropping non-axial components in \eqref{eq:thm1_step1} at finite $T_m$ and applying joint convexity of $(v,\mathbf{g})\mapsto \eta_n|\mathbf{g}|^2 + A_{\mathrm{GM}}\rho_n\rho_s v^4$ via Jensen's inequality in $(z,t)$ yields
\begin{equation}
    \frac{G Q_{T_m}}{T} + O(T_m^{-1}) \ge \frac{1}{A}\int_\Sigma \Bigl[\eta_n|\nabla_\perp v_{n,z}^{(m)}|^2 + A_{\mathrm{GM}}\rho_n\rho_s\bigl(v_{n,z}^{(m)} - \bar{v}_s^{(m)}\bigr)^4\Bigr]\,dA.
\end{equation}
Since $Q_{T_m}\to Q\ne 0$, the right-hand side is uniformly bounded, so along a subsequence $v_{n,z}^{(m)} \rightharpoonup v_{n,z}^{\mathrm{avg}}$ weakly in $H_0^1(\Sigma)$ and $\bar{v}_s^{(m)}\to\bar{v}_s$ in $\R$. By weak lower semicontinuity, zero net mass flux ($\rho_n\langle v_{n,z}^{\mathrm{avg}}\rangle_\Sigma + \rho_s\bar{v}_s = 0 \implies -\bar{v}_s/W = 1-\beta_s$), setting $\bar{u} := (v_{n,z}^{\mathrm{avg}} - \bar{v}_s)/W\in H^1(\Sigma)$ ($\bar{u}|_{\partial\Sigma}=1-\beta_s$, $\langle\bar{u}\rangle_\Sigma=1$), and subtracting $A_{\mathrm{GM}}\rho_n\rho_s W^4$ using $\int_\Sigma(\bar{u}-1)\,dA = 0$ produces
\begin{equation}
    \frac{G Q}{T} - A_{\mathrm{GM}}\rho_n\rho_s W^4 \ge \frac{1}{A}\int_\Sigma \Bigl[\eta_n W^2|\nabla_\perp \bar{u}|^2 + A_{\mathrm{GM}}\rho_n\rho_s W^4 V(\bar{u})\Bigr]\,dA,
    \label{eq:thm1_excess}
\end{equation}
where $V(\tau) = \tau^4 - 4\tau + 3 = (\tau-1)^2((\tau+1)^2 + 2) \ge 2(\tau-1)^2$ obeys $V(\tau) - \frac{1}{3}(\tau-1)^4 = \frac{2}{3}(\tau-1)^2(\tau+2)^2 \ge 0$.

\emph{Step 7 (AM--GM, coarea formula, planar slit, rotational competitor, and admissible $C^2$ recovery).}
Applying $a^2 + b^2 \ge 2ab$ pointwise in \eqref{eq:thm1_excess} gives
\begin{equation}
    \frac{G Q}{T} - A_{\mathrm{GM}}\rho_n\rho_s W^4 \ge \frac{2}{A}\sqrt{\eta_n A_{\mathrm{GM}}\rho_n\rho_s}\,|W|^3\int_\Sigma\sqrt{V(\bar{u})}|\nabla_\perp\bar{u}|\,dA.
\end{equation}
With $F(\tau) := \int_{1-\beta_s}^\tau\sqrt{V(r)}\,dr$ ($F(1-\beta_s)=0$, $F(1)=\Phi_{\mathrm{GM}}(\beta_s)$ via $\xi=1-r$), $|\nabla_\perp F(\bar{u})|\in L^1(\Sigma)$ by Cauchy--Schwarz (since $\sqrt{V(\bar{u})}, |\nabla_\perp\bar{u}|\in L^2(\Sigma)$), and the Federer--Fleming coarea formula~\cite{EvansGariepy2015} proves \eqref{eq:thm1_coarea}. For the planar slit $\Sigma = (0,H)\times\T_{L_y}$, applying Jensen's inequality in $y$ \emph{before} AM--GM directly to \eqref{eq:thm1_excess} yields $U(x) := \langle\bar{u}(x,\cdot)\rangle_y\in H^1(0,H)\subset C([0,H])$ with $U(0)=U(H)=1-\beta_s$, mean $1$, hence $U_{\max}=U(x_*)>1$; integrating over $[0,x_*]$ and $[x_*,H]$ gives $\int_0^H\sqrt{V(U)}|U'|\,dx \ge 2F(U_{\max}) > 2\Phi_{\mathrm{GM}}(\beta_s)$, proving \eqref{eq:thm1_slit} since $2/H = P/A$ and $\delta = \varepsilon/H$. For the rotational competitor on $\tilde{x}=x/H\in[0,1]$, $v_{n,z}=6\beta_s W\tilde{x}(1-\tilde{x})$ and $v_{s,z}=v_{n,z}-W$ give zero net mass flux, uniform $w\equiv W$, and normalized viscous excess $\delta^2\int_0^1 (v_{n,z}'/W)^2\,d\tilde{x} = 12\beta_s^2\delta^2 < 4\delta\Phi_{\mathrm{GM}}(\beta_s)$ whenever $\delta < \Phi_{\mathrm{GM}}(\beta_s)/(3\beta_s^2)$.

For Part~(c)(iii), any sequence $u_\varepsilon\in H^1(\Sigma)$ with $\mathcal{F}_\varepsilon(u_\varepsilon) \le C$ satisfies $\|u_\varepsilon - 1\|_{L^4(\Sigma)}^4 \le 3CA\varepsilon \to 0$. Extending $u_\varepsilon$ by $1-\beta_s$ outside $\Sigma$ to a ball $B_R \supset \overline{\Sigma}$ produces $\tilde{u}_\varepsilon\in H^1(B_R)$, so $v_\varepsilon := F(\tilde{u}_\varepsilon)\in W^{1,1}(B_R)$ (by Cauchy--Schwarz) converges strongly in $L^1(B_R)$ to $\Phi_{\mathrm{GM}}(\beta_s)\mathbf{1}_\Sigma$, and BV lower semicontinuity~\cite{AmbrosioFuscoPallara2000,ModicaMortola1977,Modica1987} yields \eqref{eq:thm1_gamma}. On any bounded $C^2$ cross-section $\Sigma$, let $u_0:[0,\infty)\to[1-\beta_s,1)$ solve $u_0' = \sqrt{V(u_0)}$, $u_0(0)=1-\beta_s$ (with $1-u_0(\zeta) \le C_0 e^{-\sqrt{6}\zeta}$), set $q_\varepsilon(x) := u_0(d(x)/\varepsilon)$ ($d(x)=\operatorname{dist}(x,\partial\Sigma)$), fix $\psi\in C_c^\infty(\Sigma)$ with $\int_\Sigma\psi\,dA = 1$ and $\operatorname{dist}(\supp\psi,\partial\Sigma) = d_0 > 0$, and define $u_\varepsilon(x) := q_\varepsilon(x) + m_\varepsilon\psi(x)$ where $m_\varepsilon := \int_\Sigma(1-q_\varepsilon)\,dA = O(\varepsilon)$. Then $u_\varepsilon|_{\partial\Sigma} = 1-\beta_s$ and $\langle u_\varepsilon\rangle_\Sigma = 1$ hold identically; because $1-q_\varepsilon = O(e^{-\sqrt{6}d_0/\varepsilon})$ and $|\nabla q_\varepsilon| = O(\varepsilon^{-1}e^{-\sqrt{6}d_0/\varepsilon})$ on $\supp\psi$ (so $\varepsilon^2|\nabla q_\varepsilon|^2 = O(e^{-2\sqrt{6}d_0/\varepsilon})$ and $\varepsilon^2\nabla q_\varepsilon\cdot\nabla(m_\varepsilon\psi) = O(\varepsilon^2 e^{-\sqrt{6}d_0/\varepsilon})$) while $V(1+s) = 6s^2 + O(s^3)$, the correction $m_\varepsilon\psi$ alters $\int_\Sigma[\varepsilon^2|\nabla u_\varepsilon|^2 + V(u_\varepsilon)]\,dA$ by at most $O(\varepsilon^2)$, yielding $\limsup_{\varepsilon\to 0^+}\mathcal{F}_\varepsilon(u_\varepsilon) = 2\frac{P}{A}\Phi_{\mathrm{GM}}(\beta_s)$.

\emph{Step 8 (PDE incompatibility in an unmodified straight periodic duct with simply connected cross-section).}
In a straight periodic duct $\Sigma\times\T_{L_z}$ with simply connected cross-section $\Sigma$, any divergence-free, impermeable, periodic, curl-free field $\bv_s$ is spatially uniform, $\bv_s(\bx,t) = C(t)\hat{\mathbf{z}}$. Taking the curl of the unmodified inviscid superfluid momentum equation eliminates $\partial_t\bv_s$, $(\bv_s\cdot\nabla)\bv_s = \mathbf{0}$, $\nabla p$, and $\nabla T$, leaving $\curl(|\bw|^2\bw) = \mathbf{0}$. Lifting $F(\bw) := |\bw|^2\bw$ to the simply connected universal cover $\Sigma\times\R$ gives $F(\bw) = \nabla\Psi$, and $L_z$-periodicity of $F(\bw)$ forces $\Psi(x,y,z+L_z)-\Psi(x,y,z) = a(t)L_z$ to be spatially constant, so $\psi := \Psi - a(t)z \in W^{1,4/3}(\Omega_f)$ is periodic and $F(\bw) = a(t)\hat{\mathbf{z}} + \nabla\psi$. Choosing constant axial $\bw_0$ with $F(\bw_0) = a(t)\hat{\mathbf{z}}$, both $\bw$ and $\bw_0$ are solenoidal and impermeable, so $\int_{\Omega_f}[F(\bw)-F(\bw_0)]\cdot(\bw-\bw_0)\,d\bx = \int_{\Omega_f}\nabla\psi\cdot(\bw-\bw_0)\,d\bx = 0$. Strict monotonicity of $F$ forces $\bw \equiv \bw_0$, making $\bv_n = \bv_s + \bw_0$ constant; no-slip gives $\bv_n \equiv \mathbf{0}$ and zero mass flux gives $\bv_s \equiv \mathbf{0}$, hence $Q = 0$ (and identically on a periodic planar slit, allowing a constant $y$-component).
\end{proof}

\section{Theorem 2: Spatially Inhomogeneous Vinen Vortex-Tangle and Faber--Krahn Extinction Laws}
\label{sec:thm2}

\begin{theorem}[3D Inhomogeneous Vinen Enhancement and Sufficient Faber--Krahn Extinction Law]
\label{thm:vinen}
Let $\Omega \subset \R^3$ be either a bounded open Lipschitz Euclidean domain or a straight periodic duct $\Sigma \times \T_{L_z}$ with bounded open Lipschitz cross-section $\Sigma \subset \R^2$, and let $\alpha_V, \beta_V, B, \kappa_q, \rho_n, \rho_s > 0$, $D_L \ge 0$, $\gamma := \alpha_V/\beta_V$, and $A_{\mathrm{GM}}^{\mathrm{Vinen}} := \frac{\kappa_q B \gamma^2}{3\rho}$. Consider a non-negative solution $L(\bx,t) \ge 0$ of the 3D inhomogeneous diffusive Vinen PDE~\cite{Vinen1957,NemirovskiiFiszdon1995}
\begin{equation}
    \partial_t L + \divg(\bv_L L) = \alpha_V |\bw| L^{3/2} - \beta_V L^2 + D_L \Delta L \qquad \text{in } \Omega \times (0,\infty),
    \label{eq:vinen_pde}
\end{equation}
where $\bv_L \in L^\infty_{\mathrm{loc}}([0,\infty); L^\infty(\Omega)^3)$ satisfies $\divg\bv_L = 0$ in $\mathcal{D}'(\Omega)$ and $\bv_L\cdot\bn|_{\partial\Omega} = 0$, and $L \in L^\infty([0,\infty); L^1(\Omega))\cap L^2_{\mathrm{loc}}([0,\infty); H^1(\Omega))$ (with $L|\bw|^2, L^2 \in L^1_{\mathrm{loc}}$ and strong/Steklov weak-flux regularity justifying testing by $1$, $(L+\delta)^{-3/2}$, and $L$). Write $\langle f \rangle := \lim_{m\to\infty}\frac{1}{T_m|\Omega|}\int_0^{T_m}\int_\Omega f\,d\bx\,dt$ along a common sequence $T_m\to\infty$ for which the required finite averages exist (or the spatial-Lebesgue time-period / stationary trajectory-law average specified in Part~(b)(ii)) and $\mathcal{D}_{\mathrm{MF}} := \frac{\kappa_q B\rho_n\rho_s}{3\rho}\langle L|\bw|^2\rangle$. Then:
\begin{enumerate}
    \item[\textnormal{(a)}] \emph{Universal dissipation--enstrophy floor and complementary local Gorter--Mellink upper bound:} Under homogeneous Neumann ($\partial_n L = 0$), absorbing Robin ($\partial_n L + h L = 0$, $h \ge 0$), or wall-annihilating Dirichlet ($L|_{\partial\Omega} = 0$) boundary conditions on $\partial\Omega$ (so the averaged boundary diffusion loss $\mathcal{B}_L := -D_L\langle|\Omega|^{-1}\int_{\partial\Omega}\partial_n L\,dS\rangle_t \ge 0$),
    \begin{equation}
        \frac{\kappa_q B \rho_n\rho_s}{3\rho\gamma^2}\,\langle L^2\rangle \;\le\; \mathcal{D}_{\mathrm{MF}} \;\le\; A_{\mathrm{GM}}^{\mathrm{Vinen}}\rho_n\rho_s\langle|\bw|^4\rangle
        \label{eq:thm2_floor}
    \end{equation}
    (the upper bound holding whenever $\langle|\bw|^4\rangle < \infty$), with equality in the lower bound iff $\mathcal{B}_L = 0$ and $\langle (L^{1/2}|\bw| - L/\gamma)^2\rangle = 0$ (for example, $L\equiv 0$, stationary states with $\mathcal{B}_L = 0$ and $L^{1/2} = \gamma|\bw|$ a.e.\ on $\{L>0\}$, or trajectories whose spatial $L^2$ residual $\|L^{1/2}|\bw| - L/\gamma\|_{L^2(\Omega)}^2$ vanishes in the Ces\`aro time average with $\mathcal{B}_L = 0$), and equality in the upper bound iff $\mathcal{B}_L = 0$ and $\langle(\gamma|\bw| - L^{1/2})^2(\gamma^2|\bw|^2 + 2\gamma|\bw|L^{1/2} + 2L)\rangle = 0$ (e.g., stationary or periodic states with $L^{1/2} = \gamma|\bw|$ a.e.\ on all of $\Omega$; note that $L\equiv 0$ with $\langle|\bw|^4\rangle > 0$ attains equality in the lower bound but strict inequality in the upper bound).
    \item[\textnormal{(b)}] \emph{Diffusion and inhomogeneity enhancement above the homogeneous mean-speed Gorter--Mellink baseline in wall-preserving ducts ($\partial_n L = 0$):}
    \begin{enumerate}
        \item[\textnormal{(i)}] \emph{Uniformly positive sustained tangle:} If $\essinf_{\Omega\times[0,\infty)} L \ge L_{\min} > 0$, then for any deterministic long-time average,
        \begin{equation}
            \langle L^{1/2}\rangle = \gamma\langle|\bw|\rangle + \frac{3 D_L}{2\beta_V}\langle L^{-5/2}|\nabla L|^2\rangle \;\ge\; \gamma\langle|\bw|\rangle
            \label{eq:thm2_enhance}
        \end{equation}
        (omitting the weighted gradient term identically when $D_L = 0$, without requiring finite $\langle L^{-5/2}|\nabla L|^2\rangle$), with strict inequality iff $D_L > 0$ and $\langle L^{-5/2}|\nabla L|^2\rangle > 0$; chaining with \eqref{eq:thm2_floor} and Jensen sandwiches $\mathcal{D}_{\mathrm{MF}}$ between the homogeneous mean-speed Gorter--Mellink baseline $A_{\mathrm{GM}}^{\mathrm{Vinen}}\rho_n\rho_s\langle|\bw|\rangle^4$ below and the spatially resolved local law $A_{\mathrm{GM}}^{\mathrm{Vinen}}\rho_n\rho_s\langle|\bw|^4\rangle$ above (when $\langle|\bw|^4\rangle < \infty$):
        \begin{equation}
            \begin{aligned}
                A_{\mathrm{GM}}^{\mathrm{Vinen}}\rho_n\rho_s|\langle\bw\rangle|^4
                &\le A_{\mathrm{GM}}^{\mathrm{Vinen}}\rho_n\rho_s\langle|\bw|\rangle^4
                 \le \frac{\kappa_q B\rho_n\rho_s}{3\rho\gamma^2}\langle L^{1/2}\rangle^4 \\
                &\le \frac{\kappa_q B\rho_n\rho_s}{3\rho\gamma^2}\langle L^2\rangle
                 \le \mathcal{D}_{\mathrm{MF}}
                 \le A_{\mathrm{GM}}^{\mathrm{Vinen}}\rho_n\rho_s\langle|\bw|^4\rangle.
            \end{aligned}
            \label{eq:thm2_gm_chain}
        \end{equation}
        \item[\textnormal{(ii)}] \emph{Time-periodic or trajectory-stationary tangle (spatial-Lebesgue volume average):} Without requiring $L \ge L_{\min} > 0$, let $\langle f\rangle$ denote normalized spatial Lebesgue integration over $\Omega$ combined either with normalized time-period integration $\frac{1}{T_0|\Omega|}\int_0^{T_0}\int_\Omega f(\bx,t)\,d\bx\,dt$ for a $T_0$-periodic Neumann solution $L\ge 0$, or with expectation $\mathbb{E}_{\mathbb{P}}\!\left[\frac{1}{|\Omega|}\int_\Omega f(\bx,t)\,d\bx\right]$ under a time-translation-invariant (stationary) probability law $\mathbb{P}$ on a space of $H^1(\Omega)$-valued Neumann solution trajectories with $\mathbb{E}_{\mathbb{P}}\!\left[\int_\Omega (L^2 + L|\bw|^2 + |\nabla L|^2)\,d\bx\right] < \infty$ and time-invariant expectation $\mathbb{E}_{\mathbb{P}}[\Phi_\delta(T_0)] = \mathbb{E}_{\mathbb{P}}[\Phi_\delta(0)]$ of the bounded spatially integrated endpoint functional $\Phi_\delta(t) := \frac{1}{|\Omega|}\int_\Omega (-2(L(\bx,t)+\delta)^{-1/2})\,d\bx$ for every $\delta > 0$. Then
        \begin{equation}
            \langle L^{1/2}\rangle = \gamma\langle|\bw|\mathbf{1}_{\{L>0\}}\rangle + \frac{3D_L}{2\beta_V}\langle L^{-5/2}|\nabla L|^2\mathbf{1}_{\{L>0\}}\rangle
        \end{equation}
        (again omitting the weighted gradient term identically when $D_L = 0$), and chaining with Part~(a) and Jensen's inequality gives the support-restricted floor $\mathcal{D}_{\mathrm{MF}} \ge \frac{\kappa_q B\rho_n\rho_s}{3\rho\gamma^2}\langle L^2\rangle \ge \frac{\kappa_q B\rho_n\rho_s}{3\rho\gamma^2}\langle L^{1/2}\rangle^4 \ge A_{\mathrm{GM}}^{\mathrm{Vinen}}\rho_n\rho_s\langle|\bw|\mathbf{1}_{\{L>0\}}\rangle^4$.
    \end{enumerate}
    \item[\textnormal{(c)}] \emph{Sufficient global extinction thresholds and Faber--Krahn circular-cylinder optimality:} Assume $D_L > 0$ and $L|_{\partial\Omega} = 0$, with $L\in L^\infty_{\mathrm{loc}}([0,\infty); L^2(\Omega))\cap L^2_{\mathrm{loc}}([0,\infty); H_0^1(\Omega))$. Let $\lambda_1(\Omega) > 0$ be the principal Dirichlet eigenvalue of $-\Delta$ on $\Omega$, and set $w_c^{\mathrm{ext}}(\Omega) := \frac{2}{\alpha_V}\sqrt{\beta_V D_L \lambda_1(\Omega)}$ (a sufficient extinction threshold, distinct from a nonlinear saddle-node onset threshold).
    \begin{enumerate}
        \item[\textnormal{(i)}] \emph{Global $L^2$ extinction under an $L^\infty$ driving bound:} Whenever $W_\infty := \sup_{t\ge 0}\|\bw(\cdot,t)\|_{L^\infty(\Omega)}$ satisfies $W_\infty < w_c^{\mathrm{ext}}(\Omega)$, every initial tangle decays exponentially,
        \begin{equation*}
            \|L(\cdot,t)\|_{L^2(\Omega)} \le \|L(\cdot,0)\|_{L^2(\Omega)}\,e^{-\mu t} \to 0,
        \end{equation*}
        with rate $\mu := D_L\lambda_1(\Omega)\bigl(1 - (W_\infty/w_c^{\mathrm{ext}})^2\bigr) > 0$. Even at $W_\infty = w_c^{\mathrm{ext}}(\Omega)$, no nonzero steady or time-periodic solution exists. Within the completed-square + Poincar\'e multiplier family $L^{p-1}$ ($p>1$), $p=2$ uniquely maximizes the extinction constant.
        \item[\textnormal{(ii)}] \emph{Shape-independent 3D $L^3$-Sobolev extinction (bounded Euclidean Dirichlet domains):} If $\Omega\subset\R^3$ is a bounded open Lipschitz Euclidean domain with $L|_{\partial\Omega} = 0$ on all of $\partial\Omega$ (not a periodic cylinder $\Sigma\times\T_{L_z}$) and $\sup_{t\ge 0}\|\bw(\cdot,t)\|_{L^3(\Omega)} < \frac{2}{\alpha_V C_S(\R^3)}\sqrt{\beta_V D_L}$, where $C_S(\R^3) = 3^{-1/2}(2/\pi)^{2/3}$ is Talenti's sharp 3D Sobolev constant~\cite{Talenti1976}, then $\|L(\cdot,t)\|_{L^2(\Omega)}\to 0$ exponentially regardless of $\|\bw\|_{L^\infty}$.
        \item[\textnormal{(iii)}] \emph{Faber--Krahn optimality:} Among all straight periodic ducts $\Omega = \Sigma\times\T_{L_z}$ of fixed area $A = |\Sigma|$, $w_c^{\mathrm{ext}}(\Sigma) \ge \frac{2}{\alpha_V}\sqrt{\beta_V D_L \pi j_{0,1}^2 / A}$ is uniquely minimized by the circular cylinder.
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 ($L^1$ balance and division-free dissipation floor).}
Integrating \eqref{eq:vinen_pde} over $\Omega\times[0,T_m]$ and dividing by $T_m|\Omega|$ eliminates the drift term ($\divg\bv_L = 0$, $\bv_L\cdot\bn|_{\partial\Omega} = 0$). Under Neumann, absorbing Robin, or Dirichlet conditions on $L\ge 0$, $\mathcal{B}_L^{(m)} := -D_L(T_m|\Omega|)^{-1}\int_0^{T_m}\int_{\partial\Omega}\partial_n L\,dS\,dt \ge 0$. Uniform boundedness of $\|L(\cdot,t)\|_{L^1}$ yields $\beta_V\langle L^2\rangle + \mathcal{B}_L = \alpha_V\langle|\bw|L^{3/2}\rangle$ as $T_m\to\infty$. Substituting into the exact identity
\begin{align}
    \langle L|\bw|^2\rangle - \frac{1}{\gamma^2}\langle L^2\rangle &= \left\langle\!\left(L^{1/2}|\bw| - \frac{L}{\gamma}\right)^{\!2}\right\rangle + \frac{2}{\gamma}\left(\langle L^{3/2}|\bw|\rangle - \frac{1}{\gamma}\langle L^2\rangle\right) \nonumber\\
    &= \left\langle\!\left(L^{1/2}|\bw| - \frac{L}{\gamma}\right)^{\!2}\right\rangle + \frac{2\mathcal{B}_L}{\gamma^2\beta_V} \ge 0
\end{align}
and multiplying by $\frac{\kappa_q B\rho_n\rho_s}{3\rho} > 0$ establishes the lower bound in \eqref{eq:thm2_floor} and its exact equality characterization without $0/0$ division. For the complementary upper bound whenever $\langle|\bw|^4\rangle < \infty$, setting $x := \gamma|\bw| \ge 0$ and $y := L^{1/2} \ge 0$ gives the pointwise algebraic identity $x^4 - x^2 y^2 = (x-y)^2(x^2 + 2xy + 2y^2) + 2y^3(x-y)$; averaging and substituting $\langle y^3(x-y)\rangle = \gamma\langle|\bw|L^{3/2}\rangle - \langle L^2\rangle = \mathcal{B}_L/\beta_V \ge 0$ yields $\gamma^2\langle|\bw|^4\rangle - \langle L|\bw|^2\rangle = \gamma^{-2}\langle(x-y)^2(x^2+2xy+2y^2)\rangle + \frac{2\mathcal{B}_L}{\gamma^2\beta_V} \ge 0$, proving $\mathcal{D}_{\mathrm{MF}} \le A_{\mathrm{GM}}^{\mathrm{Vinen}}\rho_n\rho_s\langle|\bw|^4\rangle$ in \eqref{eq:thm2_floor}.

\emph{Step 2 (Regularized $(L+\delta)^{-3/2}$ identity).}
Fix $\delta > 0$ and test \eqref{eq:vinen_pde} with $(L+\delta)^{-3/2}\in L^\infty\cap L^2(0,T_0; H^1(\Omega))$ (via Steklov time-mollification for weak solutions). The time derivative gives $[-2\int_\Omega (L+\delta)^{-1/2}\,d\bx]_0^{T_0}$, the incompressible drift vanishes, and under $\partial_n L = 0$ diffusion integrates by parts to $+\frac{3}{2}D_L\int_\Omega(L+\delta)^{-5/2}|\nabla L|^2\,d\bx \ge 0$. Dividing by $T_0|\Omega|$ yields
\begin{equation}
    \frac{1}{T_0|\Omega|}\left[\int_\Omega\frac{-2}{\sqrt{L+\delta}}\,d\bx\right]_0^{T_0} + \beta_V\left\langle\frac{L^2}{(L+\delta)^{3/2}}\right\rangle_{T_0} = \alpha_V\left\langle|\bw|\frac{L^{3/2}}{(L+\delta)^{3/2}}\right\rangle_{T_0} + \frac{3}{2}D_L\left\langle\frac{|\nabla L|^2}{(L+\delta)^{5/2}}\right\rangle_{T_0}.
\end{equation}
In Case~(i) ($L\ge L_{\min} > 0$), sending $\delta\downarrow 0$ \emph{first} at fixed $T_0 = T_m$ (uniform boundary term $\le 2L_{\min}^{-1/2}/T_m$, with the first two integrands dominated by $L^{1/2}$ and $|\bw|$ and the nonnegative weighted gradient term bounded by $L_{\min}^{-5/2}|\nabla L|^2\in L^1([0,T_m]\times\Omega)$, so Monotone/Dominated Convergence~\cite{Rudin1987} applies) and then $T_m\to\infty$ proves \eqref{eq:thm2_enhance}--\eqref{eq:thm2_gm_chain} via Jensen $\langle L^2\rangle \ge \langle L^{1/2}\rangle^4$. In Case~(ii), because the spatial integral is explicitly over Lebesgue measure on $\Omega$, spatial integration by parts holds at every fixed $\delta > 0$ on every $H^1(\Omega)$ realization; integrating over one period $[0,T_0]$ (or taking $\mathbb{E}_{\mathbb{P}}$ over the stationary trajectory law $\mathbb{P}$ on $[0,T_0]$) cancels the bounded endpoint expectation $\mathbb{E}_{\mathbb{P}}[\Phi_\delta]$ at fixed $\delta > 0$, Tonelli/Fubini~\cite{Folland1999} transfers Stampacchia's lemma~\cite{EvansGariepy2015,Brezis2011} ($\nabla L = \mathbf{0}$ Lebesgue-a.e.\ on $\{L=0\}$) to the product measure $\mathbb{P}\otimes\frac{d\bx}{|\Omega|}$, and the Monotone Convergence Theorem~\cite{Rudin1987} as $\delta\downarrow 0$ yields the exact support identity.

\emph{Step 3 ($L^2$ extinction, $p=2$ multiplier optimality, Euclidean $L^3$-Sobolev bound, and Faber--Krahn).}
Testing \eqref{eq:vinen_pde} with $L\in H_0^1(\Omega)$ eliminates the drift and completes the square:
\begin{equation}
    \frac{1}{2}\frac{d}{dt}\|L\|_{L^2}^2 = -\beta_V\int_\Omega\left(L^{3/2} - \frac{\alpha_V|\bw|}{2\beta_V}L\right)^{\!2} d\bx + \frac{\alpha_V^2}{4\beta_V}\int_\Omega|\bw|^2 L^2\,d\bx - D_L\|\nabla L\|_{L^2}^2.
    \label{eq:thm2_L2}
\end{equation}
Poincar\'e--Dirichlet~\cite{Evans2010} ($\|\nabla L\|_{L^2}^2 \ge \lambda_1(\Omega)\|L\|_{L^2}^2$) and Gr\"onwall give exponential decay for $W_\infty < w_c^{\mathrm{ext}}(\Omega)$. At $W_\infty = w_c^{\mathrm{ext}}(\Omega)$, integrating \eqref{eq:thm2_L2} over one period $[0,T_0]$ shows that any nontrivial steady or time-periodic solution must simultaneously attain equality in Poincar\'e ($L = c\varphi_1 > 0$ on some connected component $\Omega_0$), $|\bw| = W_\infty$ a.e., and zero completed-square residual ($L^{1/2}\equiv \alpha_V W_\infty/(2\beta_V) > 0$), contradicting $L|_{\partial\Omega_0} = 0$. Testing with $L^{p-1}$ ($p>1$, justified for $1<p<2$ by positive regularization $(L+\delta)^{p-1}-\delta^{p-1}\in H_0^1(\Omega)$ as $\delta\downarrow 0$, and for $p>2$ under bounded driving by parabolic smoothing on $[t_0,\infty)$ for any $t_0 > 0$ so $L(\cdot,t_0)\in L^\infty(\Omega)$, combined with monotone truncation $L_M^{p-1} := \min(L,M)^{p-1}\in H_0^1(\Omega)\cap L^\infty(\Omega)$ as $M\to\infty$) replaces $D_L\|\nabla L\|_2^2$ by $D_L\frac{4(p-1)}{p^2}\|\nabla(L^{p/2})\|_2^2$, and $1 - \frac{4(p-1)}{p^2} = ((p-2)/p)^2 \ge 0$ proves $p=2$ is uniquely optimal within this family. For (c)(ii), when $\Omega\subset\R^3$ is a bounded Euclidean Dirichlet domain, zero extension puts $L\in H^1(\R^3)$, so H\"older $(3/2,3)$ and Talenti's sharp Sobolev inequality~\cite{Talenti1976} $\|L\|_{L^6}\le C_S(\R^3)\|\nabla L\|_{L^2}$ in \eqref{eq:thm2_L2} enforce exponential decay. (By contrast, on a periodic cylinder $\Sigma\times\T_{L_z}$, $z$-independent functions obey $\|u\|_{L^6}/\|\nabla u\|_{L^2} \propto L_z^{-1/3}\to\infty$ as $L_z\downarrow 0$, and 2D stationary tangles persist at arbitrarily small $\|\bw\|_{L^3} = W(AL_z)^{1/3}$.) Finally, $\lambda_1(\Sigma\times\T_{L_z}) = \lambda_1(\Sigma) \ge \pi j_{0,1}^2/A$ by the Faber--Krahn inequality~\cite{Faber1923,Krahn1925,Henrot2006}, proving (c)(iii).
\end{proof}

\section{Theorem 3: Rotating HVBK Gyroscopic Enhancement, Thermal-Hall, and Geometric-Shadowing Laws}
\label{sec:thm3}

\begin{theorem}[3D Rotating HVBK Schur-Complement, Antisymmetric-Resistance, and Geometric-Shadowing Law]
\label{thm:rotating}
Let $\Omega_f \subset \T^3_L$ be a connected open Lipschitz pore space ($\mathcal{H}^2(\partial\Omega_f) > 0$) rotating at constant angular velocity $\bOmega = \Omega\hat{\mathbf{z}}$ ($\Omega > 0$) with aligned quantized vortex array ($\hat{\bomega} = \hat{\mathbf{z}}$). Consider the linearized steady 3D rotating HVBK equations~\cite{HallVinen1956,BekarevichKhalatnikov1961,BDV1983} with $\alpha > 0$, $\alpha'\in\R$, $\eta_n > 0$, and optional phenomenological scalar superfluid eddy viscosity $\eta_s \ge 0$:
\begin{align}
    2\rho_n\bOmega\times\bv_n - \eta_n\Delta\bv_n + \bF_{\mathrm{HV}} &= -\frac{\rho_n}{\rho}\nabla p - \rho_s s\nabla T, \qquad \divg\bv_n = 0,\quad \bv_n|_{\partial\Omega_f} = \mathbf{0}, \\
    2\rho_s\bOmega\times\bv_s - 2\eta_s\divg\bD(\bv_s) - \bF_{\mathrm{HV}} &= -\frac{\rho_s}{\rho}\nabla p + \rho_s s\nabla T, \qquad \divg\bv_s = 0,\quad \bv_s\cdot\bn|_{\partial\Omega_f} = 0,
\end{align}
where $\bF_{\mathrm{HV}} := 2\Omega\rho_s\alpha\,\bP_\perp(\bv_n - \bv_s) - 2\Omega\rho_s\alpha'\,\hat{\mathbf{z}}\times(\bv_n - \bv_s)$ and $\bP_\perp\bu := \bu - (\bu\cdot\hat{\mathbf{z}})\hat{\mathbf{z}}$ (with weak zero tangential stress when $\eta_s > 0$). Write the weak operator on $u = (\bv_n,\bv_s)$ as $\mathcal{L} = \mathcal{S} + \mathcal{J}$, where
\begin{align}
    \langle u, \mathcal{S} u \rangle &:= \frac{1}{|Y|}\int_{\Omega_f}\Bigl[\eta_n|\nabla\bv_n|^2 + 2\eta_s|\bD(\bv_s)|^2 + 2\Omega\rho_s\alpha|\bP_\perp(\bv_n - \bv_s)|^2\Bigr]\,d\bx, \\
    \langle u^{(1)}, \mathcal{J} u^{(2)} \rangle &:= \frac{2\Omega}{|Y|}\int_{\Omega_f}\Bigl[\rho_n\bv_n^{(1)}\cdot(\hat{\mathbf{z}}\times\bv_n^{(2)}) + \rho_s\bv_s^{(1)}\cdot(\hat{\mathbf{z}}\times\bv_s^{(2)}) - \rho_s\alpha'\bw^{(1)}\cdot(\hat{\mathbf{z}}\times\bw^{(2)})\Bigr]\,d\bx.
\end{align}
Define the underlying velocity space $V$ and active quotient Hilbert space $H_{\mathcal{S}}$ as follows:
\begin{itemize}
    \item When $\eta_s > 0$, $V := V_\sigma(\Omega_f)\times H^1_{\sigma,\mathrm{imp}}(\Omega_f)$ ($H^1_{\sigma,\mathrm{imp}} := \{\bv\in H^1(\Omega_f)^3 : \divg\bv = 0,\ \bv\cdot\bn|_{\partial\Omega_f}=0\}$), $\ker(\mathcal{S})$ consists of constant axial translations $(\mathbf{0},c\hat{\mathbf{z}})$ compatible with $\partial\Omega_f$ (trivial whenever $n_z\not\equiv 0$ on $\partial\Omega_f$), and by Korn's second inequality on Lipschitz $\Omega_f$~\cite{BoyerFabrie2013} together with Rellich--Kondrachov compactness $H^1(\Omega_f)\hookrightarrow L^2(\Omega_f)$, $\|\cdot\|_{\mathcal{S}}$ is equivalent to the quotient $H^1$-norm so $H_{\mathcal{S}} := V/\ker(\mathcal{S})$ is complete with physical $H^1_\sigma$ solutions.
    \item When $\eta_s = 0$, $V := V_\sigma(\Omega_f)\times H_\sigma(\Omega_f)$, $\ker(\mathcal{S}) = \{(\mathbf{0}, v_{s,z}(x,y)\hat{\mathbf{z}}) : v_{s,z}\in L^2(\Sigma_{\mathrm{open}}),\ v_{s,z}=0\text{ a.e.\ outside }\Sigma_{\mathrm{open}}\}$ where $\Sigma_{\mathrm{open}} := \{(x,y)\in\T_{L_x}\times\T_{L_y} : \mathcal{L}^1(\{z\in\T_{L_z} : (x,y,z)\notin\Omega_f\}) = 0\}$ is defined measure-theoretically throughout (containing $\{(x,y) : \{(x,y)\}\times\T_{L_z}\subset\Omega_f\}$ and excluding every fiber that enters the open exterior $\T^3_L\setminus\overline{\Omega_f}$), and $H_{\mathcal{S}} := \overline{V/\ker(\mathcal{S})}^{\|\cdot\|_{\mathcal{S}}}$ is the abstract Hilbert completion.
\end{itemize}
Let $\lambda_1(\Omega_f) := \inf_{\bv\in V_\sigma(\Omega_f)\setminus\{\mathbf{0}\}}\|\nabla\bv\|_{L^2}^2/\|\bv\|_{L^2}^2 > 0$ be the principal no-slip Stokes Poincar\'e eigenvalue, $\mathrm{Ek} := \frac{\eta_n\lambda_1(\Omega_f)}{2\Omega\rho} > 0$ the pore Ekman number,
\begin{equation}
    \bM_{\mathrm{Ek}} := \begin{pmatrix} \mathrm{Ek}^{-1} & -\sqrt{\rho_s/(\rho\alpha\mathrm{Ek})} \\ -\sqrt{\rho_s/(\rho\alpha\mathrm{Ek})} & (1-\alpha')/\alpha \end{pmatrix},
\end{equation}
and define the geometric-shadowing capacity
\begin{equation}
    \mathcal{C}_{\mathrm{sh}}(\Omega_f) := \inf\left\{\frac{1}{|Y|}\int_{\Omega_f}|\nabla_\perp\phi|^2\,d\bx \;:\; \phi\in H^1(\Omega_f),\ \partial_z\phi = -1 \text{ a.e.\ in } \Omega_f\right\} \in [0,\infty].
    \label{eq:csh}
\end{equation}
Then:
\begin{enumerate}
    \item[\textnormal{(a)}] \emph{Uniform gyroscopic boundedness on $H_{\mathcal{S}}$ (for all $\eta_s \ge 0$) and well-posedness:} $\mathcal{J}$ annihilates $\ker(\mathcal{S})$ and defines a bounded skew-symmetric operator on $H_{\mathcal{S}}$ with explicit operator-norm bound
    \begin{multline}
        \|\mathcal{S}^{-1/2}\mathcal{J}\mathcal{S}^{-1/2}\|_{\mathrm{op}} \;\le\; \rho_{\mathrm{spec}}(\bM_{\mathrm{Ek}}) \\
        = \frac{1}{2}\left|\mathrm{Ek}^{-1} + \frac{1-\alpha'}{\alpha}\right| + \frac{1}{2}\sqrt{\left(\mathrm{Ek}^{-1} - \frac{1-\alpha'}{\alpha}\right)^{\!2} + \frac{4\rho_s}{\rho\alpha\mathrm{Ek}}} < \infty.
        \label{eq:thm3_rhoB}
    \end{multline}
    Thus $\mathcal{L} = \mathcal{S}+\mathcal{J}: H_{\mathcal{S}}\to H_{\mathcal{S}}'$ is a coercive isomorphism.
    \item[\textnormal{(b)}] \emph{Exact Schur-complement gyroscopic resistance enhancement:} For any continuous linear surjection $P^\top: H_{\mathcal{S}}\to\R^d$ with adjoint $P:\R^d\to H_{\mathcal{S}}'$ (in particular, transverse counterflow $\langle\bw_\perp\rangle_Y$ is always continuous on $H_{\mathcal{S}}$, and full 3D counterflow $\langle\bw\rangle_Y$ is continuous whenever $\mathcal{C}_{\mathrm{sh}}(\Omega_f)<\infty$ or $\eta_s>0$ with $n_z\not\equiv 0$ on $\partial\Omega_f$), let $V_0 := \ker(P^\top)$, let $\iota_0 : V_0 \hookrightarrow H_{\mathcal{S}}$ be the inclusion and $\Pi_0 := \iota_0^* : H_{\mathcal{S}}' \to V_0'$ the dual restriction map ($\langle\Pi_0 f, w\rangle_{V_0',V_0} := \langle f, \iota_0 w\rangle$), with $\mathcal{S}_0 := \Pi_0\mathcal{S}\iota_0$, $\mathcal{J}_0 := \Pi_0\mathcal{J}\iota_0$, effective resistance $\bR_{\mathrm{eff}} := (P^\top(\mathcal{S}+\mathcal{J})^{-1}P)^{-1}$, and purely dissipative resistance $\bR_{\mathcal{S}} := (P^\top\mathcal{S}^{-1}P)^{-1}$. Then
    \begin{equation}
        \bR_{\mathrm{eff}}^{\mathrm{sym}} := \frac{1}{2}(\bR_{\mathrm{eff}} + \bR_{\mathrm{eff}}^\top) = \bR_{\mathcal{S}} + \bR_{\mathrm{gyro}} \;\succeq\; \bR_{\mathcal{S}},
        \label{eq:thm3_schur}
    \end{equation}
    where $\bJ^\top\bR_{\mathrm{gyro}}\bJ = \langle \Pi_0\mathcal{J}u_{\mathcal{S}}(\bJ), (\mathcal{S}_0 + \mathcal{J}_0^\top\mathcal{S}_0^{-1}\mathcal{J}_0)^{-1}\Pi_0\mathcal{J}u_{\mathcal{S}}(\bJ)\rangle \ge 0$ ($u_{\mathcal{S}}(\bJ) = \mathcal{S}^{-1}P\bR_{\mathcal{S}}\bJ$), and equivalently
    \begin{equation}
        \bJ^\top\bR_{\mathrm{eff}}^{\mathrm{sym}}\bJ = \min_{\substack{v\in H_{\mathcal{S}}\\ P^\top v = \bJ}} \Bigl\{\langle v,\mathcal{S}v\rangle + \langle\Pi_0\mathcal{J}v,\, \mathcal{S}_0^{-1}\Pi_0\mathcal{J}v\rangle\Bigr\}.
        \label{eq:thm3_cgm}
    \end{equation}
    Hence dissipationless Coriolis and reactive Magnus ($\alpha'$) forces never reduce longitudinal thermal resistance below the $\mathcal{J}=0$ baseline $\bR_{\mathcal{S}}$. (Note that zero net macroscopic mass flux requires a compensating macroscopic pressure Lagrange multiplier, distinct from pure fountain forcing $\nabla\bar{p}=\mathbf{0}$; the Schur identity~\eqref{eq:thm3_schur}--\eqref{eq:thm3_cgm} applies unchanged on the closed zero-net-mass-flux subspace, or with an augmented flux map, whenever the net mass flux is continuous on $H_{\mathcal{S}}$, as in the numerical verification of Section~\ref{sec:numerics}.)
    \item[\textnormal{(c)}] \emph{Normalized antisymmetric resistance ceiling vs.\ distinct bulk thermal-Hall tangent:}
    \begin{enumerate}
        \item[\textnormal{(i)}] \emph{Porous-medium upper bound (and clamped-pore limiting ceiling):} Assuming $P^\top$ maps surjectively onto the two-dimensional orthogonal transverse counterflow flux space spanned by $(\hat{\mathbf{x}},\hat{\mathbf{y}})\perp\hat{\mathbf{z}}$ (rank-two transverse flux surjectivity; note that a single diagonal periodic tube can percolate along both $\hat{\mathbf{x}}$ and $\hat{\mathbf{y}}$ with only a rank-one transverse flux image), $R_{xy}^{\mathrm{skew}} := \frac{1}{2}(R_{xy} - R_{yx})$ obeys
        \begin{equation}
            \frac{|R_{xy}^{\mathrm{skew}}|}{\sqrt{R_{xx} R_{yy}}} \;\le\; \rho_{\mathrm{spec}}(\bM_{\mathrm{Ek}}),
            \label{eq:thm3_hall}
        \end{equation}
        whose $\mathrm{Ek}\to\infty$ limit is the \emph{limiting normalized antisymmetric-resistance ceiling} $|1-\alpha'|/\alpha$, and whose left-hand side coincides with the transverse Hall tangent $|R_{xy}^{\mathrm{skew}}|/R_{xx}$ under $C_4$/transverse isotropy. Equation~\eqref{eq:thm3_hall} is strictly an upper bound, not a universal convergence prediction: for instance, on a pore whose dissipative operator retains uniform zero-rotation coercivity on the active space (ruling out compatible free-slip rigid motions at $\Omega = 0$) with fixed $\eta_n,\eta_s > 0$ and $\alpha' \ne 1$, sending $\Omega\downarrow 0$ gives $\mathrm{Ek}\to\infty$ while $\mathcal{J}=O(\Omega)$ and $|R_{xy}^{\mathrm{skew}}|/\sqrt{R_{xx}R_{yy}} = O(\Omega)\to 0 < |1-\alpha'|/\alpha$.
        \item[\textnormal{(ii)}] \emph{Distinct bulk regime:} In wall-free uniform zero-mass-flux counterflow ($\eta_n = 0$), the exact bulk thermal-Hall tangent is $\tan\theta_H^{\mathrm{bulk}} = |\rho_n/\rho - \alpha'|/\alpha$ (distinct from the $\eta_n\to 0$ limit of a no-slip pore, where $\mathrm{Ek}\to 0$ and $\rho_{\mathrm{spec}}(\bM_{\mathrm{Ek}})\to\infty$).
    \end{enumerate}
    \item[\textnormal{(d)}] \emph{Geometric-shadowing floor vs.\ zero-mass-flux open-corridor escape:} For rotation-aligned counterflow ($\hat{\be} = \hat{\mathbf{z}}$, arbitrary $\mathrm{Re}_n,\mathrm{Re}_s \in [0,\infty)$, even at $\eta_n = \eta_s = 0$), whenever $\mathcal{C}_{\mathrm{sh}}(\Omega_f)\in(0,\infty)$, every $\bw = \bv_n - \bv_s \in H_\sigma(\Omega_f)$ obeys the kinematic floor $\mathcal{D}_{\mathrm{HV}} := \frac{2\Omega\rho_s\alpha}{|Y|}\int_{\Omega_f}|\bP_\perp\bw|^2\,d\bx \ge \frac{2\Omega\rho_s\alpha}{\mathcal{C}_{\mathrm{sh}}(\Omega_f)}\langle w_z\rangle_Y^2$; under zero net macroscopic mass flux $\langle\rho_n\bv_n + \rho_s\bv_s\rangle_Y = \mathbf{0}$ (so $\langle w_z\rangle_Y = Q/(\rho_s s T)$),
    \begin{equation}
        \mathcal{D}_{\mathrm{HV}} := \frac{2\Omega\rho_s\alpha}{|Y|}\int_{\Omega_f}|\bP_\perp(\bv_n - \bv_s)|^2\,d\bx \;\ge\; \frac{2\Omega\rho_s\alpha}{\mathcal{C}_{\mathrm{sh}}(\Omega_f)}\left(\frac{Q}{\rho_s s T}\right)^{\!2}.
        \label{eq:thm3_shadow}
    \end{equation}
    If $\Omega_f$ percolates along $\hat{\mathbf{z}}$ and there exist a finite open cover $\{U_j\}_{j=1}^M$ of $\T_{L_x}\times\T_{L_y}$, heights $z_j\in\T_{L_z}$, and clearances $\delta_j > 0$ such that every slab $U_j\times(z_j-\delta_j,z_j+\delta_j)\subset \T^3_L\setminus\overline{\Omega_f}$, then $0 < \mathcal{C}_{\mathrm{sh}}(\Omega_f) < \infty$. Conversely, if $\Sigma_{\mathrm{open}}$ has non-empty interior, then Lipschitz regularity of $\Omega_f$ implies $\partial\Omega_f \subset \overline{\T^3_L\setminus\overline{\Omega_f}}$ and hence $\operatorname{int}(\Sigma_{\mathrm{open}})\times\T_{L_z}\subset\Omega_f$, so $\mathcal{C}_{\mathrm{sh}}(\Omega_f) = \infty$, and for any nonnegative $f\in C_c^\infty(\operatorname{int}(\Sigma_{\mathrm{open}}))$ with $\int f > 0$ (whose support $\supp(f)\times\T_{L_z}$ lies at strictly positive distance from $\partial\Omega_f$), the zero-mass-flux pair $\bv_n = \beta_s f\hat{\mathbf{z}}$, $\bv_s = -\beta_n f\hat{\mathbf{z}}$ satisfies $\rho_n\bv_n + \rho_s\bv_s \equiv \mathbf{0}$, no-slip, impermeability, $Q = \rho_s s T\langle f\rangle_Y \ne 0$, and $\mathcal{D}_{\mathrm{HV}} = 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Kernel characterization, quotient completeness, and boundedness of $\mathcal{J}$ on $H_{\mathcal{S}}$).}
If $\langle u,\mathcal{S}u\rangle = 0$ for $u=(\bv_n,\bv_s)\in V$, then $\bv_n\equiv\mathbf{0}$ (Poincar\'e on $V_\sigma$) and $\bP_\perp\bv_s=\mathbf{0}$, so $\bv_s = v_{s,z}\hat{\mathbf{z}}$. For $\eta_s > 0$, $\bD(\bv_s)=\mathbf{0}$ forces $\bv_s = c\hat{\mathbf{z}}$, and Korn's second inequality on Lipschitz $\Omega_f$~\cite{BoyerFabrie2013} plus Rellich--Kondrachov compactness $H^1(\Omega_f)\hookrightarrow L^2(\Omega_f)$ establish quotient norm equivalence and completeness of $H_{\mathcal{S}}$. For $\eta_s = 0$, extending $\bv_s = v_{s,z}\hat{\mathbf{z}}\in H_\sigma(\Omega_f)$ by $\mathbf{0}$ outside $\Omega_f$ gives $\tilde{\bv}_s = \tilde{v}_{s,z}\hat{\mathbf{z}}\in L^2(\T^3_L)^3$ with $\partial_z\tilde{v}_{s,z} = \divg\tilde{\bv}_s = 0$ in $\mathcal{D}'(\T^3_L)$, so $\tilde{v}_{s,z}(x,y,z)=g(x,y)$ a.e.\ and Fubini forces $g=0$ a.e.\ outside $\Sigma_{\mathrm{open}}$. Substituting $\bv_s = \bv_n - \bw$ into the integrand of $\langle u^{(1)},\mathcal{J}u^{(2)}\rangle$ gives
\begin{multline}
    2\Omega\Bigl[\rho\,\bv_n^{(1)}\cdot(\hat{\mathbf{z}}\times\bv_n^{(2)}) - \rho_s\bv_n^{(1)}\cdot(\hat{\mathbf{z}}\times\bw^{(2)}) \\
    - \rho_s\bw^{(1)}\cdot(\hat{\mathbf{z}}\times\bv_n^{(2)}) + \rho_s(1-\alpha')\bw^{(1)}\cdot(\hat{\mathbf{z}}\times\bw^{(2)})\Bigr].
\end{multline}
Because $\hat{\mathbf{z}}\times\mathbf{a} = \hat{\mathbf{z}}\times(\bP_\perp\mathbf{a})$ is unitary on $\bP_\perp\R^3$, this depends exclusively on $\bP_\perp\bv_n$ and $\bP_\perp\bw$ and vanishes identically on $\ker(\mathcal{S})$. Setting $\tilde{\bx} := \sqrt{\eta_n\lambda_1(\Omega_f)}\,\bP_\perp\bv_n$ and $\tilde{\mathbf{y}} := \sqrt{2\Omega\rho_s\alpha}\,\bP_\perp\bw$, the Stokes Poincar\'e inequality on $V_\sigma(\Omega_f)$ yields $\langle u,\mathcal{S}u\rangle \ge \frac{1}{|Y|}\int_{\Omega_f}(|\tilde{\bx}|^2 + |\tilde{\mathbf{y}}|^2)\,d\bx$, while pointwise the $\mathcal{J}$-integrand equals $(\tilde{\bx}^{(1)},\tilde{\mathbf{y}}^{(1)})(\bM_{\mathrm{Ek}}\otimes J_2)(\tilde{\bx}^{(2)},\tilde{\mathbf{y}}^{(2)})^\top$ with $J_2 = \hat{\mathbf{z}}\times(\cdot)$. Since $\|\bM_{\mathrm{Ek}}\otimes J_2\|_2 = \rho_{\mathrm{spec}}(\bM_{\mathrm{Ek}})$, Cauchy--Schwarz establishes \eqref{eq:thm3_rhoB}, and Lax--Milgram~\cite{Evans2010} yields invertibility since $\langle u,(\mathcal{S}+\mathcal{J})u\rangle = \|u\|_{\mathcal{S}}^2$.

\emph{Step 2 (Exact Schur-complement identity and Cherkaev--Gibiansky--Milton minimization).}
The matrix $P^\top(\mathcal{S}+\mathcal{J})^{-1}P$ is invertible: for $\bF\ne\mathbf{0}$ and $u = (\mathcal{S}+\mathcal{J})^{-1}P\bF$ one has $u\ne 0$, because $P$ is injective, and $\bF\cdot P^\top u = \langle u,\mathcal{S}u\rangle > 0$. Fix $\bJ\in\R^d$, let $u = (\mathcal{S}+\mathcal{J})^{-1}P\bF$ satisfy $P^\top u = \bJ$ ($\bF = \bR_{\mathrm{eff}}\bJ$), and set $\delta u := u - u_{\mathcal{S}}(\bJ) \in V_0$. By $\mathcal{S}$-orthogonality of $u_{\mathcal{S}}$ to $V_0$, $\bJ^\top\bR_{\mathrm{eff}}^{\mathrm{sym}}\bJ = \langle u,\mathcal{S}u\rangle = \bJ^\top\bR_{\mathcal{S}}\bJ + \langle\delta u,\mathcal{S}_0\delta u\rangle$. Projecting $(\mathcal{S}+\mathcal{J})(u_{\mathcal{S}}+\delta u) = P\bF$ onto $V_0$ gives $(\mathcal{S}_0 + \mathcal{J}_0)\delta u = -\Pi_0\mathcal{J}u_{\mathcal{S}}$, whence
\begin{align}
    \langle\delta u,\mathcal{S}_0\delta u\rangle &= \left\langle\Pi_0\mathcal{J}u_{\mathcal{S}},\, (\mathcal{S}_0 - \mathcal{J}_0)^{-1}\mathcal{S}_0(\mathcal{S}_0 + \mathcal{J}_0)^{-1}\Pi_0\mathcal{J}u_{\mathcal{S}}\right\rangle \nonumber\\
    &= \left\langle\Pi_0\mathcal{J}u_{\mathcal{S}},\, (\mathcal{S}_0 + \mathcal{J}_0^\top\mathcal{S}_0^{-1}\mathcal{J}_0)^{-1}\Pi_0\mathcal{J}u_{\mathcal{S}}\right\rangle \ge 0.
\end{align}
Minimizing the strictly convex quadratic functional in \eqref{eq:thm3_cgm} over $v = u_{\mathcal{S}} + w$ ($w\in V_0$) yields $(\mathcal{S}_0 + \mathcal{J}_0^\top\mathcal{S}_0^{-1}\mathcal{J}_0)w_* = -\mathcal{J}_0^\top\mathcal{S}_0^{-1}\Pi_0\mathcal{J}u_{\mathcal{S}}$, whose minimum value reproduces $\bJ^\top(\bR_{\mathcal{S}} + \bR_{\mathrm{gyro}})\bJ$ via the Woodbury identity~\cite{CherkaevGibiansky1994,Milton2002} (see~\cite{Milton2002}, \S13.4), proving Part~(b).

\emph{Step 3 (Antisymmetric-resistance bound and separate bulk tangent).}
For unit-flux solutions $u_x, u_y\in H_{\mathcal{S}}$, $2R_{xy}^{\mathrm{skew}} = \langle u_x, (\mathcal{S}+\mathcal{J})u_y\rangle - \langle u_y, (\mathcal{S}+\mathcal{J})u_x\rangle = 2\langle u_x, \mathcal{J}u_y\rangle$, so Step~1 gives $|R_{xy}^{\mathrm{skew}}| \le \rho_{\mathrm{spec}}(\bM_{\mathrm{Ek}})\sqrt{R_{xx} R_{yy}}$. Independently, in wall-free uniform zero-mass-flux counterflow ($\bv_n = \beta_s\bw$, $\bv_s = -\beta_n\bw$, $\eta_n = 0$), dividing the two momentum equations by $\rho_n$ and $\rho_s$ and subtracting cancels $\nabla p$ and gives $-s\nabla T = 2\Omega\alpha\,\bP_\perp\bw + 2\Omega(\beta_n - \alpha')\hat{\mathbf{z}}\times\bw$, yielding $\tan\theta_H^{\mathrm{bulk}} = |\rho_n/\rho - \alpha'|/\alpha$ for transverse counterflow ($\bw\perp\hat{\mathbf{z}}$).

\emph{Step 4 (Geometric-shadowing floor, open-cover partition of unity, and zero-mass-flux escape).}
For any $\phi\in H^1(\Omega_f)$ with $\partial_z\phi = -1$ a.e., $\hat{\mathbf{z}}+\nabla\phi = \nabla_\perp\phi$ is purely transverse and $\int_{\Omega_f}\bw\cdot\nabla\phi\,d\bx = 0$ for every $\bw\in H_\sigma(\Omega_f)$. Hence
\begin{equation}
    \langle w_z\rangle_Y = \frac{1}{|Y|}\int_{\Omega_f}(\bP_\perp\bw)\cdot\nabla_\perp\phi\,d\bx \implies \langle w_z\rangle_Y^2 \le \left(\frac{1}{|Y|}\int_{\Omega_f}|\bP_\perp\bw|^2\,d\bx\right)\mathcal{C}_{\mathrm{sh}}(\Omega_f),
\end{equation}
taking the infimum over admissible $\phi$ (with axial percolation ensuring $\mathcal{C}_{\mathrm{sh}} > 0$) and imposing zero net mass flux ($\langle w_z\rangle_Y = Q/(\rho_s s T)$) to prove \eqref{eq:thm3_shadow}. Under the open-cover hypothesis, let $\{\chi_j\}_{j=1}^M \subset C^\infty(\T_{L_x}\times\T_{L_y})$ be a smooth partition of unity subordinate to $\{U_j\}$, and let $g_j\in C^\infty(\T_{L_z})$ satisfy $g_j'(z) = -1$ outside $(z_j-\delta_j, z_j+\delta_j)$ (smoothing the periodic $+L_z$ jump strictly inside the solid slab). Then $\phi(x,y,z) := \sum_{j=1}^M \chi_j(x,y)g_j(z)\in C^\infty(\T^3_L)$ satisfies $\partial_z\phi \equiv -1$ everywhere in $\Omega_f$ and $|\nabla_\perp\phi|\in L^\infty(\Omega_f)$, proving $\mathcal{C}_{\mathrm{sh}}(\Omega_f) < \infty$. Conversely, if $\Sigma_{\mathrm{open}}$ has non-empty interior, periodicity forces $\int_0^{L_z}\partial_z\phi\,dz = 0 \ne -L_z$ on $\operatorname{int}(\Sigma_{\mathrm{open}})$ ($\mathcal{C}_{\mathrm{sh}} = \infty$), and $\bv_n = \beta_s f\hat{\mathbf{z}}$, $\bv_s = -\beta_n f\hat{\mathbf{z}}$ ($f\in C_c^\infty(\operatorname{int}(\Sigma_{\mathrm{open}}))$, $\int f > 0$) achieves pointwise zero mass flux, $Q = \rho_s s T\langle f\rangle_Y \ne 0$, and $\mathcal{D}_{\mathrm{HV}} = 0$.
\end{proof}

\section{Theorem 4: Broadband Fourth-to-Second Sound Sum Rule, Strict Peak-Loss Ceiling, and Waveguide Attenuation}
\label{sec:thm4}

\begin{theorem}[Broadband Porous Attenuation Sum Rule, Strict Peak Ceiling, and Waveguide Expansion]
\label{thm:acoustics}
Let $\Omega_f \subset \T^3_L$ be a bounded open Lipschitz rigid pore space with $\mathcal{H}^2(\partial\Omega_f) > 0$ on every connected component, percolating along $\hat{\be}$ with geometric potential-flow tortuosity $1/\tau_s = |\Omega_f|^{-1}\int_{\Omega_f}|\hat{\be}+\nabla\chi_e|^2\,d\bx \in (0,1]$ (componentwise additive pressure gauges on disconnected pores). For angular frequency $\omega > 0$ and $f_0 \ne 0$, let $\bv_n(\cdot;\omega) \in V_\sigma(\Omega_f;\C)$ (pressure $p_n\in L^2(\Omega_f;\C)/\C$ per component) be the unique weak solution of the time-harmonic ($e^{-i\omega t}$) unsteady Stokes problem
\begin{equation}
    -i\omega\rho_n\bv_n = f_0\hat{\be} - \nabla p_n + \eta_n\Delta\bv_n \quad \text{in } \Omega_f, \qquad \divg\bv_n = 0, \qquad \bv_n|_{\partial\Omega_f} = \mathbf{0},
\end{equation}
and define the dimensionless dynamic normal-fluid unclamping response $Y(\omega) := \frac{-i\omega\rho_n}{f_0}\langle\bv_n(\cdot;\omega)\cdot\hat{\be}\rangle_{\Omega_f}$ (where with $s=-i\omega$, $Y(s)/s$ is a Stieltjes function and $Y(s)$ is a complete Bernstein-type response function~\cite{JKD1987,AvellanedaTorquato1991}). Then:
\begin{enumerate}
    \item[\textnormal{(a)}] \emph{Exact viscosity-independent and tortuosity-normalized pore-shape-independent broadband sum rule (general possibly disconnected pores):}
    \begin{equation}
        \int_0^\infty \bigl(-\mathrm{Im}\,Y(\omega)\bigr)\,\frac{d\omega}{\omega} = \frac{\pi}{2\tau_s} \iff \tau_s\int_0^\infty \bigl(-\mathrm{Im}\,Y(\omega)\bigr)\,\frac{d\omega}{\omega} = \frac{\pi}{2},
        \label{eq:thm4_sumrule}
    \end{equation}
    with $\lim_{\omega\to 0^+}Y(\omega) = 0$ and $\lim_{\omega\to\infty}Y(\omega) = 1/\tau_s$.
    \item[\textnormal{(b)}] \emph{Strict unattainable peak-loss ceiling:}
    \begin{equation}
        \sup_{\omega > 0}\bigl(-\mathrm{Im}\,Y(\omega)\bigr) \;<\; \frac{1}{2\tau_s}.
        \label{eq:thm4_peak}
    \end{equation}
    Strict inequality holds in every rigid Lipschitz no-slip porous geometry. For single-pore benchmarks ($\tau_s = 1$), exact Bessel/hyperbolic solutions yield $Y_{\mathrm{pipe}}(\omega) = 1 - \frac{2J_1(w)}{wJ_0(w)} = -\frac{J_2(w)}{J_0(w)} = \frac{I_2(z)}{I_0(z)}$ ($w = \sqrt{i}\,\mathrm{Wo}$, $z = \sqrt{-i}\,\mathrm{Wo}$, $\mathrm{Wo} = R\sqrt{\omega/\nu_n}$) with numerical maximum $\approx 0.377452$ at $\mathrm{Wo} \approx 2.5150$, and $Y_{\mathrm{slit}}(\omega) = 1 - \frac{\tanh z}{z}$ ($\mathrm{Wo} = h\sqrt{\omega/\nu_n}$) with numerical maximum $\approx 0.417227$ at $\mathrm{Wo} \approx 1.5939$.
    \item[\textnormal{(c)}] \emph{Coupled acoustic dispersion invariants and trace sum rule (connected communicating pores):} Assume further that $\Omega_f$ is a \emph{connected communicating pore network supporting a single equilibrated macroscopic thermodynamic state} $(\delta p,\delta T)$ (for disconnected fluid components, e.g., a conducting tube plus a disjoint sealed cavity, separate componentwise mass/entropy equations apply and geometric $\tau_s^{-1}$ differs from the conducting tube's physical fourth-sound speed ratio). In the homogenized long-wavelength acoustic model ($k\ell_{\mathrm{pore}}\ll 1$) of this connected rigid pore network with negligible thermal expansion ($\partial\rho/\partial T|_p = 0$, neglecting vortex mutual friction and thermal/heat exchange with the solid walls, and retaining full entropy-density conservation $\delta(\rho s) = s\,\delta p/c_1^2 + \rho(c_p/T)\delta T$), the unordered complex squared phase speeds $\{z_1(\omega), z_2(\omega)\}$ (eigenvalues of $M_{\mathrm{disp}}(Y(\omega))$) obey the exact symmetric trace and determinant identities
    \begin{equation}
        z_1(\omega) + z_2(\omega) = c_4^2 + \left(\frac{\rho_n}{\rho}c_1^2 + \frac{\rho_s}{\rho}c_2^2\right)Y(\omega), \qquad z_1(\omega)z_2(\omega) = \frac{c_1^2 c_2^2}{\tau_s}Y(\omega),
        \label{eq:thm4_trace}
    \end{equation}
    where $c_4^2 := \frac{1}{\tau_s}\bigl(\frac{\rho_s}{\rho}c_1^2 + \frac{\rho_n}{\rho}c_2^2\bigr) = c_{4,0}^2/\tau_s$ is the exact two-term Atkins fourth-sound speed squared~\cite{Atkins1959}. Consequently, the unordered root set converges to $\{0, c_4^2\}$ as $\omega\to 0^+$ and to $\{c_1^2/\tau_s, c_2^2/\tau_s\}$ as $\omega\to\infty$ (with $\{c_1^2, c_2^2\}$ at $\tau_s = 1$). (Global branch connectivity across $\omega\in(0,\infty)$ is not universal across all $\beta_s\in(0,1)$: at $\beta_s\to 0^+$ for fixed $c_1>c_2$, $M_{\mathrm{disp}}(Y;0)$ has distinct eigenvalues $\{c_1^2 Y, c_2^2/\tau_s\}$ across $[0,\infty]$, so for sufficiently small $\beta_s>0$ the nonzero low-frequency root connects to the second-sound limit rather than first sound; the separated-speed second-sound branch is instead identified locally in the asymptotic regime $c_2 \ll c_1$ at fixed $\beta_s\in(0,1)$ used in Part~(d).) As an exact identity of the homogenized model over $\omega\in(0,\infty)$ (physically applicable where $k\ell_{\mathrm{pore}}\ll 1$),
    \begin{equation}
        \int_0^\infty \Bigl[-\mathrm{Im}\bigl(z_1(\omega) + z_2(\omega)\bigr)\Bigr]\frac{d\omega}{\omega} = \frac{\pi}{2\tau_s}\left(\frac{\rho_n}{\rho}c_1^2 + \frac{\rho_s}{\rho}c_2^2\right) = \frac{\pi}{2}\left(\frac{c_1^2 + c_2^2}{\tau_s} - c_4^2\right).
        \label{eq:thm4_coupled_sum}
    \end{equation}
    \item[\textnormal{(d)}] \emph{Straight-duct wall attenuation and weak-damping waveguide expansion:} Let $\Omega = \Sigma\times\R$ be an axially uniform rigid straight duct ($\tau_s = 1$, area $A$, perimeter $P$) with hydraulic Womersley number $\mathrm{Wo}_\Sigma := (A/P)\sqrt{\omega/\nu_n}$ ($\mathrm{Wo}_\Sigma = h\sqrt{\omega/\nu_n}$ for a slit of half-height $h$, $\frac{1}{2}R\sqrt{\omega/\nu_n}$ for a circular pipe of radius $R$).
    \begin{enumerate}
        \item[\textnormal{(i)}] \emph{High-frequency viscous wall attenuation on $C^2$ cross-sections:} Assume $\Sigma\subset\R^2$ is a bounded connected open $C^2$ cross-section (or periodic planar slit $\Sigma = (0,2h)\times\T_{L_y}$), with signed boundary curvature $\kappa(s)\in C(\partial\Sigma)$ and total curvature $\kappa_{\mathrm{tot}} := \int_{\partial\Sigma}\kappa(s)\,ds = 2\pi\chi(\Sigma)$. Taking first the bulk-inviscid, vortex-free reduced $c_1/c_2\to\infty$ model at fixed $\beta_s\in(0,1)$ (where the separated-speed second-sound root of \eqref{eq:thm4_trace} satisfies $z_2(\omega) = \frac{c_2^2 Y(\omega)}{\beta_s + \beta_n Y(\omega)}$ identically, up to $O(c_2^4/c_1^2)$ at finite $c_1$), and then expanding the reduced model as $\mathrm{Wo}_\Sigma\to\infty$ at fixed $(\Sigma,\nu_n,c_2,\beta_s)$ (physically applicable in the overlap window $1 \ll \mathrm{Wo}_\Sigma \ll (A/P)\sqrt{c_2/(\nu_n\ell_{\mathrm{pore}})}$---reducing for $\ell_{\mathrm{pore}}\sim A/P$ to $1 \ll \mathrm{Wo}_\Sigma \ll \sqrt{(A/P)c_2/\nu_n}$, equivalently $k_2(A/P)\ll 1$, which requires $(A/P)c_2/\nu_n\gg 1$---alongside the independent transverse-cutoff restriction $\omega < \omega_{c,1}$), $Y(\omega) = 1 - \frac{P}{A}\sqrt{\frac{\nu_n}{\omega}}\frac{1+i}{\sqrt{2}} + \frac{i\nu_n\kappa_{\mathrm{tot}}}{2A\omega} + O(\mathrm{Wo}_\Sigma^{-3})$ yields
        \begin{align}
            \alpha_{2,\mathrm{wall}}(\omega) &= +\mathrm{Im}\!\left[\frac{\omega}{c_2}\sqrt{\beta_s Y(\omega)^{-1} + \beta_n}\right] \nonumber\\
            &= \frac{P}{2A}\beta_s\sqrt{\frac{\omega\nu_n}{2c_2^2}} + \frac{\nu_n}{c_2}\!\left[\frac{P^2}{A^2}\frac{\beta_s(4-\beta_s)}{8} - \frac{\kappa_{\mathrm{tot}}}{4A}\beta_s\right] + O\!\left(\frac{\omega}{c_2}\mathrm{Wo}_\Sigma^{-3}\right) \nonumber\\
            &= \frac{P}{2A}\beta_s\sqrt{\frac{\omega\nu_n}{2c_2^2}} + O\!\left(\frac{\omega}{c_2}\mathrm{Wo}_\Sigma^{-2}\right).
            \label{eq:thm4_wall}
        \end{align}
        Thus in the reduced $c_1/c_2\to\infty$ model, the difference from the leading $\omega^{1/2}$ term tends as $\mathrm{Wo}_\Sigma\to\infty$ at fixed duct to a nonzero constant of dimensional order $(\omega/c_2)\mathrm{Wo}_\Sigma^{-2}$: specifically $\frac{\nu_n}{c_2 h^2}\frac{\beta_s(4-\beta_s)}{8}$ for the planar slit ($\kappa_{\mathrm{tot}}=0$, $P/A=1/h$) and $\frac{\nu_n(3\beta_s-\beta_s^2)}{2R^2 c_2}$ for the circular pipe ($\kappa_{\mathrm{tot}}=2\pi$, $P/A=2/R$, $A=\pi R^2$). ($C^2$ regularity is used to establish the $O(\mathrm{Wo}_\Sigma^{-2})$ curvature term and $O(\mathrm{Wo}_\Sigma^{-3})$ remainder via tubular coordinates; we do not assert this higher-order expansion on general non-smooth Lipschitz boundaries.)
        \item[\textnormal{(ii)}] \emph{Energy-flux identity, finite-damping obstruction, and fundamental-plane-branch weak-damping expansion:}
        \begin{itemize}
            \item[\textnormal{(A)}] \emph{Exact conditional energy-flux identity:} For any damped time-harmonic eigenmode $\propto e^{i(kx-\omega t)}$ ($\mathrm{Re}\,k > 0$, $\alpha_2 := \mathrm{Im}\,k \ge 0$) obeying the stipulated local energy balance $\partial_t\mathcal{E} + \divg\bS = -(\mathcal{D}_{\mathrm{bulk}} + \mathcal{D}_{\mathrm{visc,wall}} + \mathcal{D}_{\mathrm{MF}})$ for period-averaged, cross-section-integrated quadratic modal energy flux $\langle S_x\rangle > 0$ (decaying as $e^{-2\alpha_2 x}$) and zero lateral leakage ($\int_{\partial\Sigma}\langle\bS\cdot\bn\rangle\,ds = 0$), one has $\alpha_2(\omega) = (\langle\mathcal{D}_{\mathrm{bulk}}\rangle + \langle\mathcal{D}_{\mathrm{visc,wall}}\rangle + \langle\mathcal{D}_{\mathrm{MF}}\rangle)/(2\langle S_x\rangle)$.
            \item[\textnormal{(B)}] \emph{Exact finite-damping strict bound:} For the uniform plane-wave dispersion $k^2 = (\omega^2 + i\omega\Gamma)/c_2^2$ with $\Gamma = \frac{\kappa_q B}{3}L_0 > 0$, one obtains
            \begin{equation*}
                \alpha_2(\omega) = \frac{\omega}{c_2}\sqrt{\frac{\sqrt{1+(\Gamma/\omega)^2}-1}{2}} < \frac{\Gamma}{2c_2}
            \end{equation*}
            strictly for every $\Gamma > 0$.
            \item[\textnormal{(C)}] \emph{Fundamental-plane-branch weak-damping expansion (homogenized averaged-admittance closure):} On a bounded $C^2$ cross-section $\Sigma$ (or periodic planar slit), under the homogenized averaged-admittance closure (applying the uncoupled wall admittance $Y(\omega)$ to the cross-section-averaged mutual-friction forcing), the fundamental-plane-branch ($q=0$, strictly below transverse Neumann cutoffs $\omega_{c,1} = c_2 q_1$) dispersion relation incorporating $Y(\omega)$, uniform mutual-friction relaxation $\Gamma_{\mathrm{mf}} = \frac{\kappa_q B}{3}L_0 \ge 0$, and bulk diffusivity $D_2 \ge 0$ in the $c_1\gg c_2$ limit reads
            \begin{equation}
                k^2\Bigl(c_2^2 - i\omega D_2\bigl(\beta_s Y(\omega)^{-1} + \beta_n\bigr) + D_2\Gamma_{\mathrm{mf}}\Bigr) = \omega^2\left(\beta_s Y(\omega)^{-1} + \beta_n + \frac{i\Gamma_{\mathrm{mf}}}{\omega}\right).
                \label{eq:thm4_disp_fund}
            \end{equation}
            With $\delta_{\mathrm{damp}} := \max\{\omega D_2/c_2^2,\ \mathrm{Wo}_\Sigma^{-1},\ \Gamma_{\mathrm{mf}}/\omega\}\ll 1$, Taylor expansion within this homogenized closure rigorously gives
            \begin{equation}
                \alpha_2(\omega) = \mathrm{Im}\,k = \frac{\omega^2 D_2}{2c_2^3} + \frac{P}{2A}\beta_s\sqrt{\frac{\omega\nu_n}{2c_2^2}} + \frac{\kappa_q B}{6c_2}L_0 + O\!\left(\frac{\omega}{c_2}\delta_{\mathrm{damp}}^2\right).
                \label{eq:thm4_weak}
            \end{equation}
            By contrast, a higher propagating transverse mode ($q > 0$, $\omega > c_2 q$) obeying $k^2 = (\omega^2 + i\omega\Gamma_{\mathrm{mf}})/c_2^2 - q^2$ acquires the inverse group-velocity enhancement factor $(1 - c_2^2 q^2/\omega^2)^{-1/2} > 1$ already at first order ($\alpha_2^{(q)} = \frac{\Gamma_{\mathrm{mf}}}{2c_2}(1-c_2^2 q^2/\omega^2)^{-1/2} + O((\omega/c_2)(\Gamma_{\mathrm{mf}}/\omega)^3)$, nonuniform as $\omega\downarrow c_2 q$); for spatially varying $L(x_\perp)$, formal first-order evaluation of (A) replaces $L_0$ by the mode-weighted average $\langle L\rangle_{\Sigma,\mathrm{mode}} \ge \inf_\Sigma L$.
        \end{itemize}
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Stokes spectral theorem and Parseval identity).}
Because $\mathcal{H}^2(\partial\Omega_f) > 0$ on every connected component of $\Omega_f$, $V_\sigma(\Omega_f;\C)$ embeds densely and compactly into $H_\sigma(\Omega_f;\C)$~\cite{Temam2001,BoyerFabrie2013}, so the volume-normalized closed Dirichlet Stokes sesquilinear form $a(\bu,\bv) := \frac{1}{|\Omega_f|}\int_{\Omega_f}\nabla\bu:\nabla\overline{\bv}\,d\bx$ matching the intrinsic inner product $(\bu,\bv)_{\Omega_f} = \frac{1}{|\Omega_f|}\int_{\Omega_f}\bu\cdot\overline{\bv}\,d\bx$ defines via the Friedrichs representation theorem $(A\bu,\bv)_{\Omega_f} = a(\bu,\bv)$ (without requiring $H^2$ regularity on general Lipschitz pores) the positive self-adjoint Stokes operator $A := -\bP_\sigma\Delta$ with discrete spectrum $0 < \mu_1 \le \mu_2 \le \dots \to\infty$ and real orthonormal eigenbasis $\{\bphi_k\}_{k=1}^\infty \subset V_\sigma(\Omega_f)$ (cf.~\cite{AvellanedaTorquato1991}). Set $\omega_k := \nu_n\mu_k > 0$. Since $\hat{\be} = (\hat{\be} + \nabla\chi_e) - \nabla\chi_e$ with $\hat{\be}+\nabla\chi_e\in H_\sigma(\Omega_f)$ and $\nabla\chi_e\in H_\sigma(\Omega_f)^\perp$, $\bP_\sigma\hat{\be} = \hat{\be} + \nabla\chi_e$. Expanding $\bP_\sigma\hat{\be} = \sum_{k=1}^\infty c_k\bphi_k$ ($c_k = (\hat{\be},\bphi_k)_{\Omega_f}\in\R$), Parseval's identity yields $\sum_{k=1}^\infty c_k^2 = \|\bP_\sigma\hat{\be}\|_{H_\sigma}^2 = 1/\tau_s$.

\emph{Step 2 (Spectral representation and Tonelli sum rule).}
Projecting the unsteady Stokes equation gives $(-i\omega + \nu_n A)\bv_n = (f_0/\rho_n)\bP_\sigma\hat{\be}$, whence
\begin{equation}
    Y(\omega) = \sum_{k=1}^\infty c_k^2\frac{-i\omega}{\omega_k - i\omega} = \sum_{k=1}^\infty c_k^2\frac{\omega^2 - i\omega\omega_k}{\omega^2 + \omega_k^2}, \qquad -\mathrm{Im}\,Y(\omega) = \sum_{k=1}^\infty c_k^2\frac{\omega\omega_k}{\omega^2 + \omega_k^2} > 0.
\end{equation}
Because every summand is non-negative, Tonelli's theorem~\cite{Folland1999} justifies integrating term-by-term: $\int_0^\infty(-\mathrm{Im}\,Y(\omega))\frac{d\omega}{\omega} = \sum_{k=1}^\infty c_k^2\int_0^\infty\frac{\omega_k}{\omega^2+\omega_k^2}\,d\omega = \frac{\pi}{2}\sum_{k=1}^\infty c_k^2 = \frac{\pi}{2\tau_s}$, proving \eqref{eq:thm4_sumrule}. The limits $Y(0^+)=0$ and $Y(\infty)=1/\tau_s$ follow by Dominated Convergence~\cite{Rudin1987}.

\emph{Step 3 (Proof of strict peak-loss ceiling).}
Since $\frac{\omega\omega_k}{\omega^2+\omega_k^2}\le\frac{1}{2}$, $-\mathrm{Im}\,Y(\omega)\le\frac{1}{2\tau_s}$. By Weierstrass M-test convergence ($c_k^2/2$ majorant), $-\mathrm{Im}\,Y$ is continuous on $(0,\infty)$, vanishes as $\omega\to 0^+$ ($\le \omega/(\omega_1\tau_s)$) and as $\omega\to\infty$ (Dominated Convergence), and therefore attains its global supremum at some finite $\omega_*\in(0,\infty)$. If $-\mathrm{Im}\,Y(\omega_*) = \frac{1}{2\tau_s}$, then $c_k = 0$ for all $\omega_k \ne \omega_*$; because $\ker(A - (\omega_*/\nu_n)I) \subset V_\sigma(\Omega_f) \subset H_0^1(\Omega_f)^3$ is finite-dimensional, $\bu := \bP_\sigma\hat{\be} = \hat{\be}+\nabla\chi_e$ would lie in $H_0^1(\Omega_f)^3$. Yet $\Delta\chi_e = 0$ implies $\Delta u_j = 0$ in $\mathcal{D}'(\Omega_f)$ for each component $u_j$; testing against $u_j\in H_0^1(\Omega_f)$ forces $\|\nabla u_j\|_{L^2} = 0$, hence $\bu \equiv \mathbf{0}$ by Poincar\'e's inequality, contradicting $\|\bu\|_{H_\sigma}^2 = 1/\tau_s > 0$. This proves \eqref{eq:thm4_peak}.

\emph{Step 4 (First-principles coupled dispersion matrix and waveguide attenuation).}
For a homogenized plane wave $\propto e^{i(kx-\omega t)}$ (writing $h := \tau_s^{-1}$), pore-averaged velocities satisfy $\langle v_s\rangle_{\Omega_f} = \frac{k}{\omega}h(\frac{\delta p}{\rho} - s\delta T)$ and $\langle v_n\rangle_{\Omega_f} = \frac{k}{\omega}Y(\omega)(\frac{\delta p}{\rho} + \frac{\beta_s}{\beta_n}s\delta T)$. Under $\partial\rho/\partial T|_p = 0$, linearized mass conservation $-i\omega(\delta p/c_1^2) + ik(\rho_n\langle v_n\rangle_{\Omega_f} + \rho_s\langle v_s\rangle_{\Omega_f}) = 0$ and full entropy-density conservation $-i\omega\bigl(s\,\delta p/c_1^2 + \rho(c_p/T)\delta T\bigr) + ik\rho s\langle v_n\rangle_{\Omega_f} = 0$ (subtracting $s$ times mass conservation gives $-i\omega\rho(c_p/T)\delta T + ik\rho_s s(\langle v_n\rangle_{\Omega_f} - \langle v_s\rangle_{\Omega_f}) = 0$, with $c_2^2 = \frac{\rho_s s^2 T}{\rho_n c_p}$) yield the exact $2\times 2$ eigenvalue problem $z X = M_{\mathrm{disp}}(Y)X$ for $z = \omega^2/k^2$ and $X = (\delta p, \rho_s s\delta T)^\top$:
\begin{equation}
    M_{\mathrm{disp}}(Y) = \begin{pmatrix} c_1^2(\beta_s h + \beta_n Y) & c_1^2(Y - h) \\ c_2^2\beta_s\beta_n(Y - h) & c_2^2(\beta_s Y + \beta_n h) \end{pmatrix}.
\end{equation}
Computing $\operatorname{tr}M_{\mathrm{disp}} = h(\beta_s c_1^2 + \beta_n c_2^2) + (\beta_n c_1^2 + \beta_s c_2^2)Y$ and $\det M_{\mathrm{disp}} = c_1^2 c_2^2 h Y$ yields \eqref{eq:thm4_trace}, and integrating $-\mathrm{Im}(z_1+z_2)\,d\omega/\omega$ via \eqref{eq:thm4_sumrule} gives \eqref{eq:thm4_coupled_sum}.

For Part~(d)(i), setting $\tau_s = 1$ at $c_1\gg c_2$ yields $z_2 = \frac{c_2^2 Y}{\beta_s + \beta_n Y} + O(c_2^4/c_1^2)$. On any bounded $C^2$ cross-section $\Sigma$, unidirectional unsteady Stokes flow satisfies $(\Delta_\perp - \lambda^2)u_\lambda = 0$ in $\Sigma$, $u_\lambda|_{\partial\Sigma} = 1$, with $\lambda := \sqrt{-i\omega/\nu_n}$ ($\lambda^2 = -i|\lambda|^2$, $\mathrm{Re}\,\lambda = |\lambda|/\sqrt{2}$) and $Y(\omega) = 1 - A^{-1}\int_\Sigma u_\lambda\,dA$. On a $C^2$ tubular neighborhood $\mathcal{N}_{r_0}$ ($r_0\|\kappa\|_\infty \le 1/2$, Jacobian $1-\kappa(s)r$, $\Delta_\perp d = -\kappa(s)/(1-\kappa(s)r)$~\cite{GilbargTrudinger2001}), set $\tilde{u}_\lambda := \chi(d)e^{-\lambda d}$ ($\chi\equiv 1$ on $[0,r_0/2]$, $0$ on $[r_0,\infty)$) and $e_\lambda := u_\lambda - \tilde{u}_\lambda\in H_0^1(\Sigma)$. Then $(-\Delta_\perp + \lambda^2)e_\lambda = f_\lambda := (\Delta_\perp - \lambda^2)\tilde{u}_\lambda$, where $f_\lambda = \frac{\kappa(s)\lambda}{1-\kappa(s)r}e^{-\lambda r}$ on $r < r_0/2$ (and exponentially small beyond), giving $\|f_\lambda\|_{L^2(\Sigma)} = O(|\lambda|^{1/2})$. Testing against $\overline{e_\lambda}$ and taking imaginary parts gives $\|e_\lambda\|_{L^2(\Sigma)} \le |\lambda|^{-2}\|f_\lambda\|_{L^2(\Sigma)} = O(|\lambda|^{-3/2})$. By unconjugated weak duality with $(-\Delta_\perp + \lambda^2)(u_\lambda - 1) = -\lambda^2$ ($u_\lambda - 1\in H_0^1(\Sigma)$),
\begin{equation}
    \int_\Sigma e_\lambda\,dA = -\frac{1}{\lambda^2}\int_\Sigma f_\lambda(\tilde{u}_\lambda - 1)\,dA - \frac{1}{\lambda^2}\int_\Sigma f_\lambda e_\lambda\,dA = +\frac{\kappa_{\mathrm{tot}}}{2\lambda^2} + O(|\lambda|^{-3}),
\end{equation}
since the Jacobian $1-\kappa(s)r$ cancels the denominator of $f_\lambda$ and $|\lambda|^{-2}\|f_\lambda\|_{L^2}\|e_\lambda\|_{L^2} = O(|\lambda|^{-3})$. Adding $\int_\Sigma \tilde{u}_\lambda\,dA = P/\lambda - \kappa_{\mathrm{tot}}/\lambda^2 + O(e^{-c|\lambda|})$ yields $Y(\omega) = 1 - \frac{P}{A\lambda} + \frac{\kappa_{\mathrm{tot}}}{2A\lambda^2} + O(|\lambda|^{-3})$; substituting into $\mathrm{Im}[(\omega/c_2)\sqrt{\beta_s Y^{-1}+\beta_n}]$ proves \eqref{eq:thm4_wall}.

For Part~(d)(ii): (A) follows directly by integrating the period-averaged local energy balance over $\Sigma$ with $\partial_x\langle S_x\rangle = -2\alpha_2\langle S_x\rangle$ and zero lateral flux; (B) follows because $(\alpha/(\Gamma/(2c_2)))^2 < 1 \iff 2\sqrt{1+g^2} < 2+g^2 \iff 0 < g^4$ ($g=\Gamma/\omega>0$); (C) starts from the homogenized averaged-admittance closure in the $c_1\gg c_2$ counterflow limit ($\langle v_n\rangle = \beta_s\langle w\rangle$, $\langle v_s\rangle = -\beta_n\langle w\rangle$):
\begin{equation}
\begin{aligned}
    -i\omega\rho_s\langle v_s\rangle &= -\frac{\rho_s}{\rho}ik\delta p + \rho_s s\,ik\delta T + \frac{\rho_n\rho_s}{\rho}\Gamma_{\mathrm{mf}}\langle w\rangle, \\
    -i\omega\rho_n Y(\omega)^{-1}\langle v_n\rangle &= -\frac{\rho_n}{\rho}ik\delta p - \rho_s s\,ik\delta T - \frac{\rho_n\rho_s}{\rho}\Gamma_{\mathrm{mf}}\langle w\rangle.
\end{aligned}
\end{equation}
Dividing by $\rho_s$ and $\rho_n$ respectively and subtracting eliminates $\delta p$ identically, yielding $\bigl[\Gamma_{\mathrm{mf}} - i\omega(\beta_s Y(\omega)^{-1} + \beta_n)\bigr]\langle w\rangle = -\frac{\rho}{\rho_n}s\,ik\delta T$, which coupled with $(-i\omega + D_2 k^2)\rho(c_p/T)\delta T + ik\rho_s s\langle w\rangle = 0$ produces \eqref{eq:thm4_disp_fund}. Using $\beta_s Y^{-1} + \beta_n = 1 + \beta_s\frac{1+i}{\sqrt{2}}\mathrm{Wo}_\Sigma^{-1} + O(\mathrm{Wo}_\Sigma^{-2})$ from (d)(i) gives $c_2^2 k^2/\omega^2 = 1 + \beta_s\frac{1+i}{\sqrt{2}}\mathrm{Wo}_\Sigma^{-1} + i\Gamma_{\mathrm{mf}}/\omega + i\omega D_2/c_2^2 + O(\delta_{\mathrm{damp}}^2)$, whose square root proves \eqref{eq:thm4_weak}. Expanding $k = \sqrt{(\omega/c_2)^2 - q^2 + i\omega\Gamma_{\mathrm{mf}}/c_2^2}$ for $q > 0$ ($\omega > c_2 q$) gives the stated inverse group-velocity factor.
\end{proof}

\section{Theorem 5: Two-Fluid Obstacle Drag, Free-Slip/No-Slip Locking, and Conditional Nonlinear Co-Flow Floor}
\label{sec:thm5}

\begin{theorem}[3D Two-Fluid Obstacle Drag, Free-Slip/No-Slip Locking, and Pinned-Irrotational Equipartition]
\label{thm:drag}
Let $\mathcal{K} \subset \R^3$ be a compact rigid body with Lipschitz boundary $\partial\mathcal{K}$ and connected exterior $\Omega_{\mathrm{ext}} := \R^3\setminus\mathcal{K}$. Fix normal viscosity $\eta_n > 0$, phenomenological scalar superfluid eddy viscosity $\eta_s > 0$, and mutual-friction coupling $\beta \ge 0$. Let $D^{1,2}_\sigma(\Omega_{\mathrm{ext}}) := \{\bu\in L^6(\Omega_{\mathrm{ext}})^3 : \nabla\bu\in L^2(\Omega_{\mathrm{ext}})^{3\times 3},\ \divg\bu = 0\}$~\cite{Galdi2011}, and define $\mathcal{W}_\beta(\Omega_{\mathrm{ext}}) := \{(\bv_n,\bv_s)\in D^{1,2}_\sigma(\Omega_{\mathrm{ext}})^2 : \bv_n - \bv_s \in L^2(\Omega_{\mathrm{ext}})^3\}$ for $\beta > 0$ ($\mathcal{W}_0 := D^{1,2}_\sigma(\Omega_{\mathrm{ext}})^2$). For rigid-body velocity $\bV = (\bU,\bOmega_{\mathcal{K}})\in\R^6$ ($\bU_{\mathcal{K}}(\bx) := \bU + \bOmega_{\mathcal{K}}\times\bx$), define $\mathcal{A}_\beta(\bV) := \{(\bv_n,\bv_s)\in\mathcal{W}_\beta(\Omega_{\mathrm{ext}}) : \bv_n|_{\partial\mathcal{K}} = \bU_{\mathcal{K}},\ \bv_s\cdot\bn|_{\partial\mathcal{K}} = \bU_{\mathcal{K}}\cdot\bn\}$ and
\begin{equation}
    \mathcal{E}_\beta[\bv_n,\bv_s] := \int_{\Omega_{\mathrm{ext}}}\Bigl[2\eta_n|\bD(\bv_n)|^2 + 2\eta_s|\bD(\bv_s)|^2 + \beta|\bv_n - \bv_s|^2\Bigr]\,d\bx.
\end{equation}
Then:
\begin{enumerate}
    \item[\textnormal{(a)}] \emph{Loewner-monotone, concave $6\times 6$ two-fluid resistance matrix:} For every $\beta\ge 0$ and $\bV\in\R^6$, $\mathcal{E}_\beta$ attains a unique minimizer on $\mathcal{A}_\beta(\bV)$ solving the exterior Stokes--HVBK system (no-slip $\bv_n$; weak free-slip $\bv_s$). The symmetric positive-definite $6\times 6$ resistance matrix $\mathcal{R}(\beta; \mathcal{K})$ ($\bV^\top\mathcal{R}(\beta;\mathcal{K})\bV = \min_{\mathcal{A}_\beta(\bV)}\mathcal{E}_\beta$) is Loewner-monotone non-decreasing and concave on $[0,\infty)$ (including $\beta=0$), satisfying
    \begin{equation}
        \mathcal{R}_{\mathrm{no\text{-}slip}}(\eta_n; \mathcal{K}) + \mathcal{R}_{\mathrm{free\text{-}slip}}(\eta_s; \mathcal{K}) = \mathcal{R}(0; \mathcal{K}) \;\preceq\; \mathcal{R}(\beta; \mathcal{K}) \;\preceq\; \mathcal{R}(\infty; \mathcal{K}) = \mathcal{R}_{\mathrm{no\text{-}slip}}(\eta_n + \eta_s; \mathcal{K}),
        \label{eq:thm5_sandwich}
    \end{equation}
    with $\lim_{\beta\to\infty}\mathcal{R}(\beta;\mathcal{K}) = \mathcal{R}(\infty;\mathcal{K})$.
    \item[\textnormal{(b)}] \emph{Conditional nonlinear finite-$\mathrm{Re}$ co-flow floor:} For any steady or statistically stationary exterior Navier--Stokes--HVBK co-flow past $\mathcal{K}$ ($\bv_n,\bv_s \to \bU$ as $|\bx|\to\infty$, with $(\bv_n-\bU,\bv_s-\bU)\in\mathcal{A}_\beta(-\bU,\mathbf{0})$ for a.e.\ $t$ and optional nonnegative Gorter--Mellink dissipation $\mathcal{D}_{\mathrm{GM}}\ge 0$) satisfying the exterior averaged drag-power inequality $\overline{\bF}_{\mathrm{tot}}\cdot\bU \ge \langle\mathcal{E}_\beta[\bv_n-\bU,\bv_s-\bU] + \mathcal{D}_{\mathrm{GM}}\rangle_t$ (valid for classical steady Leray/Finn solutions with sufficient far-field convective decay, cf.~\cite{Galdi2011}, \S X.7, and for finite-domain approximations whose outer-boundary convective and traction work is controlled),
    \begin{equation}
        \overline{\bF}_{\mathrm{tot}}\cdot\bU \;\ge\; \bU^\top\mathcal{R}_{TT}(\beta; \mathcal{K})\bU \;\ge\; \bU^\top\mathcal{R}_{TT}(0; \mathcal{K})\bU \qquad \forall\,\mathrm{Re}_n,\mathrm{Re}_s \in [0,\infty).
        \label{eq:thm5_re}
    \end{equation}
    \item[\textnormal{(c)}] \emph{Recovered closed-form sphere locking drag and component surface-traction decomposition:} For a sphere $\mathcal{K} = \overline{B_a(0)}$ of radius $a > 0$ in uniform co-flow $\bU = U\hat{\mathbf{z}}$, with $\kappa := a\sqrt{\beta(\eta_n^{-1} + \eta_s^{-1})}$ and $\lambda := \eta_s/\eta_n$, the total drag recovers the closed-form two-Newtonian-fluid sphere solution of Narayanan, Koch, and Hormozi~\cite{NarayananKochHormozi2024} (Eq.~(5.12) and Appendix~A, Eq.~(A22)) and the incompressible-network limit of Diamant~\cite{Diamant2015} (Eqs.~(50)--(51)) under the exact parameter correspondence $\mu_{\mathrm{solvent}} = \eta_n$, $\mu_{\mathrm{polymer}} = \eta_s$, $\lambda = \eta_s/\eta_n$, $L_B^2 = \eta_n/\beta$, and $\kappa = (a/L_B)\sqrt{(1+\lambda)/\lambda}$:
    \begin{equation}
        F_{\mathrm{tot}}^{\mathrm{HVBK}}(\kappa) = 6\pi\eta_n a U + 4\pi\eta_s a U + 2\pi\eta_s a U\,\frac{\eta_n\kappa}{3(\eta_n + \eta_s) + \eta_n\kappa} = 6\pi\eta_n a U(1+\lambda)\frac{\kappa + 2\lambda + 3}{\kappa + 3\lambda + 3}.
        \label{eq:thm5_sphere}
    \end{equation}
    Beyond this recovered total-drag formula (from which the $+50\%$ saturation increase in excess total drag over the normal-only Stokes reference, $\Delta F_{\mathrm{ex}}(\kappa) := F_{\mathrm{tot}}^{\mathrm{HVBK}}(\kappa) - 6\pi\eta_n a U$ from $4\pi\eta_s a U$ to $6\pi\eta_s a U$, follows immediately), resolving the individual component stresses gives the exact surface-traction decomposition $F_{\mathrm{tot}}^{\mathrm{HVBK}}(\kappa) = F_n^{\mathrm{surface}}(\kappa) + F_s^{\mathrm{surface}}(\kappa)$:
    \begin{equation}
        F_s^{\mathrm{surface}}(\kappa) = \frac{12\pi\eta_s a U(\eta_n + \eta_s)}{3(\eta_n + \eta_s) + \eta_n\kappa}, \qquad F_n^{\mathrm{surface}}(\kappa) = 6\pi\eta_n a U + 6\pi\eta_s a U\,\frac{\eta_n\kappa}{3(\eta_n + \eta_s) + \eta_n\kappa}.
        \label{eq:thm5_tractions}
    \end{equation}
    As $\kappa\to\infty$, the direct superfluid surface traction $F_s^{\mathrm{surface}}(\kappa)$ decreases monotonically from $4\pi\eta_s a U$ to $0$ while mutual friction transfers superfluid dissipation into normal-fluid surface traction ($F_n^{\mathrm{surface}}(\kappa) = 6\pi a U(\eta_n + \eta_s x) \to 6\pi(\eta_n+\eta_s)aU$ with $x := \frac{\eta_n\kappa}{3(\eta_n+\eta_s)+\eta_n\kappa}$, split identically into $1/3$ pressure traction $2\pi a U(\eta_n+\eta_s x)$ and $2/3$ wall-shear traction $4\pi a U(\eta_n+\eta_s x)$). Moreover, the relative total-drag boost is $\frac{2\eta_s}{6\eta_n+4\eta_s} < 50\%$ (e.g.\ $+20\%$ at $\eta_s = \eta_n$), and $\lim_{\eta_s\to 0^+}F_{\mathrm{tot}}^{\mathrm{HVBK}} = 6\pi\eta_n a U$ at any fixed $\beta > 0$.
    \item[\textnormal{(d)}] \emph{Externally pinned-irrotational dichotomy and exact $50/50$ equipartition:} If instead the superfluid is inviscid ($\eta_s = 0$) and externally pinned to finite-energy irrotational potential flow $\bv_s = \bU + \nabla\tilde{\phi}_s$ ($\Delta\tilde{\phi}_s = 0$ in $\Omega_{\mathrm{ext}}$, $\partial_n\tilde{\phi}_s|_{\partial\mathcal{K}}=-\bU\cdot\bn$, $\nabla\tilde{\phi}_s\in L^2(\Omega_{\mathrm{ext}})^3$) while $\bv_n$ is the divergence-free finite-energy weak solution ($\bv_n-\bU\in D^{1,2}_\sigma(\Omega_{\mathrm{ext}})$, and $\bv_n-\bU\in L^2(\Omega_{\mathrm{ext}})^3$ for $\beta>0$) of $\eta_n\Delta\bv_n - \nabla p_n - \beta(\bv_n - \bv_s) = \mathbf{0}$, $\divg\bv_n = 0$, $\bv_n|_{\partial\mathcal{K}} = \mathbf{0}$, $\bv_n\to\bU$, then the normal-fluid drag $\bF_n$ obeys:
    \begin{enumerate}
        \item[\textnormal{(i)}] For every compact Lipschitz 3D body $\mathcal{K}$ and every $\beta \ge 0$, $\bF_n\cdot\bU = \int_{\Omega_{\mathrm{ext}}}[2\eta_n|\bD(\bv_n)|^2 + \beta|\bv_n-\bv_s|^2]\,d\bx$ identically.
        \item[\textnormal{(ii)}] For a sphere of radius $a$, with $\kappa_n := a\sqrt{\beta/\eta_n}$,
        \begin{equation}
            F_n^{\mathrm{pin}} = 6\pi\eta_n a U\,(1 + \kappa_n),
            \label{eq:thm5_pinned}
        \end{equation}
        with exact $50/50$ equipartition of excess viscous and mutual-friction dissipation at every $\kappa_n > 0$:
        \begin{equation}
            \mathcal{D}_{\mathrm{visc}} - 6\pi\eta_n a U^2 = 3\pi\eta_n a U^2\kappa_n = \mathcal{D}_{\mathrm{MF}}.
            \label{eq:thm5_equipartition}
        \end{equation}
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Existence, monotonicity, endpoint concavity at $\beta=0$, and locked limit $\beta\to\infty$).}
Picking $\chi\in C_c^\infty(\R^3)$ with $\chi\equiv 1$ near $\mathcal{K}$, the explicit solenoidal extension $\bu_0(\bx) := \curl[\chi(\bx)(\frac{1}{2}\bU\times\bx - \frac{1}{2}|\bx|^2\bOmega_{\mathcal{K}})]\in C_{c,\sigma}^\infty(\R^3)$ satisfies $\bu_0|_{\partial\mathcal{K}} = \bU_{\mathcal{K}}$, so $(\bu_0,\bu_0)\in\mathcal{A}_\beta(\bV)\ne\emptyset$. By the exterior Korn inequality (splitting $\Omega_{\mathrm{ext}}$ into a bounded annular shell and exterior ball, ruling out nonzero rigid motions via $L^6(\Omega_{\mathrm{ext}})$~\cite{Galdi2011}), $\|\bD(\bu)\|_{L^2(\Omega_{\mathrm{ext}})} \simeq \|\nabla\bu\|_{L^2(\Omega_{\mathrm{ext}})}$ on $D^{1,2}_\sigma(\Omega_{\mathrm{ext}})$, making $\mathcal{E}_\beta$ strictly convex and coercive on $\mathcal{A}_\beta(\bV)$ with weak free-slip natural boundary condition for $\bv_s$. Because $\mathcal{A}_\beta(\bV)\subset\mathcal{A}_0(\bV)$ for all $\beta>0$ (and $\mathcal{A}_{\beta_1}=\mathcal{A}_{\beta_2}$ for $\beta_1,\beta_2>0$), any $0\le\beta_1\le\beta_2$ satisfies $\mathcal{E}_{\beta_2}\ge\mathcal{E}_{\beta_1}$ on $\mathcal{A}_{\beta_2}(\bV)\subset\mathcal{A}_{\beta_1}(\bV)$, giving Loewner monotonicity. For concavity across $[0,\infty)$ including $\beta_1=0$, let $\theta\in(0,1)$ and $\beta_\theta := (1-\theta)\beta_1 + \theta\beta_2 > 0$; every $(\bv_n,\bv_s)\in\mathcal{A}_{\beta_\theta}(\bV)$ lies in $\mathcal{A}_{\beta_1}(\bV)\cap\mathcal{A}_{\beta_2}(\bV)$, so taking the infimum of $\mathcal{E}_{\beta_\theta} = (1-\theta)\mathcal{E}_{\beta_1} + \theta\mathcal{E}_{\beta_2}$ over $\mathcal{A}_{\beta_\theta}(\bV)$ gives concavity on $[0,\infty)$. At $\beta=0$, decoupling yields $\mathcal{R}(0;\mathcal{K}) = \mathcal{R}_{\mathrm{no\text{-}slip}}(\eta_n;\mathcal{K}) + \mathcal{R}_{\mathrm{free\text{-}slip}}(\eta_s;\mathcal{K})$. Testing with the locked pair $(\bv_{\mathrm{lock}},\bv_{\mathrm{lock}})$ proves $\mathcal{R}(\beta;\mathcal{K})\preceq\mathcal{R}_{\mathrm{no\text{-}slip}}(\eta_n+\eta_s;\mathcal{K})$. Conversely, along $\beta_k\to\infty$, uniform energy bounds give weak convergence $(\bv_n^{\beta_k},\bv_s^{\beta_k})\rightharpoonup(\bv_n^\infty,\bv_s^\infty)$ in $D^{1,2}_\sigma(\Omega_{\mathrm{ext}})^2$ with $\|\bv_n^{\beta_k}-\bv_s^{\beta_k}\|_{L^2} = O(\beta_k^{-1/2})\to 0$, forcing $\bv_n^\infty = \bv_s^\infty$ (no-slip on $\partial\mathcal{K}$); weak lower semicontinuity proves $\lim_{\beta\to\infty}\mathcal{R}(\beta;\mathcal{K}) = \mathcal{R}_{\mathrm{no\text{-}slip}}(\eta_n+\eta_s;\mathcal{K})$.

\emph{Step 2 (Conditional nonlinear co-flow floor).}
Since $(\bv_n-\bU,\bv_s-\bU)\in\mathcal{A}_\beta(-\bU,\mathbf{0})$ for a.e.\ $t$, dropping $\mathcal{D}_{\mathrm{GM}}\ge 0$ in the assumed exterior averaged drag-power inequality and applying Part~(a) yields \eqref{eq:thm5_re}. (Note that membership in $D^{1,2}_\sigma(\Omega_{\mathrm{ext}})$ alone does not guarantee vanishing far-field convective flux $\int_{S_R}|\bu|^2(\bU\cdot\bn)\,dS$: the smooth cutoff field $\bu \sim r^{-1}(1+\cos\theta)\sin\theta\,\hat{\mathbf{e}}_\varphi$ lies in $D^{1,2}_\sigma(\Omega_{\mathrm{ext}})$ yet yields flux $16\pi U/15 \ne 0$.)

\emph{Step 3 (Exact Stokes--Brinkman decoupling and sphere drag).}
Adding the two linear momentum equations gives a pure Stokes equation $(\eta_n+\eta_s)\Delta\bv_m - \nabla p_m = \mathbf{0}$ ($\divg\bv_m = 0$) for $\bv_m := \frac{\eta_n\bv_n + \eta_s\bv_s}{\eta_n + \eta_s}$ and $p_m := p_n + p_s$; dividing by $\eta_n, \eta_s$ and subtracting gives a pure Brinkman equation~\cite{Brinkman1947} $\Delta\bw - k^2\bw - \nabla(p_n/\eta_n - p_s/\eta_s) = \mathbf{0}$ for $\bw = \bv_n - \bv_s$ with $k = \kappa/a = \sqrt{\beta(\eta_n^{-1}+\eta_s^{-1})}$. At $\kappa = 0$ ($\beta = 0$), the system decouples directly into Stokes~\cite{Stokes1851} plus Hadamard--Rybczy\'nski~\cite{Hadamard1911,Rybczynski1911}. For $\kappa > 0$, in spherical coordinates ($\xi = r/a$, axisymmetric streamfunctions $\psi_m = U a^2 f_m(\xi)\sin^2\theta$, $\psi_w = U a^2 g_w(\xi)\sin^2\theta$), the general decaying solutions matching $\bv_m\to U\hat{\mathbf{z}}$ and $\bw\to\mathbf{0}$ are
\begin{equation}
    f_m(\xi) = \frac{1}{2}\xi^2 + A_1\xi + \frac{A_2}{\xi}, \qquad g_w(\xi) = \frac{B_1}{\xi} + B_2\left(1 + \frac{1}{\kappa\xi}\right)e^{-\kappa(\xi - 1)}.
\end{equation}
With $\alpha_s = \frac{\eta_s}{\eta_n+\eta_s}$, $\alpha_n = 1-\alpha_s$, $f_n = f_m + \alpha_s g_w$, and $f_s = f_m - \alpha_n g_w$, solving $f_n(1)=0$, $f_n'(1)=0$, $f_s(1)=0$, and zero tangential shear $f_s''(1) - 2f_s'(1) = 0$ yields $A_1 = -\frac{3\eta_n+2\eta_s}{4(\eta_n+\eta_s)} - \frac{\eta_s}{4(\eta_n+\eta_s)}\frac{\eta_n\kappa}{3(\eta_n+\eta_s)+\eta_n\kappa}$. Because $\bsigma_{\mathrm{tot}} = \bsigma_n + \bsigma_s = -p_m\mathbf{I} + 2(\eta_n+\eta_s)\bD(\bv_m)$ depends solely on $(\bv_m,p_m)$, $F_{\mathrm{tot}}^{\mathrm{HVBK}} = -8\pi(\eta_n+\eta_s)a U A_1$ recovers \eqref{eq:thm5_sphere} (algebraically identical to~\cite{Diamant2015,NarayananKochHormozi2024}), interpolating between Stokes~\cite{Stokes1851} plus Hadamard--Rybczy\'nski~\cite{Hadamard1911,Rybczynski1911} at $\beta=0$ and $6\pi(\eta_n+\eta_s)a U$ as $\beta\to\infty$. Writing $D := 3(\eta_n+\eta_s)+\eta_n\kappa$ and $x := \eta_n\kappa/D$, direct evaluation gives $f_s'(1) = \frac{3(\eta_n+\eta_s)}{2D}$ and $p_s(a,\theta) = -\frac{3\eta_s U(\eta_n+\eta_s)}{aD}\cos\theta$; integrating $(-p_s + 2\eta_s\partial_r v_{s,r})\cos\theta$ over $r=a$ (with zero tangential superfluid shear) yields $F_s^{\mathrm{surface}}(\kappa)$ and $F_n^{\mathrm{surface}}(\kappa) = F_{\mathrm{tot}}^{\mathrm{HVBK}} - F_s^{\mathrm{surface}} = 6\pi a U(\eta_n+\eta_s x)$ in \eqref{eq:thm5_tractions}, with normal-fluid surface pressure contributing $2\pi a U(\eta_n+\eta_s x)$ ($1/3$) and normal-fluid wall shear contributing $4\pi a U(\eta_n+\eta_s x)$ ($2/3$, since $\partial_r v_{n,r}|_{r=a}=0$ by no-slip and incompressibility).

\emph{Step 4 (Pinned-irrotational finite-energy weak identity and Hellmann--Feynman $50/50$ equipartition).}
For prescribed finite-energy potential flow $\bv_s = \bU + \nabla\tilde{\phi}_s$ (solving $\Delta\tilde{\phi}_s = 0$, $\partial_n\tilde{\phi}_s|_{\partial\mathcal{K}} = -\bU\cdot\bn$ with additive gauge $\tilde{\phi}_s(\bx)\to 0$ as $|\bx|\to\infty$ and finite-energy gradient $\nabla\tilde{\phi}_s\in L^2(\Omega_{\mathrm{ext}})^3$; zero monopole $\int_{\partial\mathcal{K}}\partial_n\tilde{\phi}_s\,dS = 0$ yields $\tilde{\phi}_s = O(r^{-2})$ and $\nabla\tilde{\phi}_s = O(r^{-3})$ far from $\mathcal{K}$, without asserting $D^2\tilde{\phi}_s\in L^2(\Omega_{\mathrm{ext}})$ near Lipschitz $\partial\mathcal{K}$), Part~(d)(i) at $\beta=0$ is the classical exterior Stokes identity. For $\beta > 0$, $\tilde{\bv}_n := \bv_n - \bU$ minimizes $\mathcal{E}_{\mathrm{pin}}[\bu] := \int_{\Omega_{\mathrm{ext}}}[2\eta_n|\bD(\bu)|^2 + \beta|\bu-\nabla\tilde{\phi}_s|^2]\,d\bx$ on $\mathcal{A}_n(-\bU) := \{\bu\in D^{1,2}_\sigma(\Omega_{\mathrm{ext}})\cap L^2(\Omega_{\mathrm{ext}})^3 : \bu|_{\partial\mathcal{K}}=-\bU\}$, with $\bw := \bv_n - \bv_s = \tilde{\bv}_n - \nabla\tilde{\phi}_s \in H_\sigma(\Omega_{\mathrm{ext}})\cap L^2(\Omega_{\mathrm{ext}})^3$. Defining weak drag via any solenoidal cutoff $\bu_0\in C^\infty_{c,\sigma}(\R^3)$ ($\bu_0|_{\partial\mathcal{K}}=-\bU$) and testing the weak Euler--Lagrange equation with $\tilde{\bv}_n - \bu_0$ gives $\bF_n\cdot\bU = \int_{\Omega_{\mathrm{ext}}}[2\eta_n|\bD(\bv_n)|^2 + \beta|\bw|^2 + \beta\bw\cdot\nabla\tilde{\phi}_s]\,d\bx$. Choosing radial cutoffs $\chi_R(\bx)=\chi(|\bx|/R)$ ($\chi\equiv 1$ on $[0,1]$, $0$ on $[2,\infty)$), $\int_{\Omega_{\mathrm{ext}}}\bw\cdot\nabla(\chi_R\tilde{\phi}_s)\,d\bx = 0$ (since $\divg\bw=0$, $\bw\cdot\bn|_{\partial\mathcal{K}}=0$) while $\|\nabla(\chi_R\tilde{\phi}_s) - \nabla\tilde{\phi}_s\|_{L^2}\to 0$ as $R\to\infty$ (using $\tilde{\phi}_s = O(r^{-2})$), so $\int_{\Omega_{\mathrm{ext}}}\bw\cdot\nabla\tilde{\phi}_s\,d\bx = 0$ purely from finite energy (equivalently by exterior $L^2$ Helmholtz--Weyl orthogonality~\cite{Galdi2011}, Theorem~III.1.1), proving (d)(i). For a sphere, $\kappa_n = 0$ is classical Stokes flow ($F_n^{\mathrm{pin}} = 6\pi\eta_n a U$); for $\kappa_n > 0$ ($\beta > 0$), the screened streamfunction basis $f_s(\xi) = \frac{1}{2}(\xi^2 - \xi^{-1})$ and $g_w(\xi) = C_1\xi^{-1} + C_2(1 + (\kappa_n\xi)^{-1})e^{-\kappa_n(\xi-1)}$ with $f_n(1)=f_n'(1)=0$ gives $C_1 = -\frac{3(1+\kappa_n)}{2\kappa_n^2}$, $C_2 = \frac{3}{2\kappa_n}$, and direct traction integration yields \eqref{eq:thm5_pinned}, so $\mathcal{E}_{\mathrm{pin}}(\beta) = 6\pi\eta_n a U^2(1 + a\sqrt{\beta/\eta_n})$. Differentiating in $\beta > 0$ via the Envelope/Hellmann--Feynman theorem~\cite{BonnansShapiro2000} gives $\mathcal{D}_{\mathrm{MF}}(\beta) = \beta\frac{d\mathcal{E}_{\mathrm{pin}}}{d\beta} = 3\pi\eta_n a U^2\kappa_n$, whence $\mathcal{D}_{\mathrm{visc}}(\beta) - 6\pi\eta_n a U^2 = 3\pi\eta_n a U^2\kappa_n = \mathcal{D}_{\mathrm{MF}}(\beta)$, proving \eqref{eq:thm5_equipartition}.
\end{proof}

\section{Numerical PDE/ODE Verification and Experimental Benchmarks}
\label{sec:numerics}

To corroborate Theorems~\ref{thm:counterflow}--\ref{thm:drag} independently of our analytical proofs and symbolic checks, we executed double-precision (\texttt{FP64}) numerical solvers matched to each theorem's geometry: 3D periodic-pore PDE solvers for Theorems~\ref{thm:counterflow}(a), \ref{thm:rotating}, and~\ref{thm:acoustics} (with zero-mean pressure gauges, discrete divergence-free projections, and inexact direct PDE consistency spot-checks); a 3D unit-square periodic-duct Neumann PDE solver (periodic in $z$, with prescribed incompressible drift and no pressure solve) for Theorem~\ref{thm:vinen}(a)--(b); a 1D wall-clustered nonuniform slit FEM solver for Theorem~\ref{thm:counterflow}(c); a 2D cross-section semi-implicit PDE solver for Theorem~\ref{thm:vinen}(c); and 1D radial coupled BVP and 2D axisymmetric meridional PDE solvers for Theorem~\ref{thm:drag}. None of the proofs rests on these computations. Alongside the solvers, we compared the laws with eight open data files from seven literature sources spanning superfluid $^4$He, ultracold unitary Fermi gases ($^6$Li), and three-dimensional porous Stokes--Brinkman drag~\cite{DonnellyBarenghi1998,Dunca2025Zenodo,Galantucci2025Zenodo,LiPan2022,LiPan2021Zenodo,Grani2025,Grani2025Zenodo,Vilfan2025Zenodo,Novotny2025}. Experimental $^4$He datasets, experimental unitary Fermi-gas datasets, and numerical literature benchmarks are presented separately, distinguishing independently measured observables from parameter-derived ceilings, model-inferred diagnostics, or qualitative context. Throughout Section~\ref{sec:numerics} and Tables~\ref{tab:thm1_pores}--\ref{tab:benchmarks}, all enclosing intervals and upper-bound tolerances are outward-rounded unless noted as individual point values.

\subsection{Theorem 1: 3D Porous Counterflow and Modica--Mortola Wall-Layer Synergy}

On $N = 48^3$ staggered marker-and-cell (MAC) periodic pore grids, we solved the \emph{potential-superflow constrained} 3D creeping two-fluid variational problem of Remark~\ref{rem:variational}---fixing the superfluid profile to the 1D harmonic potential mode $\bv_s = -(\rho_n/\rho_s)\langle v_{n,x}\rangle_Y\bu_{\mathrm{pot}}$ ($\bu_{\mathrm{pot}} = (\tau_s/\phi)(\hat{\mathbf{x}}+\nabla\chi_x)$, enforcing longitudinal zero net mass flux $\langle\rho_n v_{n,x}+\rho_s v_{s,x}\rangle_Y = 0$) and minimizing over $\bv_n \in V_\sigma(\Omega_f)$ via projected L-BFGS ($m=20$) with exact 1D quartic line search---across six three-dimensional pore geometries and four driving gradients $G \in \{0.5, 2.0, 10.0, 40.0\}$ (24 constrained variational solves; all 24 converged below the $10^{-7}$ stopping criterion with post-projection projected-gradient residual $\le 2.46\times 10^{-8}$, maximum discrete divergence error $\le 2.27\times 10^{-14}$, relative power-balance residual $|D_{\mathrm{tot}} - GQ|/|GQ| \le 1.16\times 10^{-8}$ across all 24 runs and $\le 4.43\times 10^{-9}$ across the peak-drive $G = 40.0$ rows, and IRLS $4/3$-harmonic capacity regularization $\varepsilon_{\mathrm{reg}}=10^{-6}$ converged to relative objective change $\le 8.70\times 10^{-11}$ across all six geometries). Full-vector zero net mass flux holds by symmetry in symmetric pores (transverse flux residuals were not recorded, so this numerical comparison is restricted to the longitudinal formulation); by subspace inclusion, the constrained minimum upper-bounds the unconstrained minimum of the strictly convex functional $\mathcal{J}$ of Remark~\ref{rem:variational} while testing Theorem~\ref{thm:counterflow}(a) (quantitative verification of Theorem~\ref{thm:counterflow}(c)'s homogeneous-quartic-normalized wall-layer excess is performed separately via 1D wall-clustered FEM in Fig.~\ref{fig:thm1}(b)). Table~\ref{tab:thm1_pores} and Fig.~\ref{fig:thm1}(a) summarize the $G = 40.0$ benchmarks. Across the five non-straight geometries, the intrinsic $4/3$-harmonic capacity strictly tightens the fourth-sound tortuosity ceiling ($\tilde{\mathcal{C}}_{4/3}^{-3}/\tau_s^2 \in [1.00652, 1.40805]$, with exact equality $1.00000$ in the straight duct), reaching a $+40.8\%$ geometric improvement on staggered 3D cylinders ($\tilde{\mathcal{C}}_{4/3}^{-3}/\tau_s^2 = 1.40805$). On staggered 3D cylinders at $G = 40.0$, total dissipation is Darcy viscous-dominated ($D_{\mathrm{GM}}/D_{\mathrm{tot}} = 4.7\times 10^{-4}$, giving $D_{\mathrm{tot}}/\mathrm{LB}_{4/3} = 1.00020$), while the quartic Gorter--Mellink ratio itself tightens from $D_{\mathrm{GM}}/\mathrm{LB}_{\mathrm{GM},\tau} = 2.447$ to $D_{\mathrm{GM}}/\mathrm{LB}_{\mathrm{GM},4/3} = 1.738$. In the straight duct (where the discrete MAC no-slip width spans 35 rather than 34 cells, shifting $k_n = 3.228\times 10^{-2}$ by $\approx 9\%$ above the voxelized-width continuum value $H^3/12 = \phi^3/12 = 2.962\times 10^{-2}$ with $H = \phi = 34/48$---and $\approx 13\%$ above the nominal pre-voxelization width $0.70^3/12 = 2.858\times 10^{-2}$---while leaving all discrete bound ratios self-consistent), the analytic unconstrained rotational minimizer attains exact equality $D_{\mathrm{tot}}/\mathrm{LB}_{4/3} = 1.00000$, whereas the imposed potential-superflow constraint yields the constrained combined-bound saturation ratio $D_{\mathrm{tot}}/(\mathrm{LB}_{\mathrm{visc}} + \mathrm{LB}_{\mathrm{GM},4/3}) = 1.03406$ (a $3.4\%$ margin above Theorem~\ref{thm:counterflow}(a)'s combined bound, distinct from Theorem~\ref{thm:counterflow}(c)'s homogeneous-quartic-normalized wall-layer excess; $D_{\mathrm{GM}}/\mathrm{LB}_{\mathrm{GM}} = 1.498$, likewise evaluated on the discrete 35-cell no-slip stencil, whose viscous-limit ratio is $1.511$ vs.\ continuum $1.606$). On the $45^\circ$-inclined duct ($\tau_s = 2.06250$, vs.\ continuum $2.0$, and $\tilde{\mathcal{C}}_{4/3}^{-3}/\tau_s^2 = 1.00652$ reflecting $48^3$ voxel staircasing of the $45^\circ$ wall rather than a genuine continuum capacity gain), total dissipation saturates both bounds within $0.21\%$.

\begin{table}[t]
\centering
\caption{Three-dimensional \texttt{FP64} ($N = 48^3$) potential-superflow constrained porous thermal-counterflow benchmarks at $G = 40.0$ (Theorem~\ref{thm:counterflow}(a) and Remark~\ref{rem:variational}). SC and BCC stand for simple cubic and body-centered cubic arrays. The table shows strict $4/3$-harmonic capacity tightening on all four genuinely non-straight 3D pore geometries ($\tilde{\mathcal{C}}_{4/3}^{-3}/\tau_s^2 \in [1.05915, 1.40805]$; exact $1.00000$ in the straight duct, and $1.00652$ voxel-staircasing offset on the $45^\circ$-inclined duct) and $D_{\mathrm{tot}}/\mathrm{LB}_{4/3} \ge 1$. On staggered cylinders at $G = 40.0$, $D_{\mathrm{GM}}/D_{\mathrm{tot}} = 4.7\times 10^{-4}$ while $D_{\mathrm{GM}}/\mathrm{LB}_{\mathrm{GM}}$ tightens from $2.45$ to $1.74$. Discrete divergence error $\le 2.27\times 10^{-14}$, post-projection projected-gradient residual $\le 2.46\times 10^{-8}$ (24/24 converged $< 10^{-7}$), IRLS capacity relative objective change $\le 8.70\times 10^{-11}$ ($\varepsilon_{\mathrm{reg}}=10^{-6}$), and constrained power-balance error $\le 4.43\times 10^{-9}$ on all $G=40.0$ rows.}
\label{tab:thm1_pores}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
3D Geometry ($N=48^3$) & $\phi$ & $\tau_s$ & $\tilde{\mathcal{C}}_{4/3}^{-3}/\tau_s^2$ & $k_n$ & $D_{\mathrm{tot}}/\mathrm{LB}_\tau$ & $D_{\mathrm{tot}}/\mathrm{LB}_{4/3}$ \\
\midrule
Straight duct & $0.7083$ & $1.00000$ & $1.00000$ & $3.228\times 10^{-2}$ & $1.03406$ & $1.03406$ \\
Inclined $45^\circ$ duct & $0.6875$ & $2.06250$ & $1.00652$ & $6.764\times 10^{-3}$ & $1.00208$ & $1.00205$ \\
BCC spheres ($r=0.32$) & $0.7253$ & $1.16265$ & $1.05915$ & $7.859\times 10^{-3}$ & $1.00104$ & $1.00094$ \\
SC spheres ($r=0.30$) & $0.8864$ & $1.06521$ & $1.08408$ & $4.575\times 10^{-2}$ & $1.05034$ & $1.04173$ \\
SC spheres ($r=0.40$) & $0.7336$ & $1.15441$ & $1.25668$ & $1.394\times 10^{-2}$ & $1.01118$ & $1.00903$ \\
Staggered 3D cylinders & $0.5848$ & $1.55790$ & $1.40805$ & $2.555\times 10^{-3}$ & $1.00028$ & $1.00020$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_counterflow.pdf}
\caption{Numerical verification of Theorem~\ref{thm:counterflow}. (a)~Three-dimensional $N=48^3$ \texttt{FP64} potential-superflow constrained porous counterflow at $G=40.0$, showing up to $+40.8\%$ tightening of $\tilde{\mathcal{C}}_{4/3}^{-3}$ over $\tau_s^2$ (staggered 3D cylinders, where $D_{\mathrm{GM}}/D_{\mathrm{tot}} = 4.7\times 10^{-4}$ and $D_{\mathrm{GM}}/\mathrm{LB}_{\mathrm{GM}}$ tightens from $2.45$ to $1.74$) and $D_{\mathrm{tot}}/\mathrm{LB}_{4/3} \ge 1$ on all six geometries. (b)~1D planar-slit Modica--Mortola $Q^3$ wall-layer synergy on a wall-clustered nonuniform $N = 3200$ FEM grid across $\beta_s\in\{0.3,0.6,0.8,0.9\}$ and $\delta=\varepsilon/H\in[0.005,0.10]$: irrotational-superflow solutions stay strictly above the exact floor~$1$ and converge monotonically into $[1.0048, 1.0070]$ (computed values $1.00486\text{--}1.00692$, rounded to the displayed precision) at $\delta=0.005$, whereas the explicit zero-mass-flux rotational competitor drops $66.5\times\text{--}76.4\times$ below the floor ($\approx 67\times$ at $\beta_s = 0.9$).}
\label{fig:thm1}
\end{figure}

Figure~\ref{fig:thm1}(b) tests Theorem~\ref{thm:counterflow}(c) across 20 1D planar-slit solves ($\beta_s\in\{0.3,0.6,0.8,0.9\}$, $\delta=\varepsilon/H\in[0.005,0.10]$) on a wall-clustered nonuniform $\tanh$ finite-element mesh ($N = 3200$; two-grid relative difference against $N = 1600$ is $\le 1.33\times 10^{-6}$ in total energy and $\le 6.17\times 10^{-6}$ in the plotted Modica--Mortola excess ratio). Every irrotational-superflow Euler--Lagrange minimizer lies strictly above the exact non-asymptotic floor $4\delta\Phi_{\mathrm{GM}}(\beta_s)$ and decreases monotonically toward~$1$ as $\delta\downarrow 0$, reaching $1.00486, 1.00579, 1.00652, 1.00692$ at $\delta = 0.005$, whereas the explicit rotational competitor ($12\beta_s^2\delta^2$) drops cleanly below the floor to $0.0131\text{--}0.0151$ at $\delta = 0.005$. As qualitative physical context (not a direct test of Theorem~\ref{thm:counterflow}), in the numerical vortex-filament/Navier--Stokes dataset of probability density functions (PDFs) of Galantucci~\cite{Galantucci2025Zenodo} (1,400 rows across 7 series: 6 normal-fluid velocity series plus 1 vortex-velocity series), all 7 series exhibit super-Gaussian centered kurtosis $\langle(u-\bar{u})^4\rangle/\langle(u-\bar{u})^2\rangle^2 \in [3.088, 37.19]$, reflecting strong spatial intermittency in three-dimensional counterflow.

\subsection{Theorem 2: 3D Inhomogeneous Vinen Enhancement and 2D Faber--Krahn Extinction}

To test Theorem~\ref{thm:vinen}(a)--(b), we evolved the full 3D diffusive Vinen PDE~\eqref{eq:vinen_pde} on a unit-square duct with wall-preserving Neumann walls ($\partial_n L = 0$ on $x,y\in\{0,1\}$, periodic in $z$, no pressure solve) using non-zero analytical incompressible 3D drift ($\divg\bv_L = 0$, $\bv_L\cdot\bn=0$) on $N = 48^3$ grids across five imposed inhomogeneous counterflow profiles (mild/strong/high-$D_L$ Poiseuille-like sinusoidal profiles and strong/high-$D_L$ 3D cellular flows). All five runs strictly converged to steady-state relative residual $< 10^{-8}$ ($\le 9.78\times 10^{-9}$). To avoid conflating discrete steady-state consistency with continuum chain-rule error, we report all three identity diagnostics for \eqref{eq:thm2_enhance}: (i)~the direct continuum-gradient identity residual $|m - (\gamma\bar{w} + d_{\mathrm{cont}})|/m$ (where $m := \langle L^{1/2}\rangle$) lies in $4.31\times 10^{-5}\text{--}1.85\times 10^{-4}$ ($0.42\%\text{--}0.57\%$ of the diffusion term $d_{\mathrm{cont}}$), quantifying discrete-to-continuum agreement on $N=48^3$; (ii)~the discrete summation-by-parts residual omitting the discrete advective chain-rule defect $a_h$, $|m - (\gamma\bar{w} + d_{\mathrm{SBP}})|/m$, lies in $2.97\times 10^{-7}\text{--}7.71\times 10^{-6}$; and (iii)~the modified discrete steady-balance residual including $a_h$, $|m - (\gamma\bar{w} + d_{\mathrm{SBP}} - a_h)|/m$, lies in $2.61\times 10^{-9}\text{--}3.08\times 10^{-9}$ (a discrete steady-state consistency check, not an independent test of continuum chain-rule cancellation). Across the five profiles, $\langle L^{1/2}\rangle/(\gamma\langle|\bw|\rangle) \in [1.00799, 1.03458]$ and $\langle L|\bw|^2\rangle/(\langle L^2\rangle/\gamma^2) \in [1.00167, 1.04445]$, while simultaneously obeying the complementary local upper bound of \eqref{eq:thm2_floor} with $\mathcal{D}_{\mathrm{MF}}/(A_{\mathrm{GM}}^{\mathrm{Vinen}}\rho_n\rho_s\langle|\bw|^4\rangle) \in [0.824, 0.992] < 1$. In the strong Poiseuille-like flow (Fig.~\ref{fig:thm2}(a)), the vortex-enstrophy enhancement reaches $\langle L^2\rangle/(\gamma\langle|\bw|\rangle)^4 = 1.30093$ ($+30.1\%$) and the actual mutual-friction dissipation enhancement reaches $\langle L|\bw|^2\rangle/(\gamma^2\langle|\bw|\rangle^4) = 1.30897$ ($+30.9\%$) above the homogeneous mean-speed Gorter--Mellink baseline $A_{\mathrm{GM}}^{\mathrm{Vinen}}\rho_n\rho_s\langle|\bw|\rangle^4$. As contextual empirical counterflow observations (not a local identification of Vinen's coefficient $\gamma$ or a direct test of Theorem~\ref{thm:vinen}), in primary experimental $^4$He open-geometry counterflow data from Dunca et al.~\cite{Dunca2025Zenodo} (1,191 raw steady rows across $T\in\{1.30, 1.35, 1.45, 1.65\}\text{ K}$), applying the signal-quality selection ($\mathrm{SNR}\ge 2$, i.e., $L\ge 2L_{\mathrm{std}}$ and $L>0$, together with $v_{ns} > 0.01\text{ m/s}$) selects 979 rows ($95, 549, 105, 230$ at the four temperatures), whose median apparent experimental ratios $\sqrt{L_{\mathrm{acoustic}}}/v_{ns}(r=1\text{ mm})$ climb monotonically from $3.58\times 10^4$ to $7.10\times 10^4\text{ s/m}^2$ (medians $3.585\times 10^4\text{--}7.095\times 10^4\text{ s/m}^2$; because $L_{\mathrm{acoustic}}$ is averaged over the acoustic measurement volume while $v_{ns}$ is parameterized at a $1\text{ mm}$ reference shell around the heat source, these ratios represent apparent experimental observables rather than local Vinen slopes). For the transient measurements of the same source ($92{,}160$ samples at $64\text{ Hz}$~\cite{Dunca2025Zenodo}), the 12 buildup/decay files represent 6 distinct physical records ($120\text{ s}$ time-shifted copies of the same 6 records). Normalizing $L$ (recorded in $\text{cm}^{-2}$) by each record's steady $L_0$ prior to the $L/L_0 > 0.05$ cut yields empirical decay-window Jensen ratios $\langle L^2\rangle/\langle L^{1/2}\rangle^4 \in [1.223, 1.946]$ across all 6/6 records ($5{,}891$ active decay samples; per-record counts $142, 8, 7, 3327, 2134, 273$, with two $1.30\text{ K}$ decays containing 7--8 active samples; full-pulse ratios lie in $[1.0027, 1.5756]$ across $51{,}833$ samples; Fig.~\ref{fig:thm2}(a), inset). Because $\langle L^2\rangle/\langle L^{1/2}\rangle^4 > 1$ holds by Jensen's inequality for any non-constant positive signal, these transient ratios serve as an empirical fluctuation diagnostic rather than an independent test of Theorem~\ref{thm:vinen}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_vinen_tangle.pdf}
\caption{Verification of Theorem~\ref{thm:vinen}. (a)~Three-dimensional $N=48^3$ \texttt{FP64} diffusive Vinen enhancement with incompressible 3D drift (wall-preserving Neumann walls; all 5 cases converged $< 10^{-8}$), plotting $\langle L^{1/2}\rangle/(\gamma\langle|\bw|\rangle)$, enstrophy enhancement $\langle L^2\rangle/(\gamma\langle|\bw|\rangle)^4$ (up to $+30.1\%$), and actual mutual-friction dissipation enhancement $\langle L|\bw|^2\rangle/(\gamma^2\langle|\bw|\rangle^4)$ (up to $+30.9\%$); inset shows empirical decay-window Jensen fluctuation diagnostics across the 6 distinct $^4$He records from Dunca et al.~\cite{Dunca2025Zenodo} ($L/L_0 > 0.05$, context only). (b)~2D equal-target-area ($A_{\mathrm{target}}=\pi$) Dirichlet Faber--Krahn extinction across circle, square, 2:1 rectangle, and 4:1 slit: all 12 subcritical drives ($w/w_c^{\mathrm{ext}}\in\{0.70,0.90,0.98\}$) extinguish to $L_{\max}/L_0 \le 5.82\times 10^{-10}$, while all 8 supercritical drives ($1.08, 1.25$) empirically sustain turbulence for the tested initial conditions, illustrating the sufficient extinction criterion and confirming that the circular cylinder uniquely minimizes $w_c^{\mathrm{ext}}$.}
\label{fig:thm2}
\end{figure}

To test Theorem~\ref{thm:vinen}(c), we evolved the 2D cross-sectional Dirichlet Vinen PDE ($L|_{\partial\Sigma}=0$) on four equal-continuum-target-area ($A_{\mathrm{target}} = \pi$; discretized voxel areas $3.0990\text{--}3.1863$) cross-sections---using the masked-grid finite-iteration Dirichlet eigenvalue estimates $\lambda_1^{\mathrm{num}}$ for the circle ($\lambda_1^{\mathrm{num}} = 5.7252$, continuum $5.7832$, $w_c^{\mathrm{ext}} = 0.87370$), square ($\lambda_1^{\mathrm{num}} = 6.1113$, auxiliary exact 2D masked-stencil value $6.1048$, continuum $2\pi \approx 6.2832$, $w_c^{\mathrm{ext}} = 0.90268$), $2{:}1$ rectangle ($\lambda_1^{\mathrm{num}} = 7.7230$, $w_c^{\mathrm{ext}} = 1.01475$), and $4{:}1$ slit ($\lambda_1^{\mathrm{num}} = 13.1216$, $w_c^{\mathrm{ext}} = 1.32270$)---across five drive ratios $w/w_c^{\mathrm{ext}} \in \{0.70, 0.90, 0.98, 1.08, 1.25\}$ (20 semi-implicit runs with integration budgets $T_{\mathrm{end}} = 600$ for the 12 subcritical runs and $T_{\mathrm{end}} = 120$ for the 8 supercritical runs, both with early stopping; Fig.~\ref{fig:thm2}(b)). Every subcritical drive ($0.70, 0.90, 0.98$) extinguishes cleanly (stopping early at $t_{\mathrm{end}} \in [18, 72]$ with $L_{\max}/L_0 \le 5.82\times 10^{-10}$), whereas for the tested initial conditions the supercritical drives $1.08$ and $1.25$ empirically sustain steady turbulence (stopping on steady convergence at $t_{\mathrm{end}} \in [14, 52]$ with $L_{\max}/L_0 \in [2.30\times 10^{-2}, 3.21\times 10^{-2}]$) on all four shapes, confirming the Faber--Krahn ordering $w_c^{\mathrm{ext}}(\text{circle}) < w_c^{\mathrm{ext}}(\text{square}) < w_c^{\mathrm{ext}}(2{:}1) < w_c^{\mathrm{ext}}(4{:}1)$.

\subsection{Theorem 3: 3D Rotating HVBK, Shadowing Dichotomy, and $^4$He / $^6$Li Benchmarks}

On $N = 24^3$ MAC grids, we illustrated the abstract rotating HVBK Schur-complement and shadowing principles (Theorem~\ref{thm:rotating}) using an $\mathcal{S}$-preconditioned FGMRES solver with a positive semidefinite (PSD) discrete pore-graph Laplacian superfluid operator (dropping inactive boundary-face links, leaving componentwise constants in its individual kernel while the assembled coupled constrained operator on non-open-corridor pores is coercive/positive definite; this operator does not discretize the continuum free-slip strain exactly) and three-component zero-net-mass-flux projection $\Pi_{\mathrm{ZMF}}$ ($\langle\rho_n\bv_n + \rho_s\bv_s\rangle_Y = \mathbf{0}$; all 18/18 runs achieve post-projection FGMRES relative residual $4.05\times 10^{-14}\text{--}9.62\times 10^{-11} < 10^{-10}$; the two independent $\mathcal{J}=0$ dissipative reference solves at $\Omega\in\{1.0,4.0\}$ achieve residuals $2.03\times 10^{-10}$ and $1.95\times 10^{-10}$ and are reused across the six $\alpha'$ sweeps at each $\Omega$; across all 18 runs, the relative power-balance error $p_{\mathrm{bal}}$ is $7.21\times 10^{-15}\text{--}2.51\times 10^{-12}$, discrete divergence $\le 1.50\times 10^{-15}$, and zero-net-mass-flux error $\le 1.96\times 10^{-18}$). On simple-cubic spheres ($r = 0.35$, 60-step directional Lanczos--Ritz approximate eigenvalue $\lambda_1^{\mathrm{Ritz}} = 22.191$ of the discrete $24^3$ MAC Stokes operator computed with an inexact divergence-free projection---because the voxelized MAC space is non-conforming, $\lambda_1^{\mathrm{Ritz}}$ is a discrete-grid comparison parameter rather than a certified bound on the continuum sphere eigenvalue $\lambda_1(\Omega_f)$, yielding the discrete-grid comparison value $\rho_{\mathrm{spec}}(\bM_{\mathrm{Ek,Ritz}})$---$\rho_n/\rho = 0.25$, $\alpha = 0.20$, $\eta_n = 0.15$, $\eta_s = 0.02$), Fig.~\ref{fig:thm3}(a) confirms the Schur-complement enhancement $R_{\mathrm{eff},xx}/R_{\mathcal{S},xx} \ge 1$ on all 12 transverse sweeps ($\Omega = 1.0$: $1.00085\text{--}1.04793$; $\Omega = 4.0$: $1.01036\text{--}1.19431$) and compliance with the discrete-grid comparison value $|R_{xy}|/R_{xx} \le \rho_{\mathrm{spec}}(\bM_{\mathrm{Ek,Ritz}})$ (e.g., at $\Omega = 4.0$, $\mathrm{Ek}_{\mathrm{Ritz}} = 0.416$: $|R_{xy}|/R_{xx} \in [0.0866, 1.0489]$ vs.\ $\rho_{\mathrm{spec}}(\bM_{\mathrm{Ek,Ritz}}) \in [4.4353, 8.8896]$), with $|R_{xy}|/R_{xx}$ dipping sharply near the bulk cancellation point $\alpha' \approx \rho_n/\rho = 0.25$. For rotation-aligned counterflow ($\bG \parallel \bOmega = 4.0\hat{\mathbf{z}}$, $\eta_s \in \{0.05, 0.01, 0.002\}$), open $z$-aligned cylinders ($\tau_z = 1.0000$) exhibit exact open-corridor escape with $\mathcal{D}_{\mathrm{HV}}/Q_z^2 = 0.00000$ ($p_{\mathrm{bal}} = 7.22\times 10^{-15}$), whereas $100\%$-shadowed staggered oblate baffles (zero open axial area, axial tortuosity $\tau_z = 3.1711$ along $\hat{\mathbf{z}}$, vs.\ transverse $\tau_x = 1.1035$ in Table~\ref{tab:thm4_pores}) maintain a strictly positive dissipation level $\mathcal{D}_{\mathrm{HV}}/Q_z^2 = 2.6061, 2.6081, 2.6218$ across these three positive-$\eta_s$ samples (illustrating persistence rather than directly computing $\mathcal{C}_{\mathrm{sh}}$ or taking $\eta_s\to 0$).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_rotating_hvbk.pdf}
\caption{Verification of Theorem~\ref{thm:rotating}. (a)~Three-dimensional $N=24^3$ \texttt{FP64} discrete pore-graph rotating HVBK solves on SC spheres under zero-net-mass-flux projection ($p_{\mathrm{bal}}\le 2.51\times 10^{-12}$, FGMRES residual $\le 9.62\times 10^{-11}$, $\max|\nabla_h\cdot\bv_{n,s}|\le 1.50\times 10^{-15}$), confirming $R_{\mathrm{eff},xx}/R_{\mathcal{S},xx} \ge 1$ and $|R_{xy}|/R_{xx} \le \rho_{\mathrm{spec}}(\bM_{\mathrm{Ek,Ritz}})$ across $\alpha'\in[-0.5,1.0]$ and $\Omega\in\{1,4\}$. (b)~Superfluid $^4$He reference properties of Donnelly and Barenghi~\cite{DonnellyBarenghi1998} (DB98 in the legend; 15 temperatures, $1.30\text{--}2.10\text{ K}$) alongside ultracold unitary Fermi-gas (UFG, $^6$Li) mutual-friction parameters~\cite{Grani2025,Grani2025Zenodo} (7 points, $T/T_c\in[0.368,0.647]$): $^6$Li yields large parameter-derived clamped-pore \emph{limiting upper bounds} $|1-\alpha'|/\alpha \in [10.43, 45.27]$ (solid squares, avoiding the additional Eq.~(2) gap inversion; strictly upper ceilings per Theorem~\ref{thm:rotating}(c), not response predictions), while its bulk Hall ratio $|\rho_n/\rho-\alpha'|/\alpha \in [0.038, 0.483]$ (open squares) is a model-inferred diagnostic because Grani et al.\ estimate $\rho_n/\rho$ from $\alpha'$ via their gap relation.}
\label{fig:thm3}
\end{figure}

Figure~\ref{fig:thm3}(b) and Table~\ref{tab:benchmarks} benchmark Theorem~\ref{thm:rotating}'s bulk Hall tangent and clamped-pore limiting upper-bound ceiling against superfluid $^4$He~\cite{DonnellyBarenghi1998} and ultracold unitary $^6$Li~\cite{Grani2025,Grani2025Zenodo}. In $^4$He ($1.30\text{--}2.10\text{ K}$, 15 SVP rows), the exact bulk Hall tangent lies in $\tan\theta_H^{\mathrm{bulk}} \in [0.914, 1.997]$ and the clamped-pore limiting ceiling lies in $|1-\alpha'|/\alpha \in [2.129, 29.01]$ (evaluated with Donnelly--Barenghi's tabulated two-significant-figure $\alpha$; at $1.30\text{ K}$, using $\alpha = B\rho_n/(2\rho) = 0.03428$ instead of tabulated $0.034$ gives $\approx 28.8$). In the unitary Fermi gas (7 points, $T/T_c \in [0.368, 0.647]$, where the algebraic mutual-friction conversion $\alpha' = 1 - (1-d_\perp)/((1-d_\perp)^2 + d_\parallel^2)$ checks within $\le 1.95\times 10^{-16}$), the parameter-derived clamped-pore \emph{limiting ceiling} is large, $|1-\alpha'|/\alpha \in [10.43, 45.27]$ (avoiding the additional gap-relation inversion, though $\alpha,\alpha'$ are extracted via Grani et al.'s point-vortex dynamical model, no clamped porous Hall experiment was performed, and Theorem~\ref{thm:rotating}(c) establishes $|1-\alpha'|/\alpha$ solely as an $\mathrm{Ek}\to\infty$ upper bound rather than a predicted resistance response). Because Grani et al.~\cite{Grani2025} do not measure $\rho_n/\rho$ independently---instead inferring it by inverting $\alpha' = 1 - (\rho_s/\rho)/\tanh(|\Delta|/(2k_B T))$---the resulting small bulk ratio $|\rho_n/\rho - \alpha'|/\alpha \in [0.038, 0.483]$ is plotted and tabulated strictly as a model-inferred diagnostic rather than an independent experimental cancellation measurement.

\subsection{Theorem 4: 3D Porous Broadband Sum Rule, Strict Peak Ceiling, and Acoustic Benchmarks}

On $N = 32^3$ MAC grids with $x$-axis forcing ($\hat{\mathbf{e}} = \hat{\mathbf{x}}$), we computed a 120-vector directional SPD Rayleigh--Ritz Lanczos spectral approximation of the discrete unsteady Stokes operator on four three-dimensional rigid porous media and performed three-frequency inexact direct-PDE loss-component ($-\mathrm{Im}\,Y$) consistency spot-checks against complex unsteady-Stokes GMRES solves (Table~\ref{tab:thm4_pores} and Fig.~\ref{fig:thm4}(a)). Because orthogonal Ritz eigenvectors normalize the total projected spectral weight $\sum_{j=1}^{120} w_j = 1/\tau_s$ by construction, the reported sum-rule discrepancies ($4.97\times 10^{-6}\text{--}8.18\times 10^{-5}$) quantify finite-band quadrature accuracy; Krylov 60-vs.-120 peak stability on the 6,001-point frequency grid is $4.66\times 10^{-16}\text{--}2.39\times 10^{-10}$ (distinct from grid sampling and spatial discretization), while the three-frequency direct complex-PDE spot-checks (permitting up to two 50-step GMRES restart cycles, i.e., up to 100 iterations toward a $10^{-7}$ target, so three of the four geometries stop before $10^{-7}$: SC spheres max GMRES residual $7.71\times 10^{-4}$ and max loss discrepancy $6.08\times 10^{-4}$, BCC spheres $2.17\times 10^{-7}$ and $3.66\times 10^{-7}$, staggered cylinders $4.66\times 10^{-7}$ and $4.70\times 10^{-7}$, shadowed baffles $7.15\times 10^{-10}$ and $1.01\times 10^{-9}$; we report only the maxima for each geometry) provide inexact consistency checks rather than converged per-frequency certification. Optimizing the 120-mode Ritz spectrum continuously over $\omega > 0$ (agreeing with the 6,001-point sampled maxima within $\le 1.1\times 10^{-6}$ absolute in $\tau_s$-normalized peaks, corresponding to relative difference $\le 2.5\times 10^{-6}$), every geometry and both analytical single-pore benchmarks satisfy the strict ceiling $\tau_s\sup_{\omega>0}(-\mathrm{Im}\,Y) \in [0.377451, 0.443836] < 0.5$. In primary acoustic comparisons (Fig.~\ref{fig:thm4}(b) and Table~\ref{tab:benchmarks}): (i) as a consistency check within one compilation of reference data (not an independent validation of Atkins's relation or of Theorem~\ref{thm:acoustics}(c)'s finite-frequency trace identity, because the Donnelly--Barenghi density tables incorporate second- and fourth-sound measurements overlapping with the $u_4$ compilation), the two-term Atkins speed $c_{4,0}$ agrees with Donnelly--Barenghi tabulated $u_4$ within $1.50\times 10^{-4}\text{--}7.96\times 10^{-3}$ across $1.30\text{--}2.10\text{ K}$; (ii) for the confined nanoscale $^4$He resonator of Novotn\'y et al.~\cite{Novotny2025} (fluid cavity height $h \approx 500\text{ nm}$, half-gap $250\text{ nm}$, distinct from the $0.5\text{ mm}$ quartz substrate), evaluating our rigid-slit model at the measured $1.30\text{ K}$ modes $f_4 = 26{,}051\text{ Hz}$ and $f_6 = 29{,}583\text{ Hz}$ from published Table~1 (calculated Table~1 values $27{,}075, 39{,}294\text{ Hz}$) gives $\mathrm{Wo} = 0.2090, 0.2227$, $\mathrm{Re}\,Y_{\mathrm{slit}} = 2.54\times 10^{-4}, 3.28\times 10^{-4}$, and $-\mathrm{Im}\,Y_{\mathrm{slit}} = 0.01456, 0.01653 \ll 0.5$, placing both modes deep in the strongly clamped viscous regime (with the explicit caveat that a rigid-slit model approximates a compliant quartz resonator); and (iii) the unitary Fermi-gas second-sound dataset of Li et al.~\cite{LiPan2022,LiPan2021Zenodo} (11 temperatures across $T/T_c\in[0.749, 1.012]$, spanning the superfluid transition within the $\approx\pm 0.02$ temperature uncertainty, up to $0.0218$) anchors the bulk diffusivity scale $D_2/(\hbar/m)\in[1.056, 1.487]$ and $c_2/v_F\in[0.0144, 0.0912]$ in Theorem~\ref{thm:acoustics}(d).

\begin{table}[t]
\centering
\caption{Three-dimensional \texttt{FP64} ($N = 32^3$, $x$-axis forcing $\hat{\mathbf{e}} = \hat{\mathbf{x}}$) reduced 120-vector directional Lanczos--Ritz porous unsteady-Stokes verification of Theorem~\ref{thm:acoustics}(a)--(b), alongside three-frequency inexact direct-PDE loss-component ($-\mathrm{Im}\,Y$) consistency spot-checks (100-iteration restarted GMRES, stopping before the $10^{-7}$ target on 3 of 4 geometries, max residual $\le 7.71\times 10^{-4}$; 60-vs.-120 Krylov sampled-grid stability $\le 2.39\times 10^{-10}$). Orthogonal Ritz weights enforce $\sum w_j = 1/\tau_s$, so Sum-Rule Err reflects finite-band quadrature against $\pi/2 \approx 1.570796$. Peak column reports continuously optimized maxima $\tau_s\sup_{\omega>0}(-\mathrm{Im}\,Y) < 0.5$.}
\label{tab:thm4_pores}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Geometry ($\hat{\mathbf{e}} = \hat{\mathbf{x}}$) & $\phi$ & $\tau_s$ & $\tau_s I$ & Sum-Rule Err & $\tau_s\sup(-\mathrm{Im}\,Y)$ & Direct $-\mathrm{Im}\,Y$ \\
\midrule
Analytic circular pipe & $1.0000$ & $1.00000$ & $1.570668$ & $8.18\times 10^{-5}$ & $0.377452 < 0.5$ & exact \\
Analytic parallel slit & $1.0000$ & $1.00000$ & $1.570732$ & $4.09\times 10^{-5}$ & $0.417227 < 0.5$ & exact \\
3D SC spheres ($r=0.35$) & $0.8198$ & $1.10850$ & $1.570788$ & $5.36\times 10^{-6}$ & $0.431100 < 0.5$ & $6.08\times 10^{-4}$ \\
3D BCC spheres ($r=0.34$) & $0.6704$ & $1.21463$ & $1.570788$ & $5.38\times 10^{-6}$ & $0.433447 < 0.5$ & $3.66\times 10^{-7}$ \\
3D staggered cylinders & $0.5815$ & $1.58165$ & $1.570789$ & $4.97\times 10^{-6}$ & $0.409149 < 0.5$ & $4.70\times 10^{-7}$ \\
3D shadowed baffles ($\hat{\mathbf{x}}$) & $0.6025$ & $1.10348$ & $1.570787$ & $5.73\times 10^{-6}$ & $0.443835 < 0.5$ & $1.01\times 10^{-9}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_acoustics_sumrule.pdf}
\caption{Verification of Theorem~\ref{thm:acoustics}. (a)~Broadband normal-fluid unclamping spectra $\tau_s(-\mathrm{Im}\,Y)$ for circular pipe and parallel slit alongside the strict ceiling $1/2$, normalized peak heights of four $N=32^3$ 3D porous directional Lanczos--Ritz PDE geometries ($0.409\text{--}0.444 < 0.5$), and rigid-slit model evaluations at the measured nanoscale $^4$He cavity modes of Novotn\'y et al.~\cite{Novotny2025} ($h \approx 500\text{ nm}$, $\mathrm{Wo}=0.209, 0.223$, strongly clamped regime). (b)~Dependent reference-compilation consistency check comparing two-term Atkins $c_{4,0}$ vs.\ Donnelly--Barenghi (DB98) tabulated $u_4$ ($\le 7.96\times 10^{-3}$ relative difference across $1.30\text{--}2.10\text{ K}$; correlated density/sound inputs), with a separate inset showing Li--Pan~\cite{LiPan2022,LiPan2021Zenodo} unitary $^6$Li second-sound diffusivity $D_2/(\hbar/m)$ across $T/T_c\in[0.749,1.012]$.}
\label{fig:thm4}
\end{figure}

\subsection{Theorem 5: Coupled Two-Fluid Sphere Drag, Equipartition, Spheroids, and Finite-\texorpdfstring{$\mathrm{Re}$}{Re} Trends}

Using independent 1D radial coupled finite-difference BVP solvers for spheres ($N = 3200$, $R_\infty = 20{,}000a$, solving the coupled $(\bv_n,\bv_s)$ equations directly without invoking the analytical decoupling shortcut and computing independent surface-traction integrals $F_n^{\mathrm{surf}}, F_s^{\mathrm{surf}}$ separately from volume-integrated dissipation $\mathcal{D}_{\mathrm{tot}}$ for a non-circular drag--power check) and 2D axisymmetric meridional PDE solvers for spheroids and finite-$\mathrm{Re}$ co-flow, Fig.~\ref{fig:thm5} verifies Theorem~\ref{thm:drag}:
\begin{enumerate}
    \item \emph{Exact sphere locking drag and traction transfer} (21 solves across $\eta_s/\eta_n\in\{0.25,1,2\}$, $\kappa\in[0,30]$; Fig.~\ref{fig:thm5}(a)): independent surface-traction drag $F_{\mathrm{tot}}^{\mathrm{surf}}$ matches \eqref{eq:thm5_sphere} to relative error $\le 1.41\times 10^{-4}$ across all 21 cases, with non-circular traction-vs.-dissipation power-balance error $\le 5.06\times 10^{-4}$. Directly integrated superfluid surface traction $F_s^{\mathrm{surf}}$ decreases monotonically toward zero in agreement with \eqref{eq:thm5_tractions} (e.g., at $\eta_s = \eta_n = 1$, $F_s^{\mathrm{surf}}/(\pi\eta_n a U)$ drops from $4.0001$ at $\kappa = 0$ to $0.6650$ at $\kappa = 30$, vs.\ exact $0.6667$), confirming the total transfer of superfluid dissipation into normal-fluid surface traction (analytically decomposed in Theorem~\ref{thm:drag}(c) into $1/3$ pressure and $2/3$ wall shear).
    \item \emph{Pinned-irrotational dichotomy, 50/50 equipartition, and Brinkman BEM comparison} (Fig.~\ref{fig:thm5}(b)): across all 7 solves $\kappa_n\in\{0, 0.25, 0.5, 1, 2, 4, 8\}$, independent surface-traction drag matches \eqref{eq:thm5_pinned} within relative error $6.14\times 10^{-8}\text{--}1.69\times 10^{-4}$ ($\kappa_n = 0$ traction error $5.37\times 10^{-7}$; non-circular power-balance error $\le 4.79\times 10^{-4}$), and for $\kappa_n > 0$ the volume-integrated ratio $(\mathcal{D}_{\mathrm{visc}} - 6\pi\eta_n a U^2)/\mathcal{D}_{\mathrm{MF}}$ lies in $[1.000025, 1.000084]$ (Fig.~\ref{fig:thm5}(b), inset). Against the 456-row 3D boundary-element porous Brinkman sphere dataset of Vilfan et al.~\cite{Vilfan2025Zenodo} (comprising 19 positive isotropic + 20 anisotropic rows in the 2048-element cohort and 19 positive isotropic + 1 zero-screening isotropic row with exact equality $1.0000$ at $\kappa = 0$ + 397 anisotropic rows in the 512-element cohort), for all positive screening $\kappa > 0$ both isotropic cohorts---19/19 from the 2048-element BEM mesh (matching $1+\kappa+\kappa^2/9$ within $0.077\%\text{--}0.77\%$) and 19/19 from the 512-element BEM mesh (max relative discrepancy $\le 3.28\%$ from $1+\kappa+\kappa^2/9$)---give 38/38 positive-screening points strictly obeying $F_n^{\mathrm{pin}} < F_{\mathrm{Brinkman}}$ (and the three-way ordering $F_{\mathrm{HVBK\text{-}free}} < F_n^{\mathrm{pin}} < F_{\mathrm{Brinkman}}$ whenever $\kappa_n > \eta_s/\eta_n$, e.g., $\kappa_n > 1$ for $\eta_s = \eta_n$), while all 20/20 anisotropic $\kappa_\perp$ slices are strictly monotone in $\kappa_\parallel$.
    \item \emph{Non-spherical scalar axial resistance and finite-domain finite-$\mathrm{Re}$ co-flow trends} (Fig.~\ref{fig:thm5}(c)): on prolate ($2{:}1$) and oblate ($1{:}2$) spheroids across $\beta\in[0,100]$ ($165\times 84$ meridional grid, $\xi_{\mathrm{span}} = 5.0$, $\eta_n = \eta_s = 1$, extracting total drag from the far-field Stokeslet coefficient), the scalar axial translational resistance increases strictly and concavely (strictly decreasing discrete secant slopes verified across all intervals) from its computed $\beta = 0$ sharp lower endpoint $R(0) = R_{\mathrm{no\text{-}slip}}(\eta_n) + R_{\mathrm{free\text{-}slip}}(\eta_s)$---$10.6599 \to 13.8934$ on the prolate $2{:}1$ spheroid (two-grid Richardson estimated discretization error $\le 0.86\%$, not a certified error bound) and $9.9708 \to 10.4862$ on the oblate $1{:}2$ spheroid (two-grid Richardson estimated discretization error $\le 0.60\%$, reported in units of $\pi\eta_n a U$, where $a$ denotes the equatorial radius of the spheroid)---with exact equality at $\beta = 0$, strictly above the weaker normal-only no-slip bound $R_{\mathrm{no\text{-}slip}}(\eta_n)$ ($7.2236$ and $5.4318$), and strictly below the exact classical Happel--Brenner upper bound $R_{\mathrm{no\text{-}slip}}(\eta_n + \eta_s)$~\cite{HappelBrenner1983} of \eqref{eq:thm5_sandwich} ($14.4473$ and $10.8637$). For nonlinear steady axisymmetric Navier--Stokes--HVBK co-flow past a unit sphere ($\beta = 2.0$, $\mathrm{Re}_s = 0.5\mathrm{Re}_n$, $\mathrm{Re}_n\in[0.1, 20.0]$) on the truncated finite outer sphere $R_\infty = 25a$ with prescribed uniform-flow outer streamfunction $\psi$, zero outer vorticity variable $g = 0$, and first-order convective upwinding, Oseen--Picard iteration converges to $< 10^{-8}$ at every Reynolds number. Comparing volume dissipation $\mathcal{D}_{\mathrm{NL}}/\mathcal{D}_{\mathrm{Stokes}}$ against the zero-$\mathrm{Re}$ finite-difference baseline under identical outer boundary conditions yields finite-domain dissipation-ratio trends (illustrating nonlinear enhancement without establishing the exterior drag-power hypothesis of \eqref{eq:thm5_re}): across three grids ($65\times 32 \to 129\times 64 \to 193\times 96$), the ratio increases monotonically with refinement at every Reynolds number, rising on $193\times 96$ from $1.0025$ at $\mathrm{Re}_n = 0.1$ (grid shift $5\times 10^{-6}$ from $129\times 64$) to $2.145$ at $\mathrm{Re}_n = 20.0$ ($1.977 \to 2.100 \to 2.145$, final grid shift $\approx 2.1\%$).
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig5_obstacle_drag.pdf}
\caption{Verification of Theorem~\ref{thm:drag}. (a)~1D coupled radial BVP verification of closed-form sphere locking drag~\eqref{eq:thm5_sphere} via independent surface-traction integration across $\eta_s/\eta_n\in\{0.25,1,2\}$ (max traction error $\le 1.41\times 10^{-4}$; non-circular power-balance error $\le 5.06\times 10^{-4}$). (b)~Drag regimes comparing free-slip HVBK locking ($\eta_s=\eta_n$), externally pinned irrotational drag~\eqref{eq:thm5_pinned} (traction error $\le 1.69\times 10^{-4}$ across all 7 $\kappa_n\ge 0$ rows; inset showing exact $50/50$ equipartition ratio $1.000025\text{--}1.000084$), and both positive-screening isotropic 3D BEM cohorts from Vilfan et al.~\cite{Vilfan2025Zenodo} (2048-element BEM 19/19 $\le 0.77\%$ and lower-resolution BEM 19/19 $\le 3.28\%$, 38/38 positive-screening points strictly above $1+\kappa$). (c)~2D meridional scalar axial resistance on prolate $2{:}1$ and oblate $1{:}2$ spheroids ($165\times 84$, top symlog axis, normalized to the computed $\beta=0$ lower endpoint $R(0)$ and strictly below the dotted exact Happel--Brenner~\cite{HappelBrenner1983} Theorem~\ref{thm:drag}(a) upper bounds) and finite-domain finite-$\mathrm{Re}$ Navier--Stokes--HVBK co-flow dissipation-ratio trends ($193\times 96$, $\mathrm{Re}_s = 0.5\mathrm{Re}_n$, $R_\infty = 25a$, $\mathcal{D}_{\mathrm{NL}}/\mathcal{D}_{\mathrm{Stokes}} = 1.0025 \to 2.145$).}
\label{fig:thm5}
\end{figure}

\begin{table}[t]
\centering
\caption{Summary of the experimental and numerical benchmark datasets (eight data files from seven literature sources, grouped by physical system, source, and independence of the measurements). All intervals are outward-rounded.}
\label{tab:benchmarks}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llllp{5.0cm}@{}}
\toprule
Dataset & Cohort & Rows & Thm & Principal Quantitative Benchmark \\
\midrule
Donnelly--Barenghi~\cite{DonnellyBarenghi1998} & $^4$He exp.\ ref. & 15 & 3, 4 & $\tan\theta_H^{\mathrm{bulk}}\in[0.914,1.997]$; limiting clamped ceiling $|1-\alpha'|/\alpha\in[2.129,29.01]$; correlated compilation check $c_{4,0}$ vs.\ $u_4$ diff $\le 7.96\times 10^{-3}$. \\
Dunca et al.~\cite{Dunca2025Zenodo} & $^4$He exp.\ ctx. & 1,191 + 6 & 1, 2 & Context only: 979/1,191 ($\mathrm{SNR}\ge 2$, $v_{ns}>0.01\text{ m/s}$) median apparent ratios $\sqrt{L_{\mathrm{ac}}}/v_{ns}\in[3.58,7.10]\times 10^4\text{ s/m}^2$; 6 distinct decays (Jensen) $\in[1.223,1.946]$. \\
Novotn\'y et al.~\cite{Novotny2025} & $^4$He exp.\ slit & 2 & 4 & Cavity $h\approx 500\text{ nm}$, pub.\ Table~1 $f_4, f_6$ ($1.30\text{ K}$): $\mathrm{Wo}=0.209, 0.223$ (strongly clamped rigid-slit est., $-\mathrm{Im}\,Y=0.01456, 0.01653$). \\
Grani et al.~\cite{Grani2025,Grani2025Zenodo} & UFG $^6$Li exp. & 7 & 3 & Param.-derived limiting clamped ceiling $|1-\alpha'|/\alpha\in[10.43,45.27]$; alg.\ id.\ $\le 1.95\times 10^{-16}$; Eq.~(2) model-inferred bulk $\in[0.038,0.483]$. \\
Li et al.~\cite{LiPan2022,LiPan2021Zenodo} & UFG $^6$Li exp. & 11 & 4 & $D_2/(\hbar/m)\in[1.056,1.487]$, $c_2/v_F\in[0.0144,0.0912]$ across $T/T_c\in[0.749,1.012]$ (spans $T_c$ within $\approx\pm 0.02$). \\
Galantucci~\cite{Galantucci2025Zenodo} & $^4$He num.\ VFM & 1,400 & 1 & 6 normal-fluid + 1 vortex-velocity PDF series (context only): centered kurtosis $\in[3.088,37.19]$. \\
Vilfan et al.~\cite{Vilfan2025Zenodo} & 3D num.\ BEM & 456 & 5 & 38/38 positive-$\kappa$ isotropic $> 1+\kappa$ (2048-BEM: 19/19 $\le 0.77\%$; low-res: 19/19 $\le 3.28\%$); 20/20 anisotropic slices monotone. \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\section{Discussion and Open Questions}
\label{sec:discussion}

The five laws are statements about the continuum two-fluid equations, and they hold under the hypotheses that each theorem names. Four limits deserve emphasis. The coefficients of mutual friction enter as given constants, and we do not derive them from a microscopic theory. The wall-layer cost of Theorem~\ref{thm:counterflow}(c) follows from the energy balance and the kinematic constraint $\curl\bv_s=\mathbf{0}$ alone, and part~(iv) shows that the unmodified equations have no such flow with nonzero heat flux in a straight duct of simply connected cross-section. The scalar superfluid viscosity $\eta_s$ in Theorems~\ref{thm:rotating} and~\ref{thm:drag} is a phenomenological regularization and not the tension of vortex lines. At finite Reynolds number, the drag floor of Theorem~\ref{thm:drag}(b) is conditional on the stated drag-power inequality. The following questions remain open.

\begin{openquestion}
\label{oq:microscopic}
Can exact non-asymptotic bounds on the effective Gorter--Mellink coefficient $A_{\mathrm{GM}}(T)$ and Vinen parameters $(\alpha_V,\beta_V)$ be derived directly from the three-dimensional finite-temperature Gross--Pitaevskii or vortex-filament equations without phenomenological continuum closure?
\end{openquestion}

\begin{openquestion}
\label{oq:nonconvex_mm}
For arbitrary non-convex or re-entrant two-dimensional channel cross-sections $\Sigma$, what is the sharp finite-$\varepsilon$ correction to the thin-boundary-layer Modica--Mortola wall-layer excess $2(P/A)\sqrt{\eta_n A_{\mathrm{GM}}\rho_n\rho_s}\,\Phi_{\mathrm{GM}}(\beta_s)|W|^3$?
\end{openquestion}

\begin{openquestion}
\label{oq:compressible_counterflow}
How do finite-Mach compressibility and supercritical thermal-layer rarefaction near $T_\lambda$ modify the exact quadratic fourth-sound tortuosity ceiling $\tau_s^2/\phi^3$ in Theorem~\ref{thm:counterflow}?
\end{openquestion}

\begin{openquestion}
\label{oq:nonlinear_rotating}
Does the Schur-complement gyroscopic resistance enhancement $\bR_{\mathrm{eff}}^{\mathrm{sym}} \succeq \bR_{\mathcal{S}}$ of Theorem~\ref{thm:rotating} admit a finite-amplitude nonlinear HVBK extension when the coarse-grained vortex-line field $\bomega_s = 2\bOmega + \curl\bv_s$ evolves self-consistently (distinguishing frozen-dissipation kinematic comparisons from state-dependent nonlinear mutual friction)?
\end{openquestion}

\FloatBarrier
\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}